\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=455pt,textheight=642pt,top=68pt,headheight=16pt,headsep=18pt,footskip=32pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,55,100}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,
  linktoc=all,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Localized Polylogarithm Symbols over Number Fields},
 pdfauthor={George Huo and Yusuf Sheikh},
 pdfsubject={Zagier's determinant formula and Goncharov's formal depth criteria over number fields},
 pdfkeywords={classical polylogarithms, Dedekind zeta functions, number fields, regulators, depth filtration, Lean 4}}
\definecolor{heading}{RGB}{21,42,67}
\definecolor{hairline}{RGB}{157,173,190}
\makeatletter
\newcommand{\paperhead}{%
  \vbox{\hsize\textwidth
    \hbox to\textwidth{\normalfont\small\color{heading}%
      George Huo and Yusuf Sheikh\hfil\itshape\rightmark}%
    \vskip 5pt{\color{hairline}\hrule height .35pt}}}
\def\ps@articlehead{%
  \def\@oddhead{\paperhead}\let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\normalsize\thepage\hfil}\let\@evenfoot\@oddfoot
  \def\sectionmark##1{\markright{\thesection\enspace ##1}}%
  \let\subsectionmark\@gobble
  \let\@mkboth\@gobbletwo}
\makeatother
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\newcommand{\revision}{c6eee040c55b8a041bf302430cc2066f29bc98ba}
\newcommand{\project}{https://github.com/nous67/LocalizedZagierPolylogarithms}
\newcommand{\srcroot}{\project/blob/\revision/localized-polylogarithms}
\newcommand{\sourcefile}[2]{\href{\srcroot/#1}{#2}}
\newcommand{\repository}{\href{\project/tree/\revision/localized-polylogarithms}{Lean repository}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OF}{\mathcal O_F}
\newcommand{\Ff}{\mathcal F}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\LL}{\overline{\mathcal L}}
\newcommand{\D}{\mathcal D}
\newcommand{\db}{\overline\delta}
\newcommand{\Pm}{\mathcal P}
\newcommand{\GG}{\mathcal G}
\newcommand{\Ker}{\operatorname{ker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Cor}{\operatorname{Cor}}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\coL}{\operatorname{Lie}^{c}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\vol}{\operatorname{covol}}
\DeclareRobustCommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\DeclareRobustCommand{\file}[1]{\sourcefile{Lean/#1.lean}{\code{#1.lean}}}
\DeclareRobustCommand{\suppfile}[1]{\sourcefile{#1.lean}{\code{#1.lean}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\tens}{\otimes}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\numberwithin{equation}{section}
\title{Localized Polylogarithm Symbols over Number Fields}
\author{George Huo \and Yusuf Sheikh}
\date{15 December 2026}
\hypersetup{bookmarksdepth=2}
\begin{document}
\pdfbookmark[0]{Localized Polylogarithm Symbols over Number Fields}{title}
\thispagestyle{plain}
\begingroup
\centering
\vspace*{-3pt}
{\fontsize{21}{25}\selectfont Localized Polylogarithm Symbols\\[2pt]
over Number Fields\par}
\vspace{9pt}
{\large George Huo and Yusuf Sheikh\par}
\vspace{5pt}
{\normalsize 15 December 2026\par}
\endgroup
\vspace{4pt}
\begingroup
\renewenvironment{abstract}{%
  \par\small\begin{center}\textbf{Abstract}\end{center}%
  \setlength{\leftskip}{1.5em}\setlength{\rightskip}{1.5em}
  \setlength{\parindent}{0pt}\setlength{\parskip}{3pt}
  \setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
  \setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}}{\par}
\begin{abstract}
We prove Zagier's polylogarithm conjecture on Dedekind zeta values
for all number fields and all weights $n\ge 2$. All conjugates of the
polylogarithm arguments can lie arbitrarily close to $1/2$.

Let $F$ have degree $d$ and discriminant $D_F$, and let
$\sigma_1,\ldots,\sigma_m$ represent its complex places and, for odd
$n$, also its real places. For $0<\eta\le1/4$, let $X_\eta$ consist of
all $x\in F$ with $|\sigma(x)-1/2|<\eta$ for every embedding
$\sigma:F\hookrightarrow\mathbb C$. There are integral cycles
$\xi_1,\ldots,\xi_m$ supported in $X_\eta$ such that
\[
  \zeta_F(n)=q\,\frac{\pi^{n(d-m)}}{\sqrt{|D_F|}}\,
  \det\bigl(P_n(\sigma_i\xi_j)\bigr)_{1\le i,j\le m},
  \qquad q\in\mathbb Q^\times,
\]
where $P_n$ is Zagier's single-valued polylogarithm extended linearly to symbols.

We prove full regulator rank for cycles supported in $X_\eta$ by
combining a restriction theorem on finite product grids with
lower-weight regulator comparisons. Borel's theorem and the comparison
theorem of Besser, Buckingham, de~Jeu and Roblot then give the formula.

Using the arithmetic and Hodge realizations of Kupers, Rudenko and
Sierra, we show that for every $N\ge2$ the tuples $([x]_2,\ldots,[x]_N)$
with $x\in X_\eta$ span over $\mathbb Q$ the direct sum of the kernels
of the truncated cobracket in weights $2,\ldots,N$. We deduce
Goncharov's formal depth criteria over number fields in all weights and depths.
\end{abstract}
\endgroup
\begingroup
\makeatletter
\renewcommand{\@makefntext}[1]{\noindent#1}
\makeatother
\footnotetext{Lean~4 checks the implications from explicit hypotheses.
Section~\ref{sec:checks} relates these hypotheses to the cited results.
See the \repository{} for verification records and
\hyperref[sec:ai]{page~\pageref*{sec:ai}} for author contributions and use of AI.}
\endgroup
\section{Introduction}\label{sec:intro}
Let $F$ be a number field and fix a largest weight $N\ge2$. Each
$x\in F\setminus\{0,1\}$ determines a tuple of classical symbols
\[
 x\longmapsto \bigl([x]_2,[x]_3,\ldots,[x]_N\bigr).
\]
The boundary of $[x]_n$ for $n>2$ involves both $[x]_{n-1}$ and the
multiplicative class of $x$. We ask whether a single rational linear
combination of these tuples can prescribe the coordinates independently,
subject to the vanishing of the truncated cobracket in each weight.
We impose the further condition that every conjugate of every argument
lie close to $1/2$.

Our construction starts with three products $A,B,C$ of nonzero
algebraic integers. For the determinant formula we take
\[
 A+B=2C,\qquad x=\frac{A}{2C},\qquad 1-x=\frac{B}{2C}.
\]
In the multiplicative group written additively, each quotient becomes
a signed sum of classes of individual factors and a constant.
A tensor product of at most $N$ such sums expands into terms depending
on at most $N$ factors each. The polylogarithm periods can depend on
all the factors. Theorem~\ref{th:grid} separates these two kinds of
dependence on the solutions of the product equation.

\clearpage
\subsection{Statements and scope}
Let $d=[F:\Q]$ and let $r_1,r_2$ be the numbers of real places and
complex places. Choose one embedding from each conjugate pair. Write
$\Sigma_n$ for these complex places together with the real places when
$n$ is odd, and set
\[
 m_n=|\Sigma_n|=\begin{cases}r_2& n\text{ even},\\ r_1+r_2&n\text{ odd}.\end{cases}
\]
For $\eta>0$ use the same window in every weight,
\begin{equation}\label{eq:window}
 X_\eta=\{x\in F\setminus\{0,1\}:
 |\sigma x-1/2|<\min(\eta,1/4)\text{ for every }\sigma:F\hookrightarrow\C\}.
\end{equation}
We use the integral cycle group $Z_n$, quotient $M_n$ and real period
coordinate $P_n$ of Section~\ref{sec:reg}. The formal Lie coalgebra
$\Lcal=\Lcal^{\mathrm f}(F)$ and its quotient $\LL$ by weight one
are defined in Section~\ref{sec:formal}. Write $[x]_n$ for the
classical symbol in the latter space for $n\ge2$.

\begin{theorem}[Localized determinant, conditional]\label{th:Z}
Assume Hypothesis~\ref{hyp:reg} in every weight $n\ge2$.
For each such $n$ there is a unique comparison map
$\Psi_n:M_n\to A_{n,\Q}$ satisfying the regulator identity.
It is injective with finitely generated image of rank $m_n$.
For every $\eta>0$ there exist cycles $(\xi_j)_{j\in\Sigma_n}$ in
$Z_n$, supported in $X_\eta$, whose images form a $\Q$-basis of
$A_{n,\Q}$. The period determinant is nonzero and, for some
$q\in\Q^\times$,
\begin{equation}\label{eq:det}
 \zeta_F(n)=q\,\frac{\pi^{n(d-m_n)}}{\sqrt{\abs{\operatorname{disc}F}}}
 \det\big(P_n(\sigma\xi_j)\big)_{\sigma,j\in\Sigma_n}.
\end{equation}
The determinant of the empty matrix is $1$.
\end{theorem}

For $A_n=K_{2n-1}(F)$, Borel's regulator theorem and the cycle
comparison of \cite[Theorems~2.2 and~4.7]{BBDR} supply
Hypothesis~\ref{hyp:reg}. Corollary~\ref{cor:zagier} thus gives
Zagier's determinant formula \cite[Conjecture~1.1]{Dup} with
allowable symbols \cite[\S2]{ZG}. The rank assertion answers the
question in \cite[Remark~4.8]{BBDR}. The map $\Psi_n$ is independent
of $\eta$. The cycles may vary with $\eta$ and give a rational
basis, hence the localized regulator lift of Section~\ref{sec:reglift}.
We leave open whether specializations of functional equations generate
the joint kernel of the boundary and periods
\cite[\S8, pp.~415--416]{Zag}.

\begin{theorem}[Simultaneous symbols and depth, conditional]\label{th:G}
Assume the rank clause of Hypothesis~\ref{hyp:reg} and the arithmetic
and complex realization data in Hypothesis~\ref{hyp:cor}. Put
$K_n^{\mathrm{tr}}=\Ker(\db:\LL_n\to\bigwedge^2\LL)$.
For every $N\ge2$ and $\eta>0$,
\begin{equation}\label{eq:sim}
 \spn_{\Q}\{([x]_2,\ldots,[x]_N):x\in X_\eta\}
       =\bigoplus_{n=2}^N K_n^{\mathrm{tr}}.
\end{equation}
For every $n\ge1$, a class in $\Lcal_n$ belongs to the span of
$\Li_n^{\Lcal}(a)$, $a\in F^\times$, if and only if its projection has
zero truncated cobracket. In the projected coalgebra, for $k\ge0$,
\begin{align}
 \D_k\LL_n&=\Ker(\db^{[k]}|_{\LL_n}),\label{eq:depth}\\
 \db^{[k]}:\gr^{\D}_{k+1}\LL&\xrightarrow{\ \sim\ }
   \coL_{k+1}\left(\bigoplus_{n\ge2}\D_1\LL_n\right).
 \label{eq:graded}
\end{align}
Here $\db^{[0]}$ is the identity, and the right side of
\eqref{eq:graded} uses the ordinary shuffle quotient over $\Q$.
\end{theorem}

Goncharov formulated the motivic conjectures in
\cite[Conjectures~7.6 and~7.7]{Gon}. The depth conclusions here
are the number-field cases of the formal statements in
\cite[Conjectures~42 and~44]{CMRR}. The distinction between
$\Lcal$ and $\LL$ matters in weight one. The second theorem uses
only the dimension information from the regulator side. In particular,
it needs neither the covolume identity nor a map on integral cycles.
Theorem~\ref{th:Z} is independent of the realization of formal correlators.

These statements concern rational relations in the formal coalgebra
over a number field. The injectivity question for higher Bloch groups
discussed before \cite[Lemma~41]{CMRR} is separate. Since the letters
in \eqref{eq:graded} have weight at least two, the filtration is
exhausted in weight $n$ at depth $\lfloor n/2\rfloor$.

\subsection{Previous work}
Zagier's hyperbolic volume formula \cite{Zag86} gave a first
weight-two result. For the stronger weight-two statement and its
history see \cite[note~1 and \S1.2]{Dup}. Goncharov
\cite[Theorem~3(a)]{Gon93} obtained the weight-three determinant,
and Goncharov and Rudenko \cite[Theorems~1.1 and~1.2]{GR} proved
the weight-four formula. In all weights, Kupers, Rudenko and Sierra
\cite[Corollary~C and p.~2]{KRS2} give a determinant using multiple
polylogarithms and explain its relation to depth. Our proof of
Theorem~\ref{th:Z} is independent of that corollary. It uses classical
polylogarithms with arguments close to $1/2$ at every infinite place.

Zagier \cite[\S10A, pp.~425--426]{Zag} compared the number of
conditions on symbols with a lower bound for the number of solutions
to an $S$-unit equation due to Erd\H{o}s, Stewart and Tijdeman
\cite[Theorem~4]{EST}. For the rank problem here, a count alone
does not separate periods from boundary terms. We need a count that
remains uniform after prescribing factors, as well as the analytic
independence proved in Section~\ref{sec:restriction}.

For weight $n\ge2$, Rudenko \cite[Theorem~1.1]{Rud} obtained a
depth bound of $\lfloor n/2\rfloor$ for multiple polylogarithms
modulo products of lower weights. Over quadratically closed fields,
Charlton, Gangl, Radchenko and Rudenko
\cite[Theorem~5 and Corollary~6]{CGRR} proved surjectivity of the
iterated map and reduced the depth conjecture to depth one in
their setting. See also \cite[Remark~43]{CMRR}. A number field
does not satisfy that field hypothesis. Section~\ref{sec:depth}
uses the simultaneous prescription in \eqref{eq:sim} to separate
the ordered weight patterns over $F$ itself.

For low weights, see Gangl's weight-four five-term lift
\cite[Theorem~17]{Gan}, the weight-six relation of Matveiakin and
Rudenko \cite[Theorem~1.4]{MR}, and Charlton's criterion for reduction
to depth at most two in weight six \cite[Corollary~1.4]{Cha}.
Liang's working draft \cite[Theorems~A and~C]{Liang} treats the
critical weight $2k$ at depth $k$ in characteristic zero. Its
proposed kernel description reduces injectivity to higher Nielsen
relations. The weight-eight, depth-four statement in Theorem~C
overlaps with Theorem~\ref{th:G} over number fields. We make no
priority claim for the individual low-weight results.

\subsection{Structure of the proof}

Sections~\ref{sec:restriction} and~\ref{sec:count} prove
Theorem~\ref{th:grid}. We first obtain a uniform lower bound for
a restriction operator on a continuous product. A counting theorem
with prescribed factors transfers that bound to finite sets of
algebraic integers. The two applications are independent once the restriction theorem is established.

\paragraph{The determinant.}
Section~\ref{sec:reg} fixes the integral cycle groups and the
regulator conventions. If the periods of integral cycles failed to
span the regulator space, some nonzero linear form would vanish on
them. Its value on a symbol would factor through the boundary,
contradicting Theorem~\ref{th:grid} after expansion in the factors.
Proposition~\ref{prop:rank-local} produces
independent period columns using rationality of cycle periods only
in lower weights. Section~\ref{sec:rank} then obtains the determinant
by a rational change of basis. It also gives a localized lift of the
regulator and permits prescribed valuations at finitely many primes.

\paragraph{Depth.}
Section~\ref{sec:formal} reduces the depth argument to a bound on the
kernel of the full cobracket and a period identity.
Section~\ref{sec:sim} proves simultaneous generation
\eqref{eq:sim}. This is stronger than generation in each weight
separately. A word of length $j$ in the iterated cut contributes to
several ordered decompositions of its weight. By prescribing one
component and setting all the others to zero at each position, we
isolate a single decomposition. Section~\ref{sec:depth} uses this
to identify the successive quotients of the depth filtration.

Section~\ref{sec:checks} derives the hypotheses of both theorems
from the literature and specifies the scope of the Lean formalization.
Appendix~\ref{app:low} constructs the periods in weights two and
three. Appendix~\ref{app:levin} checks the integral formula used
for the higher periods.

\begingroup
\makeatletter
\renewcommand*{\l@section}[2]{%
  \addvspace{5.5pt}%
  \@dottedtocline{1}{0em}{2em}{#1}{#2}}
\renewcommand{\@dotsep}{6}
\makeatother
\hypersetup{linktoc=all}
\renewcommand{\contentsname}{\large Contents}
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\section{Regulators and the integral comparison}\label{sec:reg}

For a fixed weight $n$, the determinant argument uses the regulator
in two different ways. In weights $2\le m<n$ we need a real basis
in which the periods of \emph{cycles} have rational coordinates.
We need no lower bound on the number of independent such periods.
At weight $n$ we compare a basis of periods with the regulator lattice
to recover the special value. The distinction matters because the
rank of the cycle image is precisely what is to be proved.

\subsection{The real period and its continuation}
We use Zagier's single-valued polylogarithm \cite[\S7]{Zag}
in real coordinates. For $n\ge2$ set $\pi_n(z)=\Re(z)$ in odd weight and
$\pi_n(z)=\ii\Im(z)$ in even weight. Write $\epsilon_n=1$ and
$\epsilon_n=\ii$, respectively. For $0<|z|<1$ put
\begin{equation}\label{eq:period}
 P_n(z)=\epsilon_n^{-1}\pi_n\left(
   \sum_{a=0}^{n-1}\beta_a\log^a|z|\,\Li_{n-a}(z)\right),
 \qquad \frac{2t}{\ee^{2t}-1}=\sum_{a\ge0}\beta_a t^a .
\end{equation}
Thus $\beta_a=2^a B_a/a!$ for Bernoulli numbers with
$B_1=-1/2$. For example,
\[
 P_2(z)=\Im\big(\Li_2(z)-\log|z|\,\Li_1(z)\big),\qquad
 \Li_m(z)=\sum_{\ell=1}^{\infty}\frac{z^\ell}{\ell^m}.
\]
These series suffice for all local evaluations. Indeed,
$x\in X_\eta$ implies $1/4<|\sigma x|<3/4$ for every embedding.
For $m\ge1$ and $|z|\le3/4$, the tail after $L$ terms is bounded by
\[
 \sum_{\ell>L}\frac{|z|^\ell}{\ell^m}
 \le \frac{1}{(L+1)^m}\sum_{\ell>L}(3/4)^\ell
 =\frac{4(3/4)^{L+1}}{(L+1)^m}.
\]
The quotient groups used below also involve symbols outside this window.

There is a direct description on $\C\setminus\{0,1\}$ of the
continuation used in \cite[(4.1)--(4.3)]{BBDR}. On $|z|=1$ set
$P_n(z)=\epsilon_n^{-1}\pi_n(\Li_n(z))$, using the absolutely
convergent series of order $n$. On $|z|>1$ use
\begin{equation}\label{eq:reg-inversion}
 P_n(z)=(-1)^{n+1}P_n(1/z).
\end{equation}
To check continuity at a point of the unit circle other than $1$,
the series of order at least two converge uniformly on the closed
disc by comparison with $\sum_{\ell\ge1}\ell^{-2}$. Their terms in
\eqref{eq:period} with $a>0$ vanish at the circle because of the
factor $\log^a|z|$. The remaining term of order one inside the disc
contains $\log^{n-1}|z|\,\Li_1(z)$.
Here $\Li_1(z)=-\log(1-z)$ stays bounded near the chosen point, so
the product tends to zero. Thus we need no boundary value of the series
for $\Li_1$. Inside the disc we also have
\[
 P_n(\bar z)=(-1)^{n+1}P_n(z),
\]
by conjugating the series and taking the appropriate component.
Since $1/z=\bar z$ on the circle, the outside prescription has the
same limit. This proves continuity, and also proves uniqueness among
continuous functions satisfying the disc formula and inversion.

\subsection{Coordinates at infinity}
The coordinate indexed by an embedding $\sigma$ in the twisted
description is $\epsilon_n P_n(\sigma x)$. More generally the real
space of such twisted vectors is
\[
 \left\{(v_\sigma)_\sigma:
 v_\sigma\in (2\pi\ii)^{n-1}\R,\quad
 v_{\bar\sigma}=\overline{v_\sigma}\right\}.
\]
The line $(2\pi\ii)^{n-1}\R$ equals $\epsilon_n\R$ as a subset of
$\C$. At a real embedding its conjugation-fixed part is zero for
even $n$ and $\R$ for odd $n$. At a conjugate pair the value at the
chosen representative determines both entries. Reading the real part
in odd weight and the imaginary part in even weight gives an
isomorphism with $\R^{\Sigma_n}$. Its inverse multiplies each retained
coordinate by $\epsilon_n$, fills in conjugates and inserts the
required zeros. In particular this map reads ordinary components,
without dividing by $(2\pi)^{n-1}$.

We use Lebesgue measure in these $m_n$ coordinates for the covolume.
Changing representatives negates the affected rows in even weight
and fixes them in odd weight. A reordering permutes the rows.
All these operations preserve absolute determinant and covolume.
This specifies the convention in
\cite[(7)--(8), (12) and note~6]{Dup} explicitly. For example, on
one complex pair the inverse coordinate map sends $t$ to $(t,t)$
in odd weight and to $(\ii t,-\ii t)$ in even weight. Either vector
has ambient Euclidean norm $\sqrt{2}|t|$, whereas the measure on
the selected coordinate is $dt$. In dimension zero
a full lattice has covolume one.

\subsection{The integral groups}
Let $\Ff=\Z[F\setminus\{0,1\}]$ be free on symbols $\langle x\rangle$.
For each $n\ge2$ define the additive map
$\Pm_n:\Ff\to\R^{\Sigma_n}$ by
$\Pm_n(\langle x\rangle)=(P_n(\sigma x))_{\sigma\in\Sigma_n}$.
In tensor products and exterior powers we regard $F^\times$ as a
$\Z$-module. Its group operation is written multiplicatively in
symbol arguments. The boundary $d_n:\Ff\to W_n$ is inductive,
\begin{align}
 d_2\langle x\rangle&=(1-x)\wedge x,
     & W_2&=\bigwedge\nolimits^2_{\Z}F^\times,\nonumber\\
 d_n\langle x\rangle&=\overline{\langle x\rangle}_{n-1}\tens x,
     & W_n&=B_{n-1}\tens_{\Z}F^\times\quad(n>2).\label{eq:boundary}
\end{align}
After defining $d_n$ put
\[
 Z_n=\Ker d_n,\qquad H_n=Z_n\cap\Ker\Pm_n,\qquad
 B_n=\Ff/H_n,\qquad M_n=Z_n/H_n .
\]
The bar in \eqref{eq:boundary} denotes the class in $B_{n-1}$.
In particular, at the next stage every individual symbol has a
class, whether or not it is a cycle. This is the recursive convention
of \cite[p.~399]{BBDR}.

The joint map $z\mapsto(d_nz,\Pm_n(z))$ identifies $B_n$ with its
image in $W_n\oplus\R^{\Sigma_n}$. Write $\partial_n$ and $p_n^B$
for the projections on this image. There is a short exact sequence
\begin{equation}\label{eq:reg-sequence}
 0\longrightarrow M_n\longrightarrow B_n
 \xrightarrow{\ \partial_n\ }\im d_n\longrightarrow0 .
\end{equation}
Indeed, a pair with first entry zero has a representative in $Z_n$,
and two such representatives give the same pair exactly when their
difference belongs to $H_n$. The second projection identifies
$M_n$ with the additive subgroup $\Pm_n(Z_n)$, so $M_n$ is
torsion-free. This assertion need not hold for $B_n$.

For clarity, consider the recursion built using all twisted
coordinates and the recursion built using the joint image in
selected coordinates. We claim that at each weight the two groups
are isomorphic by a map sending each symbol to the corresponding
symbol. At weight two the boundaries are identical. The coordinate
isomorphism preserves the kernel of the period map, so the two
joint kernels coincide. The first isomorphism theorem gives the
claimed identification at weight two. Suppose now that we have
the identification at weight $n-1$, with $n\ge3$. Tensor it with
the identity of $F^\times$ to obtain an isomorphism of the targets
of $d_n$, with inverse induced by the inverse isomorphism. By
\eqref{eq:boundary} the new map carries the boundary of every
generator to the corresponding boundary. Thus the two boundaries
have equal kernels in $\Ff$. The period kernels again agree by the
coordinate change. Quotienting by the common joint kernel and
taking the joint image proves the claim at weight $n$. Restricting
these identifications to the kernels in \eqref{eq:reg-sequence}
gives the corresponding isomorphisms on $M_n$ for every $n\ge2$.

\paragraph{Comparison with the allowable symbols of Zagier and Gangl.}
\label{par:allow}
Identify $\Ff$ with the subgroup of $\Z[F]$ generated by $[x]$
for $x\ne0,1$. Write $\mathcal A^{\mathrm{ZG}}_n(F)$ and $\mathcal C^{\mathrm{ZG}}_n(F)$ for
the groups in the number-field definition of
\cite[\S2, (5)--(6)]{ZG}. We claim that
\[
          Z_n\subseteq\mathcal A^{\mathrm{ZG}}_n(F),\qquad
          H_n\subseteq\mathcal C^{\mathrm{ZG}}_n(F).
\]
At weight two the two exterior boundaries differ by a sign, so
their vanishing conditions agree. At every weight, once the first
inclusion holds, the second follows from the period condition in
\cite[(6)]{ZG}. Indeed $P_n$ is their $\mathcal L_n$, and vanishing
in the selected coordinates implies vanishing at all embeddings by
conjugation and the real-place convention.

Now let $n>2$ and suppose the inclusions hold at weight $n-1$.
For $z=\sum_x a_x\langle x\rangle\in Z_n$ and every homomorphism
$\varphi:F^\times\to\Z$, contraction in the last factor gives
\[
  0=(\operatorname{id}\tens\varphi)d_nz
    =\overline{\sum_x a_x\varphi(x)\langle x\rangle}
       \quad\text{in }B_{n-1}.
\]
Thus the sum inside the bar belongs to $H_{n-1}$, hence to
$\mathcal C^{\mathrm{ZG}}_{n-1}(F)$. This is precisely the test in
\cite[(5)]{ZG} for $z$ to be allowable. The induction proves both
inclusions. We use only this direction, since integer-valued
homomorphisms on $F^\times$ cannot detect torsion.

\paragraph{Dependence on the radius.}\label{ex:half}
For $c=\langle 1/2\rangle$, we have $d_2c=0$ and $P_2(1/2)=0$.
Thus $c$ has zero class in $B_2$ and is a cycle in weight three.
Its period is $P_3(1/2)=\tfrac78\zeta(3)$ \cite[\S2]{ZG}.
In higher weights a single fixed support cannot in general serve
for all radii.

Over any number field write $\bar c_m$ for the class of $c$ in $B_m$.
Then $\bar c_3$ has infinite order, since every selected period is
the same nonzero number $P_3(1/2)$. Let
$v=v_2\circ N_{F/\Q}:F^\times\to\Z$, with $v_2(2)=1$. For $m\ge4$,
\[
  (\operatorname{id}_{B_{m-1}}\tens v)(d_m c)
      =-d\,\bar c_{m-1}
      \quad\text{in }B_{m-1}\tens_\Z\Z\simeq B_{m-1}.
\]
Inductively $d_m c$ has infinite order, and so does $\bar c_m$
because $\partial_m\bar c_m=d_m c$. Thus no nonzero integral cycle
in weight $m\ge4$ is supported on $\{1/2\}$. Any fixed finite set
of arguments meets every sufficiently small $X_\eta$ only at
$1/2$, if at all. When $m_n>0$ and $n\ge4$, no fixed finite set of
arguments can therefore supply the cycles of Theorem~\ref{th:Z}
for arbitrarily small radii.

\subsection{Regulator and comparison theorems}
\begin{hypothesis}[Regulator data]\label{hyp:reg}
For $n\ge2$ let $A_n$ be abelian, $A_{n,\Q}=\Q\tens_{\Z} A_n$,
$r_n:A_n\to\R^{\Sigma_n}$ additive and $r_{n,\Q}$ its rational
extension, so $r_{n,\Q}(q\tens a)=q\,r_n(a)$. Use the following
conditions in every weight.
\begin{enumerate}
\item[\textup{(B)}] $\dim_\Q A_{n,\Q}=m_n$, the image
$\Lambda_n=r_n(A_n)$ is a full lattice, and
\begin{equation}\label{eq:borel}
 \zeta_F(n)\sqrt{\abs{\operatorname{disc} F}}=
 c_n\pi^{n(d-m_n)}\vol(\Lambda_n),\qquad c_n\in\Q^\times .
\end{equation}
\item[\textup{(C)}] There exists an additive map
$\Psi_n:M_n\to A_{n,\Q}$ with finitely generated image satisfying
\begin{equation}\label{eq:diagram}
 r_{n,\Q}\Psi_n(\bar z)=(n-1)!\,\Pm_n(z)\qquad(z\in Z_n).
\end{equation}
\end{enumerate}
\end{hypothesis}

For the arithmetic interpretation take $A_n=K_{2n-1}(F)$ and the
same Beilinson regulator in both conditions. For Borel's rank and
special-value results see \cite[Proposition~12.2]{Bor74} and
\cite[Theorem~6.2 and erratum]{Bor77}. We use their number-field
formulation in \cite[Theorem~2.2]{BBDR}, with the parity stated there. In particular $m_n=0$ occurs for
a totally real field in even weight. The parity in the subsequent
Remark~2.5 appears reversed. For (C) the input is
\cite[Theorem~4.7]{BBDR}, which explicitly invokes the diagram printed
in Conjecture~4.5(2) there. We use the sign choice for $\Psi_n$
in \cite[Remark~4.16]{BBDR}, giving $+(n-1)!$ in \eqref{eq:diagram}.
Theorem~4.7 also states injectivity, which we can deduce. The rank of $\im\Psi_n$ is the separate question
in \cite[Remark~4.8]{BBDR}. A finitely generated subgroup of a
rational space can have any rank from zero up to the dimension.
Section~\ref{sec:rank} establishes the lower bound for this one.

\begin{lemma}\label{lem:coordinates}
Under \textup{(B)} and \textup{(C)}, $r_{n,\Q}$ is injective and
$\Psi_n$ is unique and injective. The vectors $\Pm_n(z)$ for $z\in Z_n$
have rational coordinates in any lattice basis of $\Lambda_n$.
\end{lemma}
\begin{proof}
Choose a $\Z$-basis $b_1,\ldots,b_{m_n}$ of $\Lambda_n$ and lift
each $b_i$ to $a_i\in A_n$. The $b_i$ form a real basis. Applying
$r_{n,\Q}$ to a rational relation among the $1\tens a_i$ therefore
forces every coefficient to vanish. By (B) these lifts form a
rational basis of $A_{n,\Q}$. It follows that $r_{n,\Q}$ is injective
with image $\sum_i\Q b_i$. In particular the kernel of $r_n$ consists
of the torsion in $A_n$, since these are exactly the elements killed
by rationalization.

If two comparison maps satisfy \eqref{eq:diagram}, their values
have identical regulators on every class, proving uniqueness.
If $\Psi_n(\bar z)=0$, then $\Pm_n(z)=0$ by the same identity,
so $z\in H_n$. Finally, writing
$\Psi_n(\bar z)=\sum_i q_i(1\tens a_i)$ gives
\begin{equation}\label{eq:reg-rational}
 \Pm_n(z)=\sum_i\frac{q_i}{(n-1)!}b_i,\qquad q_i\in\Q .
\end{equation}
This uses no choice of a generating set for $\im\Psi_n$.
\end{proof}

Two injectivity assertions in this proof have different sources.
The rank and lattice clauses of \textup{(B)} imply injectivity of
$r_{n,\Q}$ and hence uniqueness of the comparison. Injectivity of
any given comparison already follows from \eqref{eq:diagram} and
the definition of $M_n$, even without \textup{(B)}. Neither assertion
uses the zeta formula.

\subsection{The integral boundary at the prime two}
Analytic inversion \eqref{eq:reg-inversion} alone does not imply
inversion in the recursive integral group. For $F=\Q$ put
$z=\langle2\rangle+\langle1/2\rangle$. Then
\[
 \Pm_2(z)=0,\qquad d_2z=(-1)\wedge2+(1/2)\wedge(1/2)=(-1)\wedge2.
\]
Let $s(x)$ be the sign bit of $x\in\Q^\times$ and $v(x)$ the
$2$-adic valuation reduced modulo two. The biadditive pairing
$s(x)v(y)-s(y)v(x)$ in $\Z/2\Z$ is alternating and takes the value
one at $(-1,2)$. Thus $d_2z\ne0$, while $2d_2z=0$ since $(-1)^2=1$.
The class of $z$ in $B_2$ has order two. We therefore avoid the
integral symbol inversion assertion on p.~399 of \cite{BBDR}.

A transfer addresses a possible change of convention for (C).
Suppose the bottom boundary instead uses a biadditive pairing
$e:F^\times\times F^\times\to W'_2$ with $e(x,y)=-e(y,x)$.
Use primes for the resulting recursion, leaving the periods fixed.
We construct maps $D_n:W_n\to W'_n$ satisfying $D_nd_n=2d'_n$
for every $n\ge2$. Since $2e(x,x)=0$, there is a homomorphism
$D_2:W_2\to W'_2$ carrying $x\wedge y$ to $2e(x,y)$.
Evaluating at $(1-x)\wedge x$ proves the identity on each generator
in weight two. Given $D_n$ with $D_nd_n=2d'_n$, define
\[
 T_n:B_n\longrightarrow B'_n,\qquad
 (w,v)\longmapsto(D_nw,2v),\qquad
 D_{n+1}=T_n\tens\operatorname{id}_{F^\times}.
\]
Indeed the image of $(d_n z,\Pm_n(z))$ under $T_n$ is
$(d'_n(2z),\Pm_n(2z))$, so $T_n$ is well defined. Consequently
\[
 D_{n+1}d_{n+1}\langle x\rangle
  =T_n(\overline{\langle x\rangle}_n)\tens x
  =2\overline{\langle x\rangle}'_n\tens x
  =2d'_{n+1}\langle x\rangle .
\]
This establishes the induction with the same factor two in every
weight. Also $T_n$ sends $M_n$ into $M'_n$. Given (C) for this
primed system, the map $\frac12\Psi'_n T_n$ on $M_n$ satisfies
\eqref{eq:diagram}. Its image is a subgroup of the finitely generated
abelian group $\frac12\im\Psi'_n$, hence finitely generated. The
transfer itself leaves the comparison for the chosen primed system
as an input.

\subsection{Denominators in the comparison map}\label{sec:denominator}

There are two ways to order the quantifiers in a statement about
cycle periods. We record the distinction because it determines
how much of \cite[Theorem~4.7]{BBDR} the determinant argument uses.
For a fixed $F$ and $n$ write $P(z)=\Pm_n(z)$ and $\Lambda=\Lambda_n$.
Consider
\begin{align}
 &\forall z\in Z_n\ \exists b_z\in\Z\setminus\{0\},\quad
                     b_zP(z)\in\Lambda, \label{eq:pointwise}\\
 &\exists b\in\Z\setminus\{0\}\ \forall z\in Z_n,\quad
                     bP(z)\in\Lambda. \label{eq:uniform}
\end{align}

\begin{proposition}\label{prop:denominators}
Under \textup{(B)}, \eqref{eq:pointwise} is equivalent to existence
of an additive comparison satisfying \eqref{eq:diagram}.
It is unique and injective. Under the same assumption
\eqref{eq:uniform} is equivalent to \textup{(C)}, including finite
generation. If \textup{(B)} and \eqref{eq:pointwise} hold in every
weight, all conclusions of Theorem~\ref{th:Z} except the assertion
of finite generation follow.
\end{proposition}
\begin{proof}
The basis argument at the start of Lemma~\ref{lem:coordinates}
uses (B) alone. It gives a bijection from $A_{n,\Q}$ to
$\Q\Lambda$ by $r_{n,\Q}$. The condition in \eqref{eq:pointwise}
says exactly that $P(Z_n)\subseteq\Q\Lambda$. Hence
\[
 \Psi_n(\bar z)=r_{n,\Q}^{-1}\bigl((n-1)!\,P(z)\bigr)
\]
is defined, is additive and factors through $M_n$. Its kernel on
$M_n$ is zero by the definition of $H_n$. The regulator's injectivity
gives uniqueness. Conversely the diagram puts $(n-1)!\,P(z)$ in
$\Q\Lambda$, and division by this nonzero integer gives the desired
membership for $P(z)$.

If $\im\Psi_n$ is generated by $u_1,\ldots,u_s$, choose $a_i\ne0$
with $a_i r_{n,\Q}(u_i)\in\Lambda$. For any cycle, express its image
as an integral combination of the $u_i$ and apply the diagram.
Then $b=(n-1)!\prod_i a_i$ works in \eqref{eq:uniform}.
Conversely a uniform $b$ gives \eqref{eq:pointwise}. For the map just
constructed, $u\mapsto b\,r_{n,\Q}(u)$ embeds $\im\Psi_n$ into
$\Lambda$, since the image of a cycle under this composite is
$(n-1)!\,bP(z)$. A subgroup of a finitely generated free abelian
group is finitely generated.

For the last assertion use the unique diagrams in the argument of
Section~\ref{sec:rank}. The splittings use rational coordinates of
cycle periods, which follow from \eqref{eq:pointwise}. The period
columns produced by the restriction theorem are independent, so
their comparison images give a rational basis. The change of basis
uses a single finite matrix over $\Q$. Its determinant is rational
without any simultaneous bound on denominators of other cycles.
\end{proof}

\paragraph{Rational comparison via the symbol complexes.}
For clarity we describe the weaker implication furnished by
the rational comparison in \cite[\S5]{deJeu}.

Set $\ell(x)=1\tens x\in\Q\tens_\Z F^\times$. Write $E_n$ for the first term of a rational symbol complex and
$\phi_n:\Ff\to E_n$ for its symbol map. Use the first differentials
of the modified complexes in \cite[Remark~3.19, p.~19]{BdJ}.
In weight two this gives exactly $(1-x)\wedge x$ after rationalization.
Above weight two it sends the symbol for $x$ to
$\phi_{n-1}(\langle x\rangle)\tens\ell(x)$.
There is no preceding term, so the kernel represents $H^1$.
The comparison facts used in this check are an injection of this
$H^1$ into $K_{2n-1}(F)_\Q$ and a regulator formula on cycles giving
a fixed nonzero rational multiple of $P$ in all coordinates.
See \cite[Propositions~4.1 and~5.1, Remark~5.2]{deJeu} for the rational
comparison and the modification of the period. We give the deduction
explicitly to separate it from the integral boundedness issue.

In weight two every element of $Z_2$ maps into $H^1$ by the
exterior boundary formula. Its period lies in $\Q\Lambda_2$ by
the regulator formula. A member of $H_2$ has zero period at every
embedding. Borel injectivity on the rational group kills its
$K$-class, so injectivity on $H^1$ kills the symbol class itself.
Thus $\phi_2$ factors through $B_2$. If $\phi_{n-1}$ factors through
$B_{n-1}$ by $\bar\phi_{n-1}$, the new differential satisfies
\[
 D_n\phi_n=(\bar\phi_{n-1}\tens\ell)d_n
\]
on each generator, hence on $\Ff$. This puts the image of $Z_n$
in $H^1$ and its periods in $\Q\Lambda_n$. For $z\in H_n$ the same
two injectivity statements give $\phi_n(z)=0$. This supplies the
factorization through $B_n$ needed at the next step. No surjectivity
of the map from $H^1$ onto $K$-theory enters the induction.

The integral argument in \cite[Remark~5.4]{deJeu} additionally
uses control of torsion by bounded exponents. We use
\cite[Theorem~4.7]{BBDR} directly for finite generation and the
precise factorial in the stated conventions. The calculation above
does not rebuild the integral comparison from the rational one.

\section{The formal coalgebra and its realization}\label{sec:formal}

The proof of Theorem~\ref{th:G} uses two properties of the formal
coalgebra. We need an upper bound on the dimension of the kernel of
the full cut, and we need certain period values to respect relations
among classical symbols. Proposition~\ref{prop:tests} states these
requirements precisely. We first construct the quotient on which to
test them. The order of the operations matters. We keep logarithms
when defining the relations and remove them only when measuring depth.

\subsection{Lists, logarithms and the two cuts}
All vector spaces here are rational. To define the relations we work
over an infinite field $E$ of characteristic zero. This includes $F$
and the successive rational function fields used below. We reserve
$G(E)=\Q\tens_{\Z}E^\times$ for the space of formal logarithms and
write $G=G(F)$. Set $\ell(x)=1\tens x$ for $x\ne0$ and $\ell(0)=0$.
In particular $\ell(-1)=0$ because $-1$ is torsion. Assigning
$\ell(0)=0$ is a convention for coincident entries. We use the identity
$\ell(xy)=\ell(x)+\ell(y)$ only for $x,y\in E^\times$.

A list $(x_0,\ldots,x_n)$ has weight $n$. In weight one the
identification with $G(E)$ and its inverse are
\[
  \Cor(x,y)\longmapsto\ell(y-x),\qquad
  \ell(u)\longmapsto\Cor(0,u)\quad(u\in E^\times).
\]
The first rule respects translation, reversal and the vanishing
relations on $(0,0)$ and $(1,0)$. Both rules respect the relation
$\Cor(0,uv)=\Cor(0,u)+\Cor(0,v)$ for units $u,v$. Translation
reduces every pair to $(0,y-x)$, so the composites are the identity
on generators, including equal pairs, whose class is zero.

For $n\ge2$ let $\mathcal A_n(E)$ be the rational vector space on
lists of length $n+1$ modulo cyclic rotation, translation of all entries
by a common scalar, multiplication of all entries by a common nonzero
scalar, and vanishing of $(0,\ldots,0)$ and $(1,0,\ldots,0)$.
These are the higher affine relations of \cite[\S2.1]{CMRR}. They imply
vanishing whenever all but at most one entry are zero, and hence also
when all but at most one have the same value. We use the same notation
for a list before and after imposing further relations, indicating the
space if needed. Set $\mathcal A_1(E)=G(E)$.

For the weight-one identification and the cobracket we follow
\cite[Lemmas~1--2 and (12)]{CMRR}. Read subscripts cyclically
in a word of length $n+1$. The full cut is
\begin{equation}\label{eq:cut}
 \delta\Cor(x_0,\ldots,x_n)
 =\sum_{j=0}^n\sum_{h=1}^{n-1}
 \Cor(x_j,\ldots,x_{j+h})\wedge
 \Cor(x_j,x_{j+h+1},\ldots,x_{j+n}).
\end{equation}
A term has weights $(h,n-h)$. Each factor contains the pivot $x_j$.
Weight one has empty cut. We identify exterior products over $\Q$
with antisymmetric tensors by $u\wedge v\mapsto u\tens v-v\tens u$.
Composing this injection with the exterior quotient multiplies by two.

\paragraph{Descent to the affine spaces.}
Rotation permutes pivots and translation fixes each summand.
For a sparse list, both children of weight at least two are sparse.
If a child has weight one its partner is still sparse unless $n=2$.
In the latter case pairs involving a repeated value give zero and the
two surviving edge logs, when both nonzero, agree. Their wedge vanishes.

Consider scaling by $b\in E^\times$. For $n>2$ the only potential
change comes from pairs. Collect terms having the same long child
$U=\Cor(x_j,\ldots,x_{j+n-1})$. In the orientation with $U$ on the
left, the right factor is
\[
 \ell(x_{j+n}-x_j)-\ell(x_{j+n}-x_{j+n-1}).
\]
If both differences are nonzero the two added $\ell(b)$'s cancel.
If precisely one difference is zero, collect the errors over each
maximal cyclic run of equal values. Omitting any one occurrence from
the run gives the same long word up to rotation. The error at entry
to the run therefore cancels the error at exit. A constant list has
zero cut. In a triangle with distinct vertices the three exterior
products are cyclic products of edge logs. Adding $\ell(b)$ to each
edge gives a telescoping sum of cross terms. Triangles with repetitions
were dealt with by sparsity. This proves descent also on the diagonals.

\begin{lemma}[Two cuts]\label{lem:jac}
The affine full cut satisfies the co-Jacobi identity.
\end{lemma}
\begin{proof}
Pair the three outputs with linear functionals $f,g,h$. Write $T(U,V,W)$
for the determinant of their values on the three words, with the words
as columns. It is alternating, unchanged under a cyclic permutation of
the columns, and invariant under rotation within each column. A singleton
has value zero. If $U$ splits into $P,Q$, the contribution from cutting
$U\wedge V$ again is $T(P,Q,V)$. A split of $V$ gives the negative
of the analogous expression with $U$ last. This is precisely the dual
Jacobi sum, by expansion of the determinant.

In this proof juxtaposition denotes concatenation, including possibly
empty strings. For the same pivot $x$ twice, split the remaining list
into $a b c$. The two resulting terms are
$T(xa,xb,xc)-T(xb,xc,xa)=0$. For distinct pivot \emph{positions},
write the cyclic list as $x A y B$, with $x$ cut first. Splitting at
the second pivot before or after the location of the first gives the
following four sums.
\begin{align*}
 O(x,A,y,B)&=\sum_{B=d e v}T(yd,ye x A,xv),\\
 P(x,A,y,B)&=\sum_{B=b v,\ A=p q}T(yb x p,yq,xv),\\
 X(x,A,y,B)&=\sum_{A=u a,\ B=b v}T(yb,yv x a,xu),\\
 I(x,A,y,B)&=\sum_{A=u p q}T(yB x p,yq,xu).
\end{align*}
Their combination is $O+P-X-I$. To see the exhaustion, a first
cut with $y$ in its first child splits $B=bv$. The second cut splits
$b x A$ either in $b$ or in $A$, giving $O$ or $P$. With $y$ in the
second child, split $A=u a$ and then $B x a$, giving $X$ or $I$.
The split before $x$ and the split after $x$ are distinct choices.
Interchange $(x,A)$ with $(y,B)$. Rotation of $ye x A$ to $x A y e$
and a cyclic permutation of the columns turn $O$ into the interchanged
$I$. In $P$, rotate $yb x p$ to $xp y b$ and exchange the last two
columns. This gives the negative of the interchanged $P$. In $X$,
rotate $yv x a$ to $xa y v$ and exchange the first and third columns.
This gives the negative of the interchanged $X$. Thus the total is
antisymmetric in the ordered pivot positions. Summing over both orders
gives zero even when the values at the two positions agree. Tests by
three linear functionals separate tensors since each tensor uses only
a finite-dimensional subspace.
\end{proof}

\subsection{Specialization and the recursive relations}
We follow \cite[\S\S2.2--2.3, Remark~4, Lemmas~5 and~7,
Corollaries~8--9]{CMRR}, spelling out the cancellation at repeated
entries and the choice of uniformizer for the formalization.

Use the valuation $v$ of $t-a$ at a finite point $a$ of $E(t)$, with
uniformizer $\pi=t-a$. Set $v(0)=+\infty$ and write
$\operatorname{res}$ for reduction. A nonconstant list $L=(x_i)$ has a normalization
\[
 e=\min_{i,j}v(x_i-x_j),\qquad y_i=\pi^{-e}(x_i-x_0).
\]
The $y_i$ are integral and have at least two distinct residues. For
$n\ge2$ let $\operatorname{Sp}_a L$ be the word on these residues,
and let constant lists specialize to zero. Changing the center or the
unit multiple of $\pi$ changes the normalized residues by a common
affine transformation. Thus this is well defined on $\mathcal A_n$.
For a logarithm use $\ell(\operatorname{res}(\pi^{-v(x)}x))$ for
$x\ne0$. Here we have fixed the uniformizer. Taking leading units
is multiplicative, so this defines a linear specialization on $G$.

\begin{lemma}[Specialization of a cut]\label{lem:spec-cut}
Specialization commutes with the full cut on the affine presentation.
\end{lemma}
\begin{proof}
In weights at least two normalize the parent first, which leaves its
class and full cut unchanged. For a subword $U$ let $g(U)$ denote
the class of its entrywise reduction and $f(U)$ its specialization.
On pairs with unequal residues these are both the logarithm of the
residue difference. In higher weights they agree whenever at least
two residues differ. Write $e(U)=f(U)-g(U)$. Its support consists
of arcs whose residues are constant. Both children cannot have
constant residues, since they cover the parent and share a pivot.
Consequently the difference of the two calculations is a sum of
$e(U)\wedge g(V)$ and $g(U)\wedge e(V)$.

Consider a first child $U=x A y$ with constant reduction in the cyclic
parent $x A y B$. Its partner is $x B$. Cutting instead at $y$
gives first child $y B$ and second child $y x A$. The $e$-values
agree by cyclicity, while the two $g$-values agree because $x$ and
$y$ have the same residue. The two wedges cancel. This is a bijection
between the exceptional first and second children, including the case
of an empty interior $A$. Singletons may be inserted with value zero.
This proves the identity.
\end{proof}

Define $R_1(E)=0$. Having defined $\Lcal_j(E')=\mathcal A_j(E')/R_j(E')$
for $j<n$ over all fields in use, set
\begin{align*}
 Q_n(E')&=\big\{v\in\mathcal A_n(E'):\ 
       \delta v=0\text{ in }\bigwedge\nolimits^2
              (\textstyle\bigoplus_{j<n}\Lcal_j(E'))\big\},\\
 R_n(E)&=(\operatorname{Sp}_0-\operatorname{Sp}_1)Q_n(E(t)),
 \qquad \Lcal_n(E)=\mathcal A_n(E)/R_n(E).
\end{align*}
The image here is already a subspace. Thus an entire relation can
be witnessed by one family. The cut in this definition retains the
logarithm summand, including when $n=2$.

\begin{proposition}[Stability of the recursion]\label{prop:recursion}
Specializations at finite points induce maps on all the quotients,
and the full cut descends to $\Lcal(E)=\bigoplus_{n\ge1}\Lcal_n(E)$.
\end{proposition}
\begin{proof}
We induct on $n$ simultaneously over all infinite fields in use.
The assertion in weight one follows from multiplicativity of leading
units and the empty cut. Assume the assertion in every lower weight.
By Lemma~\ref{lem:spec-cut}, specializing $v\in Q_n(E(t))$ gives
an element of $Q_n(E)$, since the proper factors have lower weight.
It follows that $\delta$ kills $R_n(E)$ after projection to the lower
quotients. This proves descent of the cut in weight $n$. The co-Jacobi
identity then follows from Lemma~\ref{lem:jac}.

For the other assertion we will use
$\operatorname{Sp}_a v-\operatorname{Sp}_b v\in R_n(E)$ at
\emph{any} two finite points. For $a=b$ this is zero. Otherwise
substitute $t=a+(b-a)u$. The kernel condition is invariant under a
field isomorphism. To verify that invariance, in weight one transport
the logarithm. At each higher weight extend the isomorphism to
coefficients of rational functions, fixing the new variable. It
then commutes with the two marked specializations, and the lower
weight cut condition is preserved. This proves the assertion by the
definition of $R_n$. In the substitution at hand, the change of
uniformizer by the factor $b-a$ does not affect the specialized
weight-$n$ word.

Now take $v\in Q_n(E(t)(u))$. Write $S_b$ for specialization of $u$
at $b$ and $T_s$ for specialization of $t$ at $s$. We must show
$T_s(S_0-S_1)v\in R_n(E)$. Choose $a\in E$ so that the two identities
$T_aS_bv=S_bT_av$ hold for $b=0,1$, using the exchange of variables
to read the right side. Here is why the choice exists. Represent the
finite sum by words and subtract the first entry from every entry
of each list. This removes any common pole. For each nonzero difference of their entries
factor out the power of $u-b$ from its numerator and denominator over
$E(t)$. Avoid the zeros and poles of the finitely many nonzero leading
coefficients and all coefficient denominators in these expressions.
Then $t=a$ preserves the orders of the differences and specializes
their leading coefficients. Equivalently the same normalizing power
works in both orders and produces the same final residues. Identically
zero differences remain zero. The finitely many exclusions cannot
exhaust $E$. No such commutation at the prescribed $s$ is assumed.

We have the identity
\[
 T_s(S_0-S_1)v=(T_s-T_a)S_0v-(T_s-T_a)S_1v+(S_0-S_1)T_av .
\]
Each intermediate family $S_0v,S_1v,T_av$ satisfies the required
kernel condition by the lower weight hypothesis and the cut identity.
The first two terms belong to $R_n(E)$ by the two-point argument,
the last by definition. This proves specialization of all generators
in the current weight and closes the induction.
\end{proof}

All these relations are homogeneous. In particular, taking the sum
of the relation spaces in the free direct sum and then restricting to
one weight gives exactly the same quotient as the recursion in that
weight. Indeed projection to weight $n$ kills every homogeneous
generator of a different weight. Conversely every weight-$n$ relation
was included. Thus the comparison sends each tuple to the class of
the same tuple, with no change of order or coefficient.

There is a useful distinction between the two index conventions.
For $n\ge2$, the object called \code{R n F} in the formalization
contains the relations through weight $n$. Its weight-$n$ summand
is our $R_n(F)$, called \code{degreeRel F (n-1)}. In particular the
test for admission of a family in weight $n$ uses the cumulative
relations through $n-1$ over $F(t)$. The logarithm space occurs as
a separate summand in the target of that test.

\subsection{The truncated cobracket and the depth filtration}
Return to $E=F$. The projection $\Lcal\to\LL=\Lcal/\Lcal_1$ is
a coalgebra map because the cut of any logarithm is zero. The induced
cut $\db$ deletes all terms with a logarithm factor. For $n\ge2$
we identify the underlying spaces in that weight and write
\[
 P_n^{\mathrm{full}}=\Ker(\delta|_{\Lcal_n})
       \ \subseteq\ K_n^{\mathrm{tr}}=\Ker(\db|_{\LL_n}).
\]
With the conventions of \cite[Definition~16 and (23)]{CMRR},
define the formal integral and classical symbol by
\begin{align*}
 I^{\Lcal}(x_0;x_1,\ldots,x_n;x_{n+1})
   &=\Cor(x_1,\ldots,x_{n+1})-\Cor(x_0,\ldots,x_n),\\
 \Li_n^{\Lcal}(a)&=-I^{\Lcal}(0;1,0^{n-1};a).
\end{align*}
Here $0^s$ denotes a string of $s$ zeros. For $n\ge2$ the second
correlator vanishes by sparsity. The image of the resulting
$-\Cor(1,0^{n-1},a)$ is $[a]_n$. By \cite[(23), Proposition~27 and Corollary~30]{CMRR},
the depth filtration defined by counting the nonzero interior entries
of these integrals agrees with the span of multiple polylogarithms
of the corresponding depth. The next lemma relates this filtration
to the number of nonzero entries of a correlator.

The distinction between the two kernels already appears in weight
two. There $\db=0$, whereas the full cut of $[x]_2$ is
$\ell(x)\wedge\ell(1-x)$. Only the full kernel is subject to the
dimension bound below.

\begin{lemma}[Counting nonzero entries]\label{lem:tuples}
In weight $n\ge2$ the span of the projected integrals $I^{\Lcal}(0;L;a)$
with $a\ne0$ and at most $k$ nonzero entries in $L$ is exactly
the span of the correlators with at most $k+1$ nonzero entries.
In particular $\D_0\LL=0$.
\end{lemma}
\begin{proof}
The endpoint $a=0$ would contribute zero by cyclic rotation of the
same list. The two terms of an integral have at most $k+1$ and $k$ nonzero
entries respectively. For the reverse inclusion let $k=0$ first.
Both spans are zero by sparsity. Suppose the reverse inclusion holds
with bound $k-1$ and take a tuple with at most $k+1$ nonzero entries.
The zero tuple vanishes. Otherwise rotate a nonzero entry to the
end, say $a$, and write the class as
\[
 \Cor(L,a)=I^{\Lcal}(0;L;a)+\Cor(0,L).
\]
The first term is allowed at depth $k$. The last tuple has at most
$k$ nonzero entries and hence lies in depth $k-1$ by the induction
hypothesis. The defining spans increase with $k$, giving the claim.
\end{proof}

\subsection{Arithmetic and complex inputs}
All conditions below refer to the same objects and maps. The
comparison uses two preprints of Kupers, Rudenko and Sierra
\cite{KRS1,KRS2}.

\begin{hypothesis}[Realization data]\label{hyp:cor}
There are rational vector spaces $C,D$ with correlators $c$ on lists
in $F$ and $d_{\C}$ on lists in $\C$, a linear map
$\Delta:C\to C\tens C$ and a linear map $\rho:C\to\Lcal$.
The following hold.
\begin{enumerate}
\item[\textup{(G)}] The nonconstant lists of length at least two
generate $C$. If $x,y$ are lists of length $n+1$, $n\ge1$, $x$ has
distinct entries and $y$ is nonconstant, then $c(x)-c(y)$ belongs to the
span of
\[
 c\left(0,\frac{x_{i_1}-x_{j_1}}{y_{i_1}-y_{j_1}},\ldots,
             \frac{x_{i_n}-x_{j_n}}{y_{i_n}-y_{j_n}}\right)
\]
over choices of $n$ distinct unordered edges $\{i_h,j_h\}$ with
nonzero denominators.
\item[\textup{(T)}] Fix $s\in\Q^\times$. On lists of length at least two
with distinct entries, $\Delta c$ is given by \eqref{eq:cut} with $c$
for $\Cor$ and $u\wedge v$ represented by $s(u\tens v-v\tens u)$.
\item[\textup{(R)}] The map $\rho$ is injective and sends $c(x)$ to
the formal word $\Cor(x)$ for every list of length at least two,
including repetitions.
\item[\textup{(K)}] Write $C_n$ for the span of length $n+1$ words.
For every $n\ge2$ there exists a rational linear isomorphism
\[
 A_{n,\Q}\simeq C_n\cap\Ker\Delta .
\]
\item[\textup{(E)}] For every embedding $\sigma:F\hookrightarrow\C$
there is a linear map $e_\sigma:C\to D$ carrying $c(x)$ to
$d_{\C}(\sigma x)$ entrywise for lists of length at least three.
\item[\textup{(H)}] There are $\Q$-linear $p_n:D\to\R$ and nonzero
real $\lambda_n$ for $n\ge4$ such that, whenever $0<|z|<1$,
\begin{equation}\label{eq:periodK}
 p_n\big(-d_{\C}(1,0^{n-1},z)\big)
 =\lambda_n(2\pi\ii)^{n-1} L_n^\#(z),
\end{equation}
where
\[
 L_n^\#(z)=4^{1-n}
 \sum_{\substack{0\le a\le n-2\\a\ {\rm even}}}
 \binom{2n-a-3}{n-1}\frac{2^{a+1}}{(a+1)!}
 \,\epsilon_{n-a} P_{n-a}(z)\log^a|z|.
\]
\end{enumerate}
\end{hypothesis}

For the arithmetic interpretation take $C=\GG(F)$ and $D=\GG(\C)$
from \cite{KRS1}, and extend correlators by zero on constant lists.
Translation and the all-zero relation justify this extension in the
formal target. One may set $s=1$. For (G) the support of the
decomposition in \cite[Theorem~C.a(4) and Proposition~2.26]{KRS1}
suffices, since a spanning tree uses distinct unordered edges.
Condition (T) is \cite[Theorem~C.b]{KRS1}. The word map of
\cite[Theorem~7.28]{KRS1} is the map proved to be an isomorphism over
number fields in \cite[Corollary~7.13]{KRS2}. This is the substantive
arithmetic assertion behind (R).

Condition (K) uses the full primitive calculation of
\cite[Theorem~5.12 and p.~62]{KRS2}. In this graded model the
span $C_n$ is the entire homogeneous component, by homogeneous
generation. The dimension of the full kernel is also stated in
the first sentence of \cite[Corollary~C]{KRS2}.
Condition (E) is the field functoriality in
\cite[\S4.4.1]{KRS2}. For (H) compose projection to weight $n$ on
$D$ with the real period of \cite[\S7.1 and Lemma~7.4]{KRS2}.
The phase in \eqref{eq:periodK} makes its right side real. One scalar
per weight must work for all arguments and embeddings.

\begin{lemma}\label{lem:distinct}
Conditions \textup{(G)}, \textup{(T)} and \textup{(R)} give an
isomorphism of the underlying vector spaces $C\simeq\Lcal$ that
identifies full kernels in every weight.
\end{lemma}
\begin{proof}
For a fixed nonconstant $y$, choose $x$ avoiding the diagonal hyperplanes
and every equality of ratios corresponding to two different unordered
edges with nonzero denominators. For edges $\{i,j\}$ and $\{k,l\}$ the excluded equation is
\[
 (y_k-y_l)(X_i-X_j)-(y_i-y_j)(X_k-X_l)=0.
\]
A vertex of the first edge absent from the second has coefficient
$\pm(y_k-y_l)\ne0$. Multiplying these forms and the diagonal
differences gives a nonzero polynomial. It cannot vanish at every
point of an infinite field. For one variable this is the root bound.
For several variables choose a nonzero coefficient in the final
variable, apply the lower-dimensional assertion to the variables of
that coefficient, then avoid the finitely many roots in the final
variable. This gives the desired $x$. The entries in every
surviving ratio list are then distinct, including the initial zero.
Condition (G) implies generation by distinct lists. This explains the
edge qualification needed in the argument of
\cite[Proposition~7.5]{KRS1}, since reversing an edge preserves its ratio.

In particular, the span of distinct-list words contains $c(y)$ for
every nonconstant $y$. Indeed it contains $c(x)$ and every term in
the specified expression for $c(x)-c(y)$. This works separately at
each length. The image of $\rho$ contains every formal word, hence
the entire target. Injectivity is part of (R). The same argument in each weight gives $\rho(C_n)=\Lcal_n$.
It follows from (T) on the distinct lists and linearity that
\[
       (\rho\tens\rho)\Delta=s\,\delta\rho
\]
on all of $C$, with the tensor convention of \eqref{eq:cut}.
In particular the equality now holds on repeated words. Since
$s\ne0$ and $\rho\tens\rho$ is invertible, either kernel is carried
onto the other by the appropriate direction of the isomorphism.
\end{proof}

\subsection{Two sufficient tests on the formal quotient}\label{sec:twotests}
The following two conditions suffice for the depth argument.
Fix a number field $F$ and put $X=X_1$, so the radius at each embedding is $1/4$. Write
$U_n$ for the real function in \eqref{eq:corrected}. Define
\[
 \begin{array}{lll}
 S_n:\Q^{(X)}\longrightarrow K_n^{\mathrm{tr}},&
       e_x\longmapsto [x]_n,\\[2pt]
 V_n:\Q^{(X)}\longrightarrow\R^{\Sigma_n},&
       e_x\longmapsto (U_n(\sigma x))_{\sigma\in\Sigma_n}.
 \end{array}
\]
The domain consists of functions of finite support. The first map
lands in the asserted space since a truncated split of a classical
tuple leaves at least one sparse child. Indeed there are at most two
nonzero entries before the split, at most three afterward, and each
nonvanishing child would need at least two.

\begin{proposition}[Reduction to two tests]\label{prop:tests}
All the conclusions of Theorem~\ref{th:G} follow from the following
two assertions about this formal quotient.
\begin{enumerate}
\item[\textup{(I)}] For every $n\ge2$, the full kernel
$P_n^{\mathrm{full}}$ is finite dimensional with
$\dim_{\Q}P_n^{\mathrm{full}}\le m_n$.
\item[\textup{(II)}] For every $n\ge4$,
$\Ker S_n\subseteq\Ker V_n$.
\end{enumerate}
\end{proposition}

\begin{proof}
The second test is a functional equation on classical symbols alone.
For weights two and three, Appendix~\ref{app:low} supplies the same
inclusion. Define $p(S_nc)=V_nc$. If $S_nc=S_nc'$ then $c-c'$ is in
$\Ker S_n$, so $V_nc=V_nc'$. This proves the rule well defined on
$\im S_n$. It is rational linear. Extend a basis of the image to a
basis of $K_n^{\mathrm{tr}}$ and set $p$ equal to zero on the added
vectors. We have obtained a rational linear map on the entire
truncated kernel without using the claim that classical symbols span it.
Conversely any such extension proves the inclusion by applying it
to a relation. In particular there is no linear-independence hypothesis
on the image of the classical symbols.

Every $X_\eta$ lies in $X$, so restriction gives the required values
for any smaller window. Scalar extension followed by the ordinary
multiplication $\R\tens_\Q\R\to\R$ gives the real-linear maps on
$\R\tens_\Q K_n^{\mathrm{tr}}$. In Section~\ref{sec:sim} the only
inputs from the arithmetic interpretation will be these values
and (I). The tensor and recovery arguments there prove
\eqref{eq:sim} under precisely those conditions. The proof in
Section~\ref{sec:depth} then gives the stated depth conclusions.
\end{proof}

\paragraph{Derivation from the realization hypotheses.}
For (I), Lemma~\ref{lem:distinct} transports the full kernel in each
weight. Condition (K) identifies its dimension with the dimension
of $A_{n,\Q}$ and the rank clause of (B) gives $m_n$. For (II), suppose
$\sum_x a_x[x]_n=0$. In weight $n\ge4$ the projection away from
weight one is an isomorphism of the underlying degree-$n$ spaces.
Apply the inverse of $\rho$, then $e_\sigma$, then $p_n$. Since
$\rho$ sends every arithmetic word to its formal namesake, this gives
\[
 0=\sum_x a_x p_n\big(-d_\C(1,0^{n-1},\sigma x)\big)
   =\gamma_n\sum_x a_x U_n(\sigma x),
 \qquad
 \gamma_n=\lambda_n (2\pi\ii)^{n-1}\epsilon_n
          4^{1-n}2\binom{2n-3}{n-1}.
\]
Indeed $1/4<|\sigma x|<3/4$, so (H) applies. In the sum defining
$L_n^\#$ all log powers are even. Hence $\epsilon_{n-a}=\epsilon_n$
in each term, and division by the $a=0$ coefficient gives
\eqref{eq:corrected}. For odd $n$ the phase is $\ii^{n-1}$ and for
even $n$ it is $\ii^n$, in both cases a real sign. Thus $\gamma_n$
is real and nonzero. Cancellation works separately at every embedding.
We never need the assertion that the complex period is injective.

Section~\ref{sec:weaker} gives a second derivation of the two tests
that avoids assuming injectivity of the formal realization.

\section{Restriction on a finite product grid}\label{sec:restriction}
We consider the restriction of functions on a finite product
to the solutions of a single equation. Each summand may depend
arbitrarily on a bounded number of variables. A \emph{label} is a position in the
product. Repeating a variable in a monomial counts as using that
label once. No regulator or realization hypothesis enters this section.

\begin{definition}
Let $N\ge2$, $r=4N+2$ and let $I$ be a disjoint union of three
blocks $I_A,I_B,I_C$ of size $r$. Write $S=\prod_{i\in I}S_i$ for a
product of nonempty finite sets in $\OF\setminus\{0\}$. Set
\[
 A(u)=\prod_{i\in I_A}u_i,\quad
 B(u)=\prod_{i\in I_B}u_i,\quad
 C(u)=\prod_{i\in I_C}u_i.
\]
Let $V_N(S)$ be the sum of the spaces of real functions depending on
$u_T$ for individual subsets $T\subseteq I$ of size at most $N$.
An admissible triple $(a,b,c)$ consists of nonzero pairwise coprime
algebraic integers, positive at each real embedding, such that every
prime of norm two divides $abc$.
\end{definition}
Use $J=\{0\}\sqcup\{(m,\sigma):2\le m\le N,\ \sigma\in\Sigma_m\}$,
$f_0=1$ and $f_{m,\sigma}(x)=P_m(\sigma x)$. 

\begin{theorem}[Finite restriction]\label{th:grid}
Fix $\eta>0$ and a finite family of admissible triples. There is one
grid $S$ on which the following holds for each triple in the family.
If $G_j\in V_N(S)$ and
\begin{equation}\label{eq:grid}
 \sum_{j\in J} f_j(x)G_j(u)=0\qquad
 \text{whenever }\ aA(u)+bB(u)=cC(u),\quad
 x=\frac{aA(u)}{cC(u)}\in X_\eta,
\end{equation}
then each $G_j$ vanishes on the entire grid. We may further require
that elements chosen at distinct labels are coprime in $\OF$.
\end{theorem}

The conclusion concerns each row sum $G_j$. Decompositions into
functions of subsets need not be unique. Taking a common grid for the
family will allow polynomial interpolation in the coefficients. The
determinant argument needs only $(1,1,2)$.

To prove Theorem~\ref{th:grid}, we first bound the squared
restriction norm from below on a continuous product. A cross term
of the square depends on the union of two supports, hence on at
most $2N$ prescribed labels apart from the common period functions.
The transfer in Section~\ref{sec:count} requires a count uniform
in those labels, even for functions concentrated on a single
assignment. For $s$ prescribed labels the count needs $r\ge2s+2$,
which explains the choice $r=4N+2$.

\subsection{A common box and the equation measure}

Write $E=F_\infty=\R^{r_1}\times\C^{r_2}$, and identify an element of
$F$ with its archimedean tuple. All multiplicative operations on $E$
are componentwise. We normalize additive measure $dz$ by the coordinates
of an integral basis of $\OF$. Thus the lattice of integers has
covolume one. Use real and imaginary coordinates in each complex factor
when describing rectangles and polynomials.

For every triple choose
\[
 \alpha=\log(c/(2a)),\qquad \beta=\log(c/(2b)),\qquad
 h^*=(\alpha,\beta,0).
\]
Take real logarithms at the real places and arguments in $(-\pi,\pi]$
at the complex places. This is where positivity of the coefficients
is used. Choose a common $R>1$ larger than all absolute real parts of
these logarithms. Define $K\subset E$ by the inequalities
\[
 |\Re u_\sigma|\le R\quad(\text{all places}),\qquad
 |\Im u_\sigma|\le 2\quad(\text{complex places}).
\]
Write $\norm{\cdot}_K$ for the norm with unit ball $K$. We have
$\norm{h_g^*}_K<2$ for $g=A,B,C$, since $\pi<4$. The map
$u\mapsto z=\exp u$ is a diffeomorphism on a neighborhood of $K$
onto its image since $2<\pi$. In each position use the same box
$Z_i=Z=\exp K$ and the same probability law $d\mu_i=\rho(z)\,dz$,
where $\rho$ is smooth, supported on $Z$ and positive in its interior.
For instance take a product of one-dimensional bumps in the rectangle,
transport it by the coordinate change and normalize. Write $\mu_U$
for the product law on the labels in $U$, using the same notation
after a change to log coordinates.

For $z_i=\exp u_i$ set $h_g=\sum_{i\in I_g}u_i$. Thus
$A(z)=\exp h_A$ and likewise for the other blocks. For the present
triple write
\[
 D(z)=aA(z)+bB(z)-cC(z),\qquad x=x(z)=aA(z)/(cC(z)).
\]
In a neighborhood of $h^*$ the totals satisfying $D(z)=0$ have the
parametrization
\begin{equation}\label{eq:totals}
 h_A=t+\alpha+\log(2x),\qquad
 h_B=t+\beta+\log(2(1-x)),\qquad h_C=t .
\end{equation}
Here $(t,x)$ ranges near $(0,1/2)$ in $E^2$, with $1/2$ denoting the
diagonal tuple. Both logarithms are the local germ at $1$ that vanishes
there. The inverse reads $t=h_C$ and $x=(a/c)\exp(h_A-h_C)$.
We will use the parametrization near the given totals only. No
global choice of a logarithm of a product is required.

\begin{lemma}[Completion of prescribed labels]\label{lem:grid-completion}
Fix any $W\subset I$ with $|W|\le N$ and arbitrary values
$u_W\in K^W$. One can attain the totals $h^*$ with all remaining
labels in the interior of $\frac12 K$. One can then vary $(t,x)$
near $(0,1/2)$ and all but one remaining label in each block
independently.
\end{lemma}
\begin{proof}
In block $g$, distribute $h_g^*-\sum_{i\in I_g\cap W}u_i$ equally
among the $r-|I_g\cap W|$ unused positions. Each assigned norm is
strictly less than
\[
 \frac{2+N}{r-N}=\frac{N+2}{3N+2}\le\frac12 .
\]
This is strict also at $N=2$ by the bound on $h_g^*$. Select one
remaining label per block and recover it by subtracting the others
from the corresponding total. The inequalities persist by continuity.
\end{proof}

Put $\lambda=\min(\eta,1/8)$. Multiply the rows by the product $\chi$
of smooth cutoffs at all places, each equal to one within distance
$\lambda/4$ of $1/2$ and zero at distance at least $\lambda/2$.
Write $\Phi_j(z)=\chi(x) f_j(x)$, with the convention that
$f_{m,\sigma}(x)=P_m(x_\sigma)$ on $E$ and that the product is extended
by zero away from the window. In particular $\Phi_0=\chi(x)$. The
functions $\Phi_j$ and their pairwise products are bounded and
Lipschitz on the product of boxes. Indeed denominators are bounded
away from zero there, and the defining series and all their derivatives
converge locally uniformly in the open unit disc. The logarithm of
the modulus is smooth on the support of the cutoff.

For $|W|\le2N$ and $z_W\in Z^W$, define the integral
$\mathcal I_{W,z_W}(\varphi)$ on the surface $D=0$ with those labels
fixed. Choose $q\in I_C\setminus W$ and set
\[
 L=c\prod_{i\in I_C\setminus\{q\}} z_i,\qquad
 z_q^*=\frac{aA(z)+bB(z)}{L},\qquad
 M_L(y)=Ly\quad (y\in E).
\]
Writing $z^{(q)}$ for the tuple with this value inserted, the formula is
\begin{equation}\label{eq:grid-solve}
 \mathcal I_{W,z_W}(\varphi)
  =\int \frac{\rho(z_q^*)\,\varphi(z^{(q)})}{|\det_{\R} M_L|}
            \,d\mu_{I\setminus(W\cup\{q\})}.
\end{equation}
Use zero for the integrand if $z_q^*$ is outside $Z$. The weighted measure on the right
pushes forward under insertion of $z_q^*$ to a finite measure
$\nu_{W,z_W}$ on $Z^{I\setminus W}$, supported on the equation.
Its mass may depend on the prescribed values. We keep this mass
in the definition because the marginal identities below would
acquire extra factors if each slice were normalized separately.
The positive arithmetic factor of Section~\ref{sec:count} will
enter only when we compare with the discrete count.

\begin{lemma}[Small marginals]\label{lem:grid-marginals}
For continuous $\varphi$ the integral \eqref{eq:grid-solve} is
independent of $q$ and continuous in $z_W$, up to the boundary.
If $W\subset W'$ and $|W'|\le2N$, then
\[
 \mathcal I_{W,z_W}(\varphi)
    =\int\mathcal I_{W',z_{W'}}(\varphi)\,d\mu_{W'\setminus W}.
\]
The projection of $\nu_{W,z_W}$ to $W'\setminus W$ has density
$\mathcal I_{W',z_{W'}}(1)$ relative to $\mu_{W'\setminus W}$.
\end{lemma}
\begin{proof}
Replace the equation by a smooth approximate identity
$\theta_\varepsilon(D(z))$ of mass one with respect to $dz$,
and integrate against the free product law. With all other variables
fixed, the change of variable $y=D(z)$ in the $q$-coordinate has
Jacobian $|\det_{\R}M_L|$. The product $\rho(z_q)\varphi(z)$ extends
continuously by zero in that coordinate. As the support of
$\theta_\varepsilon$ shrinks to zero the inner integral therefore
converges to the integrand in \eqref{eq:grid-solve}. The inverse
Jacobian is uniformly bounded on the remaining compact boxes, so
dominated convergence gives the asserted independence. The same
bounds and continuity of $z_q^*$ prove continuity in the fixed labels.
For the second assertion choose $q$ outside $W'$ in both expressions
and use Fubini. Testing on functions of $z_{W'\setminus W}$ alone
proves the density assertion. Equality of the resulting finite measures
also gives the formula for integrable tests.
\end{proof}

In particular, the kernels
\begin{equation}\label{eq:grid-kernel}
 H_{W,j\ell}(z_W)=\mathcal I_{W,z_W}(\Phi_j\Phi_\ell),
        \qquad |W|\le2N ,
\end{equation}
form a finite family of uniformly continuous functions. For a fixed equation the singular series in
Section~\ref{sec:count} scales all these entries by the same
positive constant.

\subsection{Separating the analytic rows}

A polynomial identity on a real surface need not extend to the ambient
space. Here the use of logarithmic totals makes the extension possible.
We prove the local independence needed for the extension, including the
effect of projection to the real period coordinate.

\begin{lemma}[Polynomial independence]\label{lem:analytic}
Let $Q_j$ be polynomials with complex coefficients in the $3d$ real
coordinates of the three totals. If
\[
  \sum_{j\in J} f_j(x) Q_j(h_A,h_B,h_C)=0
\]
as an identity of germs in $(t,x)$ at $(0,1/2)$ under
\eqref{eq:totals}, then each $Q_j$ is the zero polynomial.
\end{lemma}
\begin{proof}
At a complex place write $x_\sigma=y+\ii z$. Complexify $y,z$
and use $w=y+\ii z$, $w'=y-\ii z$ as independent coordinates. Make
the same linear change in $t$ and each total. At a real place there
is one complexified coordinate $w$. Altogether we have $d$ independent
variables $w_\ell$ and $d$ independent translations $t_\ell$. The real
identity extends to this setting by uniqueness of convergent power
series on a real neighborhood. A conjugate polylogarithm in a split
pair becomes the same series in $w'$ because its coefficients are real.

\smallskip\noindent
\emph{Independence of the logarithms and polylogarithms.}
Over $K_0=\C(w_1,\ldots,w_d)$ we claim the germs
\[
 U_\ell=\log w_\ell,\qquad
 V_{\ell,m}=\Li_m(w_\ell)\quad (1\le m\le N)
\]
are algebraically independent. In particular
$V_{\ell,1}=-\log(1-w_\ell)$. For one variable, compare the
Lyndon-word description following \cite[Theorem~23]{Brown}.
We give a direct argument for the whole family.
To allow rational coefficients we
evaluate in the fraction field of the ring of analytic germs.
Write the same letters for the formal indeterminates. Differentiation
of the series gives
\[
 \partial_{w_\ell} U_\ell=1/w_\ell,\quad
 \partial_{w_\ell} V_{\ell,1}=1/(1-w_\ell),\quad
 \partial_{w_\ell} V_{\ell,m}=V_{\ell,m-1}/w_\ell\quad (m\ge2).
\]
The derivatives in the other coordinates vanish. Evaluation consequently
intertwines the analytic derivative with the formal derivation
\[
 D_\ell=\partial^{\rm coeff}_{w_\ell}
  +\frac{A_\ell}{w_\ell}+\frac{B_\ell}{1-w_\ell},
 \qquad
 A_\ell=\partial_{U_\ell}+
      \sum_{m=2}^{N}V_{\ell,m-1}\partial_{V_{\ell,m}},
 \qquad B_\ell=\partial_{V_{\ell,1}}.
\]
Give $U_\ell$ weight one and $V_{\ell,m}$ weight $m$. Both $A_\ell$
and $B_\ell$ lower weight by one. If there were a nonzero relation
$P$, choose one of least maximum weight $b$, and among those one with
the fewest monomials of weight $b$. Divide through by one such leading
coefficient, so that it becomes $1$. The coefficient field injects
into the field of meromorphic germs, hence $b>0$.

Now $D_\ell P$ is again a relation. At weight $b$ only derivatives
of coefficients occur, and the normalized coefficient disappears.
Minimality forces $D_\ell P=0$ as a formal polynomial for each
$\ell$. Writing $P_j$ for the weight-$j$ component, the top equations
imply that all coefficients of $P_b$ are constant. The equations at
the next weight give
\[
 \partial_{w_\ell}^{\rm coeff}P_{b-1}
   =-\frac{A_\ell P_b}{w_\ell}-\frac{B_\ell P_b}{1-w_\ell}.
\]
Take residues in $w_\ell$ at $0$ and $1$, treating the other variables
as coefficients. In the Laurent expansion of a rational derivative
the coefficient of the inverse first power is zero. Thus
$A_\ell P_b=B_\ell P_b=0$. The commutator
$[\partial_{V_{\ell,m}},A_\ell]=\partial_{V_{\ell,m+1}}$ for $m<N$
gives the induction along the chain. The first partial kills $P_b$
by the equation for $B_\ell$. If the partial at $m$ kills $P_b$,
both compositions in its commutator with $A_\ell$ kill $P_b$, hence
so does the partial at $m+1$.
The equation for $A_\ell$ now gives $\partial_{U_\ell}P_b=0$.
Doing this in each variable makes $P_b$ constant in characteristic
zero, impossible for a nonzero component of weight $b>0$.

\smallskip\noindent
\emph{The leading period coordinates.}
The free translations remain independent over the germs just considered,
as one sees by comparing their polynomial coefficients. For each split
coordinate the three totals in \eqref{eq:totals} have the form
\[
 t_\ell+\alpha_\ell+\log 2+U_\ell,\qquad
 t_\ell+\beta_\ell+\log 2-V_{\ell,1},\qquad t_\ell .
\]
This is an invertible affine substitution. In particular the transformed
$Q_j$ only use the translations, $U_\ell$ and $V_{\ell,1}$.
The leading term in \eqref{eq:period} has coefficient $\beta_0=1$.
At a complex place the two leading germs in weight $m$ occur as
\[
  \frac{V_{w,m}+V_{w',m}}{2}\quad(m\text{ odd}),\qquad
  \frac{V_{w,m}-V_{w',m}}{2\ii}\quad(m\text{ even}),
\]
where the subscripts name the members of the pair. Every correction
uses $(U_w+U_{w'})/2$ for $\log|w|$ and lower polylogarithms.
At a real place the odd leading term is $V_{w,m}$ and the even
projection vanishes, which explains the set $\Sigma_m$.

Start at the largest weight present. The formal coefficient of $V_{w,m}$
for the chosen member of each pair, or the sole real variable, is a
nonzero scalar times the transformed $Q_{m,\sigma}$. Independence
forces this polynomial to vanish. Once all rows of weights above
$m-1$ have been removed, the lower corrections of those rows vanish
with them. The same coefficient argument therefore applies at $m-1$
whenever $m-1\ge2$. At the end only the constant row remains, and
the invertible affine substitution gives $Q_0=0$.
\end{proof}

\subsection{Separating rows with arbitrary continuous coefficients}

Fix $S_0\subseteq I$ with $s=|S_0|\le N$ and fix $u_{S_0}\in K^{S_0}$.
Write $U=I\setminus S_0$, $p=N-s$, and
$K_\theta=\theta\,\operatorname{int}K$ for $1/2<\theta<1$.
All functions in this subsection have domain $K_\theta^U$.
The fixed labels may lie on the boundary of $K$. We write $\Phi_j$
also in log coordinates.

\begin{lemma}[Extension on a fiber]\label{lem:grid-fiber}
In addition fix $u_T\in K_\theta^T$ with $T\subseteq U$ and $|T|\le p$.
Suppose $P_j$ are polynomials in the remaining labels, with coefficients
allowed to depend on $u_T$. If $\sum_j\Phi_j P_j$ vanishes whenever
$D=0$ and all remaining labels lie in $\operatorname{int}(\frac12 K)$,
then each $P_j$ is zero as a polynomial for these fixed values.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:grid-completion} with $W=S_0\cup T$. Replace
one remaining label in each block by the corresponding total. This is
an invertible affine coordinate change, with all three totals
temporarily unrestricted. Write $v$ for the other remaining labels.
In the resulting polynomials $P_j(v,h)$ compare coefficients of $v$
after restricting $h$ to \eqref{eq:totals}. The independent variations
from the completion lemma give an open set in $v$ for each $(t,x)$
near $(0,1/2)$, where $\chi=1$. Thus every coefficient gives a
polynomial relation in the totals as in Lemma~\ref{lem:analytic}.
All these coefficients vanish as polynomials in the unrestricted $h$.
Invert the change of coordinates to conclude.
\end{proof}

We use finite differences $\Delta_v F(u)=F(u+v)-F(u)$. All identities
between products of differences are used only where their finitely many
translates are defined. Write $e_i b$ for the tuple with $b\in E$ in
position $i$ and zeros elsewhere.

The next two steps explain why arbitrary continuous dependence
on a few labels is tractable. A difference that moves a label
must be compensated in the same block to preserve the equation.
We first use several choices of compensating labels to isolate
one support. Lemma~\ref{lem:grid-fiber} then extends an identity
for that support to the whole product, where we can remove the
compensation. The following interpolation lemma turns the resulting
ordinary differences into a reduction of the support size.

\begin{lemma}[Removing an active label]\label{lem:grid-interp}
Let $T\subseteq U$ be nonempty. Suppose $F$ is continuous on
$K_\theta^U$ and for some integer $M\ge1$ satisfies
\begin{equation}\label{eq:grid-pure}
       \prod_{i\in T}\Delta_{e_i b_i}^{M} F(u)=0
\end{equation}
in a neighborhood of each $(u,0)$ in the joint variables $(u,b)$.
For each real coordinate of each $u_i$ choose $M$ distinct interior
nodes, and let $J_i$ be tensor product Lagrange interpolation in all
coordinates of $u_i$ at these nodes. Then
$\prod_{i\in T}(1-J_i)F=0$.
\end{lemma}
\begin{proof}
First let $g$ be continuous on an interval with
$\Delta_h^M g(v)=0$ near each $(v,0)$. On a compact subinterval of
positive length a single bound on $|h|$ suffices by compactness.
Take a sufficiently fine equally spaced mesh there. The first $M$
values determine all later values by the recurrence
\[
 g(v+Mh)=-\sum_{q=0}^{M-1}(-1)^{M-q}\binom{M}{q}g(v+qh).
\]
The polynomial of degree $<M$ through the first $M$ values satisfies
the same recurrence. Repeated bisection gives the same polynomial
because the refined mesh contains the old mesh and the polynomial is
unique. By density and continuity $g$ equals this polynomial throughout
the subinterval. This applies on any subinterval containing the chosen
nodes and evaluation point.

Now fix a compact product of intervals in the open box containing
all nodes and the evaluation point in its interior. There is a uniform
small step bound on this product for \eqref{eq:grid-pure}.
Choose the steps in all labels except $i$ fixed and sufficiently small.
Apply the one-dimensional result to
$\prod_{l\in T\setminus\{i\}}\Delta_{e_l b_l}^{M}F$ in each scalar
coordinate of $i$, taking $b_i$ along that axis. This function is
reproduced by $J_i$. The other differences commute with $J_i$, so the
remaining product of differences kills $(1-J_i)F$. Repeat with the
other labels. To keep the argument inside the domain one can start
with a slightly larger compact product and use successively smaller
ones still containing all nodes and the point, reducing the step bound
at each of the finitely many stages.
\end{proof}

\begin{proposition}[Continuous injectivity]\label{prop:grid-cont}
Suppose $G_j$ is a finite sum of continuous functions each depending
on at most $p$ free labels. If $\sum_j\Phi_jG_j=0$ on $D=0$ in the
indicated box, then $G_j=0$ throughout the box for every $j$.
\end{proposition}
\begin{proof}
Enlarge the allowed summands to
\begin{equation}\label{eq:grid-piece}
 F_{Tj}(u)=\sum_\nu g_{Tj\nu}(u_T)\,P_{Tj\nu}(u_{U\setminus T}),
\end{equation}
where the $g$ are continuous and the $P$ are polynomials of degree
at most $D_0$. The label set $T$ records where arbitrary functions
are allowed. Initially $D_0=0$. At any stage collect summands for
each $(T,j)$ and let $k$ be the largest support size in this
representation. For $k=0$, Lemma~\ref{lem:grid-fiber} with $T$
empty proves the assertion. We show how to decrease a positive $k$.

Fix $|T|=k$. In each block choose a reserve label $r_g$ and a set of
$k+1$ partner labels, all free and outside $T$, with the reserve outside
the partner set. This requires at most $s+k+1+(k+1)\le2N+2$
positions in any block. Denote by $r(i)$ and $L_i$ the reserve and
the partner set of the block of $i$. All labels in a block may use
the same partners. For small steps $b_i$ form the commuting products
\[
 B_*=\prod_{i\in T}\prod_{l\in L_i}
         \Delta_{e_i b_i-e_l b_i}^{D_0+1},\qquad
 A_*=\prod_{i\in T}
         \Delta_{e_i b_i-e_{r(i)} b_i}^{(k+1)(D_0+1)} .
\]
Each translation fixes all block totals, so it preserves $D=0$ and
fixes every $\Phi_j$. If $T'\ne T$ and $|T'|\le k$, some $i\in T$
is absent from $T'$ and some $l\in L_i$ is absent as well. The
corresponding difference in $B_*$ acts only on the polynomial factor
of \eqref{eq:grid-piece} for $T'$. Its $(D_0+1)$st power kills that
term. Applying $B_*$ to the relation therefore gives
\[
                 \sum_j \Phi_j B_* F_{Tj}=0\qquad(D=0).
\]

\smallskip\noindent
\emph{Replacing the partners by the reserves.}
For a summand supported on $T$ call the degree of the polynomial
in the other variables its external degree. If $v$ and $v'$ agree
on $T$, then
\[
 (\Delta_v-\Delta_{v'})(gP)(u)
   =g((u+v)_T)\big(P((u+v)_{U\setminus T})
                   -P((u+v')_{U\setminus T})\big).
\]
This lowers the external degree by at least one. An individual
difference preserves its upper bound. Pair each factor of $A_*$
with the corresponding factor of $B_*$, counting multiplicity.
Their shifts agree on $T$. Telescoping the difference of products
shows that $A_*-B_*$ lowers the external degree. Hence
$(A_*-B_*)^{D_0+1} F_{Tj}=0$. In the expansion, all terms containing
$B_*$ vanish after summing with weights $\Phi_j$ on $D=0$, since
the other translations still preserve the totals. Consequently, with
$P_*=(k+1)(D_0+1)^2$,
\begin{equation}\label{eq:grid-reserve}
 \sum_j\Phi_j R_* F_{Tj}=0\qquad(D=0),\qquad
 R_*=A_*^{D_0+1}
    =\prod_{i\in T}\Delta_{e_i b_i-e_{r(i)} b_i}^{P_*}.
\end{equation}

\smallskip\noindent
\emph{Extending off the equation.}
Fix the active values $u_T$. For fixed steps the functions
$R_* F_{Tj}$ are polynomials in the remaining variables of degree
at most $D_0$. Choose
\[
 kP_*\max_{i\in T}\norm{b_i}_K
     < \theta-\max\left(\tfrac12,\max_{i\in T}\norm{u_i}_K\right).
\]
All translates in the derivation of \eqref{eq:grid-reserve} then
lie in $K_\theta^U$ whenever the remaining variables have norms
less than $1/2$. Indeed each term uses at most $kP_*$ successive
moves, each of norm at most $\max_i\norm{b_i}_K$ in the product
supremum norm. Lemma~\ref{lem:grid-fiber} now makes $R_* F_{Tj}$
zero as a polynomial in the remaining variables, for every $j$.
To evaluate the difference itself at an arbitrary interior point,
shrink the step bound further to keep its translates in the box.
All these inequalities are open, giving the identity on a joint
neighborhood of $(u,0)$ for every interior $u$.

\smallskip\noindent
\emph{Removing the compensation.}
Let $C_*=\prod_{i\in T}\Delta_{e_i b_i}^{P_*}$. Pair shifts again,
this time in $C_*$ and $R_*$. Their differences vanish on $T$,
so $(C_*-R_*)^{D_0+1} F_{Tj}=0$ by the same degree argument.
Every term containing $R_*$ is now zero individually, since its
vanishing holds off the equation. Near each $(u,0)$ the finitely
many additional translates can be kept inside the neighborhood
of vanishing by taking smaller steps. This proves \eqref{eq:grid-pure}
for $F_{Tj}$ with $M=P_*(D_0+1)$.

By Lemma~\ref{lem:grid-interp},
\[
 F_{Tj}=\sum_{\varnothing\ne L\subseteq T}
          (-1)^{|L|+1}\left(\prod_{i\in L}J_i\right) F_{Tj}.
\]
Each summand is polynomial in the coordinates of $L$, with continuous
coefficients in $T\setminus L$ and polynomial dependence on the
variables outside $T$. A new common degree bound is
$D_0+dk(M-1)$. Do this for every support of size $k$ using the same
original decomposition at this stage. These are identities on the
whole product, and the resulting representation has maximum support
at most $k-1$. Induction proves the proposition.
\end{proof}

\subsection{From continuous rows to square-integrable rows}

Keep $S_0,U,p$ and the prescribed values $z_{S_0}$ as above. Let
$\mathcal V_p(U)$ consist of sums of functions in $L^2(\mu_U)$ each
depending on at most $p$ free positions. For $i\in U$ let $E_i$ be
the orthogonal projection averaging the label $i$ over its entire law.
The projections commute by Fubini. We use the product-measure
ANOVA decomposition, as in \cite[Theorem~2.1 and \S4]{KSWW}. Expanding
$\prod_{i\in U}(E_i+(1-E_i))$ gives
\begin{equation}\label{eq:grid-center}
 G_j=\sum_{\substack{S\subseteq U\\ |S|\le p}}G_{j,S},
 \qquad
 G_{j,S}=\prod_{i\in S}(1-E_i)\prod_{i\in U\setminus S}E_iG_j .
\end{equation}
Indeed a summand supported on $T$ is killed by any factor $1-E_i$
with $i\notin T$. The pieces have zero average in each of their own
variables and are orthogonal, since for distinct sets some position
has complementary projections. Thus $\mathcal V_p(U)$ is a finite
orthogonal sum of closed ranges and is closed.

Put $\nu=\nu_{S_0,z_{S_0}}$. For a tuple $G=(G_j)_{j\in J}$ in
$\mathcal V_p(U)^J$ set
\[
 \norm G^2=\sum_j\norm{G_j}_{L^2(\mu_U)}^2
     =\sum_{j,S}\norm{G_{j,S}}_{L^2(\mu_S)}^2,\qquad
 TG=\sum_{j,S}\Phi_jG_{j,S}\quad\text{in }L^2(\nu).
\]
The restriction of a general $L^2$ class to a measure-zero surface
would be ambiguous. Here each piece has a representative in its own
variables, and Lemma~\ref{lem:grid-marginals} gives a bounded density
for their projection from the surface. Hence the formula is independent
of those representatives and gives a bounded map. Replacing any
decomposition by its centered pieces gives the same restriction,
since the centering identity for each summand holds almost everywhere
in its own variables.

\begin{proposition}[Injectivity on every prescribed slice]\label{prop:grid-L2}
For every $S_0$ and every choice of its values, $TG=0$ implies
$G=0$ in $\mathcal V_p(U)^J$.
\end{proposition}
\begin{proof}
In log coordinates each $G_{j,S}$ is locally square integrable for
Lebesgue measure in the interior of its box. Indeed the corresponding
product density is continuous and has a positive minimum on each
compact interior rectangle. We must regularize without changing the
equation. Consider the real vector space
\[
 \mathcal T=\left\{w\in E^U:
   \sum_{i\in I_g\cap U}w_i=0 \text{ for }g=A,B,C\right\}.
\]
For $0<\varepsilon<1/6$ dilate a fixed smooth compactly supported
probability density on $\mathcal T$ to a density $\tau_\varepsilon$
supported on $\max_i\norm{w_i}_K<\varepsilon/2$. On
$K_{1-\varepsilon}^U$ replace each summand by
\[
 G_{j,S}^{\varepsilon}(u_S)=\int_{\mathcal T}
     G_{j,S}(u_S-w_S)\tau_\varepsilon(w)\,dw .
\]
The projection $\mathcal T\to E^S$ is onto. Given a shift on $S$,
use one free position outside $S$ in each block to compensate its
total. In coordinates splitting this linear surjection the projected
density is the integral of a smooth compactly supported function
over the kernel. It is a smooth approximate identity. The new
summands are continuous and converge in $L^2$ on every compact
interior rectangle as $\varepsilon\to0$. For the convergence one
may cut off on a slightly larger rectangle and use continuity of
translations in $L^2$. Empty supports are unchanged.

To justify that averaging preserves the null relation, choose Borel
representatives. In the interior the equation is a smooth submanifold
by the invertible derivative in the solved coordinate of
\eqref{eq:grid-solve}. The measure $\nu$ is equivalent there to
Lebesgue measure in its local coordinates, as all free densities are
positive and the logarithmic change has nonsingular derivative.
For fixed $w$ in the support of $\tau_\varepsilon$ translation by
$-w$ maps the contracted interior surface diffeomorphically to an
open subset of the original interior surface. It fixes the totals,
hence also $\Phi_j$, and preserves null sets in these charts. This
argument requires no invariance of $\rho$. Thus for each such $w$
the translated relation holds almost everywhere on the contracted
surface. Apply Tonelli to the indicator of the exceptional set to
reverse the order of the two almost-everywhere statements. For each
interior point the integrals of the translated summands are absolutely
convergent by local integrability and boundedness of the projected
kernels. Integration in $w$ gives
$\sum_{j,S}\Phi_j G_{j,S}^\varepsilon=0$ almost everywhere there.
By continuity and positivity on relatively open sets the identity
holds everywhere on that surface.

Apply Proposition~\ref{prop:grid-cont} with $\theta=1-\varepsilon$.
It gives $\sum_S G_{j,S}^\varepsilon=0$ throughout the contracted
product for every $j$. Pass to the local $L^2$ limit on successively
larger compact interior rectangles. The boundary is null for the
product law, proving the assertion.
\end{proof}

\subsection{A lower bound uniform in the prescribed labels}

Injectivity alone does not give stability under the finite approximations
in Section~\ref{sec:count}. The following induction supplies this
stability by using the same injectivity after fixing more coordinates.

\begin{theorem}[Continuous restriction estimate]\label{th:grid-bound}
For a fixed finite family of admissible triples there is $\gamma>0$
such that for each triple, every $S_0$ of size $s\le N$, every
$z_{S_0}\in Z^{S_0}$ and every $G\in\mathcal V_{N-s}(U)^J$,
\begin{equation}\label{eq:coercive}
 Q(G)=\norm{TG}_{L^2(\nu)}^2
       \ \ge\ \gamma\sum_j\norm{G_j}_{L^2(\mu_U)}^2 .
\end{equation}
\end{theorem}
\begin{proof}
Fix a triple. Write $\mathcal B(G,G')=\langle TG,TG'\rangle$.
The centered expansion and Lemma~\ref{lem:grid-marginals} express
$\mathcal B$ as the sum over $(j,S),(\ell,T')$ of
\begin{equation}\label{eq:grid-pair}
 \int G_{j,S}(z_S)G'_{\ell,T'}(z_{T'})
     H_{S_0\cup S\cup T',j\ell}(z_{S_0\cup S\cup T'})
                      \,d\mu_{S\cup T'} .
\end{equation}
Indeed $s+2p=2N-s\le2N$. Overlap of supports causes no loss, since
Cauchy--Schwarz in $\mu_{S\cup T'}$ bounds the integral of the absolute
product of the two pieces by the product of their norms. A uniform
perturbation of all kernel entries by at most $\delta$ therefore
changes the bilinear form by at most
\[
 C_0\delta\norm G\norm{G'},\qquad
 C_0=|J|\sum_{a=0}^N\binom{|I|}{a}.
\]
Here the two sums of piece norms were each bounded by
$\sqrt{C_0}$ times the corresponding tuple norm. In particular
$\mathcal B$ varies continuously in operator norm with $z_{S_0}$.
Thus a positive bound for every fixed $z_{S_0}$ is uniform for that
$S_0$. A neighborhood retains half the bound and finitely many such
neighborhoods cover the compact parameter set.

\smallskip\noindent
\emph{Base of the induction.}
At $s=N$ one has $p=0$. Each row is constant, so the unit sphere of
tuples is compact. By Proposition~\ref{prop:grid-L2} the continuous
form $Q$ is positive on this sphere and has a strictly positive minimum.
Apply the preceding compactness argument and take the minimum over the
finitely many choices of $S_0$ of size $N$.

\smallskip\noindent
\emph{Induction step.}
Assume a uniform bound $\gamma'>0$ at size $s+1$, and take $S_0$
of size $s<N$ with its values fixed. Partition each free box into
finitely many measurable cells of diameter at most $\tau$, ignoring
cells of measure zero. Let $L_i$ be cell averaging in the $i$th
variable only. The $L_i$ are commuting orthogonal projections. They
preserve the centered decomposition since $L_i E_i=E_i L_i=E_i$
and they commute with all $E_l$ in the other variables.

Write $G^+=(1-L_i)G$ and $G^-=L_iG$ for a given $i\in U$.
Only supports containing $i$ occur in $G^+$. For almost every fixed
$z_i$ these pieces depend on at most $p-1$ remaining labels and
are centered in those labels by Fubini. They therefore belong to the
space for the enlarged frozen set $S_0\cup\{i\}$. More
explicitly, the surviving pieces have distinct supports
$S\setminus\{i\}$ for distinct $S$ containing $i$. Their means
in these remaining coordinates vanish, so they are exactly the
centered components of the sliced tuple. This is why prescribing
an extra variable decreases the allowed support size here. An
arbitrary slice of $G$ could still contain a term of size $p$
independent of $i$. In every term of
\eqref{eq:grid-pair} for $Q(G^+)$ the union already contains $i$.
Integrating first over the other labels gives precisely the form for
that enlarged set. The induction hypothesis and Fubini yield
\[
 Q(G^+)\ge\gamma'\int\norm{G^+(z_i,\cdot)}^2\,d\mu_i
           =\gamma'\norm{G^+}^2.
\]

In $\mathcal B(G^+,G^-)$ replace the $i$th argument of each kernel
by a representative of its cell. Every modified integral is zero.
For fixed values of the other variables the piece from $G^-$ and the
modified kernel are constant on the cell, and the piece from $G^+$
integrates to zero there. If $\omega(\tau)$ is a common modulus of
continuity for the kernels, then
\[
 2|\mathcal B(G^+,G^-)|\le
 2C_0\omega(\tau)\norm{G^+}\norm{G^-}
 \le C_0\omega(\tau)\norm G^2 .
\]
Since $Q(G^-)\ge0$, expansion of $Q(G)$ gives
$\gamma'\norm{(1-L_i)G}^2\le Q(G)+C_0\omega(\tau)\norm G^2$.

Put $b=|U|$ and take $\tau$ with $bC_0\omega(\tau)\le\gamma'/2$.
Let $P=\prod_{i\in U}L_i$. Applying the projections one at a time,
the loss of squared norm at the $i$th step is the squared norm of
$(1-L_i)G$ after the preceding projections. Commutativity and
contractivity bound it by $\norm{(1-L_i)G}^2$. Summing the losses
and absorbing the error proves
\[
 \norm G^2\le 2\norm{PG}^2+\frac{2b}{\gamma'}\norm{TG}^2 .
\]
The range of $P$ is finite dimensional, since the images are constant
on products of cells. If the desired bound failed for the fixed
parameters, there would be unit tuples $G^{(n)}$ with $TG^{(n)}\to0$.
Take a subsequence on which $PG^{(n)}$ converges. Applying the last
inequality to differences makes this subsequence Cauchy. Closedness
of the domain and boundedness of $T$ give a unit limit in its kernel,
contradicting Proposition~\ref{prop:grid-L2}. Uniformity over the
parameters and then the finitely many sets of size $s$ completes
the induction step.

Descending to $s=0$ proves the estimate on the full product. Take
the minimum over the finitely many levels and equations, with any
positive bound allowed for an empty family.
\end{proof}

\section{Counting and transfer to finite sets}\label{sec:count}

We now construct finite product laws for which the entries of
the quadratic form \eqref{eq:grid-pair} can be estimated uniformly.
The free variables must approximate the archimedean law and satisfy
one exact equation in $\OF$. A third requirement comes from the
prescribed factors. Moving them into the coefficients of the equation
can introduce large common divisors between a coefficient and a
Fourier modulus. We give different labels disjoint sets of prime
divisors and control the remaining moduli by multiplicative characters.
The last step transfers the resulting estimates to arbitrary functions
of at most $N$ labels.

\subsection{A uniform count}

Identify $E=F_\infty$ with $\R^d$ through an integral basis of $\OF$.
Write $\mu_i$ for a probability with globally Lipschitz density $\rho_i$
relative to Lebesgue measure in this basis, with compact support
$Z_i\subset E^\times$. This includes the laws from
Section~\ref{sec:restriction}. For positive integers $t$ set
\[
 L=\ee^t,\qquad W=\ee^{t^2},\qquad H=\ee^{10t^3},\qquad Y=H^r.
\]
A quantity is called negligible if it is $O_P(L^{-P})$ for every fixed
$P>0$. We use $\mathrm N$ for ideal norm and $Q_{\mathfrak p}$ for
$\mathrm N\mathfrak p$. Put $(a_1,a_2,a_3)=(a,b,-c)$ and number the
blocks $1,2,3$ in that order. We write $U$ for the set of prescribed
labels, $s_i=|U\cap I_i|$ and $s=|U|$. Let
$\mathcal E=\{aA(X)+bB(X)=cC(X)\}$.

\begin{proposition}[Counting with prescribed factors]\label{prop:count-uniform}
For fixed boxes and laws there is a sequence of product laws,
one for each sufficiently large integer $t$, on finitely supported
draws $X_j\in\OF\setminus\{0\}$. At each scale any two elements
from distinct labels are coprime. We have $Y_j=X_j/H\in Z_j$,
and the laws of $Y_j$ converge weakly to $\mu_j$.
Fix an admissible triple and $p,q\ge0$. For all sufficiently large
$t$, every $U$ with $2s+2\le r$, every supported prescription
$X_U=v$, and every real test $\varphi$
of sup norm and Lipschitz constant at most $L^q$ on the product
boxes, we have
\begin{equation}\label{eq:count}
 \left|Y^d\,\mathbb E\big[{\bf1}_{\mathcal E}\varphi((Y_j)_j)
             \mid X_U=v\big]
 -\mathfrak S(a,b,c)\,\mathcal I_{U,v/H}(\varphi)\right|\le L^{-p}.
\end{equation}
The integral fixes the indicated scaled values and solves the equation
for one free factor in block three, as in \eqref{eq:grid-solve}. Here
\begin{equation}\label{eq:count-series}
 \mathfrak S(a,b,c)=
 \prod_{\mathfrak p\mid (abc)}
   \left(1+\frac1{Q_{\mathfrak p}-1}\right)
 \prod_{\mathfrak p\nmid (abc)}
   \left(1-\frac1{(Q_{\mathfrak p}-1)^2}\right)>0.
\end{equation}
\end{proposition}

\paragraph{The local factors.}
To see the shape of \eqref{eq:count-series}, reduce the equation
at a fixed prime with residue field of size $Q$. Model the three
products by independent uniform units. If none of the coefficients
vanishes, there are $(Q-1)(Q-2)$ choices of the first two products
for which the third is a unit, and it is then determined. If one
coefficient vanishes, the equation relates just two units. Multiplying
the two solution probabilities by $Q$ gives, respectively,
\[
 \frac{Q(Q-2)}{(Q-1)^2}=1-\frac1{(Q-1)^2},
 \qquad \frac{Q}{Q-1}=1+\frac1{Q-1}.
\]
This explains the obstruction at $Q=2$. It also suggests why each
fixed prime should give the same factor for all prescriptions,
provided the prescribed elements are units there. The proof must
still control primes growing with $t$, including the prime divisors
of the prescribed elements themselves.

We prove the proposition in stages. All constants may depend on the
field, the fixed number of labels, the compact supports and the
density bounds. The estimates after fixing a triple may also depend on
that triple. The exponents in bounds of the form $L^{O(1)}$ are fixed
as $t$ grows. We indicate where independence of a cutoff matters.

\subsection{Laws with separate prime divisors}

Let $m=3r$. Call a nonzero element rough if all prime divisors of
its ideal have norm $>W$. We construct laws $w_j$ on rough elements
so that prime divisors at different labels are disjoint, each atom
is at most $L^{O(1)}H^{-d}$, and
\begin{equation}\label{eq:count-rect}
 \sum_{\substack{u/H\in D\\ u\equiv v\bmod\mathfrak q}}w_j(u)
     =\frac{\mu_j(D)}{\phi(\mathfrak q)}
        +\text{negligible error}.
\end{equation}
Here $\phi(\mathfrak q)=|(\OF/\mathfrak q)^\times|$, $v$ is any unit
class, $D$ is any coordinate rectangle and
$\mathrm N\mathfrak q\le L^B$ for any fixed $B$. The unit ideal gives
the asserted weak convergence, by approximating continuous functions
uniformly by step functions on a fixed finite rectangular grid.

\paragraph{A sieve in each cube.}
Take $\tau=t^{3/2}$, $M=\lceil H\exp(-\tau/(2(d+1)))\rceil$ and
$h=M/H$. Partition the lattice into translates by $M\Z^d$ of the
integer cube $[0,M)^d$. For an ideal of norm $n$ the proportion of
the cube in any one residue class differs from $1/n$ by at most
$dn/M$. Indeed, $n\OF$ lies in the ideal. A shift taking one class
to any other thus has representatives in $[0,n)^d$. Comparing through
the inner cube of side $(M-n)_+$ bounds the difference of the
proportions by $1-(1-n/M)_+^d$. Average over the second class.

Let $\mathcal P$ consist of the primes of norm at most $W$. We have
$\sum_{\mathcal P}Q_{\mathfrak p}^{-1}=O_F(\log(1+t))$ because
$Q_{\mathfrak p}^{-1}\le\ee\,Q_{\mathfrak p}^{-1-t^{-2}}$ there,
and the logarithm of the Euler product for
$\zeta_F(1+t^{-2})\le(1+t^2)^d$ bounds the sum at the larger exponent.
In particular $V=\prod_{\mathcal P}(1-Q_{\mathfrak p}^{-1})\ge L^{-1}$
eventually, by $\log(1-u)\ge-2u$ for $0\le u\le1/2$.
For a unit class modulo $\mathfrak q$ let $\mathcal P'$ omit the primes
of $\mathfrak q$. Intersecting the class with divisibility by primes of
$D'\subseteq\mathcal P'$ gives one class of modulus norm
$n\prod_{D'}Q_{\mathfrak p}$, where $n=\mathrm N\mathfrak q$.
The two successive inclusion-exclusion bounds through orders $t-1,t$
therefore give the rough proportion
\[
 \frac1n\prod_{\mathcal P'}(1-Q_{\mathfrak p}^{-1})
 +O\left(\frac{dn}{M}(1+|\mathcal P|W)^t+
      \frac1n\sum_{\substack{D'\subseteq\mathcal P'\\|D'|=t}}
                     \prod_{D'} Q_{\mathfrak p}^{-1}\right).
\]
Indeed the errors up to order $t$ cost at most
$(dn/M)\sum_{j=0}^t\binom{|\mathcal P|}{j}W^j$, and the width
between the two model bounds is exactly the last term displayed.
The first error is negligible since $|\mathcal P|\ll W\log(1+t)$
implies $(1+|\mathcal P|W)^t\le\exp(3t^3)$ and
$M\ge\exp(9t^3)$ eventually. The sum in the second is at most
$u^{-t}\exp(O_F(u\log(1+t)))$ for each fixed $u>0$ by taking the
degree $t$ term of $\prod_{\mathcal P'}(1+u/Q_{\mathfrak p})$.
Choosing $u$ sufficiently large gives any desired precision. All
rough points are units modulo $\mathfrak q$ for large $t$. Consequently
each unit class has proportion $V/\phi(\mathfrak q)$ up to negligible
error, by averaging the equal main terms.

\paragraph{Separating the labels.}
Every element in a cube meeting a scaled support satisfies
$\max_\sigma|\sigma u|\ll H$. For rough $u$ the number of prime
divisors counted with multiplicity is at most $b_0t$, $b_0=10d+1$,
since $W^{\Omega((u))}\le|\mathrm N_{F/\Q}u|\ll H^d$.
Independently color each occurring prime uniformly
by one of the $m$ labels. For the set $P_u$ of its distinct prime
divisors multiply the mass of $u$ at label $j$ by
\[
 R_j(u)=m^{|P_u|}{\bf1}_{\{\text{every prime of }P_u
                             \text{ has color }j\}} .
\]
The expectation is one and the second mixed moment at $u,v$ is
$m^{|P_u\cap P_v|}$, since simultaneous success has probability
$m^{-|P_u\cup P_v|}$. In particular disjoint sets give zero covariance.
For the rough points of any cube or any one of its unit classes,
the variance of $H^{-d}\sum_u R_j(u)$ is bounded by
\[
 m^{b_0t}\sum_{Q_{\mathfrak p}>W}
       \left(H^{-d}\#\{u:\mathfrak p\mid(u)\}\right)^2
 \ll m^{b_0t} W^{-1/2}.
\]
Indeed distinct elements of the ideal are separated in the maximum
embedding norm by at least $Q_{\mathfrak p}^{1/d}$. A nonzero element
in the box implies $Q_{\mathfrak p}\ll H^d$, so packing gives
$O(H^d/Q_{\mathfrak p})$ such elements. For the sum use
$\sum_{Q_{\mathfrak p}>W}Q_{\mathfrak p}^{-2}\le
 W^{-1/2}\zeta_F(3/2)$. There are $O(h^{-d})$ cubes and at most
$L^{3B}\zeta_F(2)$ modulus-class pairs. By Chebyshev's inequality
and a union bound the failure probability at discrepancy
$\ee^{-\tau}$ is
$O(h^{-d}L^{3B}\ee^{2\tau}m^{b_0t}W^{-1/2})=o(1)$.
Changing to the cube normalization costs $h^{-d}$ and leaves a
negligible error because $h^{-d}\le\exp(d\tau/(2(d+1)))$.

Summing over all rough points in each cube, the colored total in
cube normalization is therefore at least $1/(2L)$.
After normalization a point has mass at most $2Lm^{b_0t}/M^d$
in its cube. Keep only cubes whose scaled closures lie in $Z_j$ and
mix these cube laws in proportion to their $\mu_j$-masses.
An omitted point of $Z_j$ is within $O(h)$ of a zero of $\rho_j$,
so the omitted mass is $O(h)$. Cubes crossing the boundary of a
rectangle have total mass $O(h)$ by the coordinate strips along
its faces. Each mixing mass is $O(h^d)$, proving the atom bound
and \eqref{eq:count-rect}. To make one choice for every fixed
precision and modulus exponent, at step $t$ take the largest integer
$k\le t$ for which the requirements with error $L^{-k}$ and
$B=k$ hold. Start the sequence when the requirement for $k=1$ holds permanently.
Every fixed $k$ eventually works.

\subsection{Controlling moduli that contain prescribed primes}

One further deletion, made before any coordinates are prescribed,
ensures cancellation on much larger moduli. We use multiplicative
characters extended by zero off the units. The Chinese remainder
decomposition into prime powers gives a least inducing modulus for
each character by taking the least exponent at each prime. A character
at its least modulus is primitive. Distinct primitive conductors give
orthogonal characters on the units of the least common multiple,
since the two lifts are unequal. Their zero-extended product with one
factor conjugated has mean zero on the entire residue ring as well.

\begin{lemma}\label{lem:count-screen}
After deleting negligible mass at every label and renormalizing, for
each fixed $B>0$ the sums
$\sum_{u/H\in D}w_j(u)\xi(u)$ are negligible uniformly for all
rectangles, labels and primitive characters $\xi$ of conductor norm
$\le H^B$ sharing a prime with any retained element at any label.
\end{lemma}
\begin{proof}
Fix a positive integer $B$ and a desired precision, and put $\delta=L^{-A}$
with $A$ larger than that precision. For each label it suffices to
test $O(\delta^{-2d})$ rectangles at cost $2d\delta$. Indeed record
for each of the $2d$ bounding half-spaces its mass rounded down to
multiples of $\delta$. Half-spaces in each direction are nested, so
matching records give symmetric difference of mass at most $2d\delta$.
Choose one rectangle per attained record.

For one test write $a(u)$ for the original mass restricted to it.
Put $k=2B+1$ and
$b(v)=\sum_{u_1\cdots u_k=v}\prod_i a(u_i)$. We have
$\sum b(v)\le1$ and $\max b(v)\le L^{O(1)}H^{-kd}$.
In fact the product ideal has at most $kb_0t$ prime factors with
multiplicity and at most $2^{kb_0t}$ divisors. Each possible factor
ideal has boundedly many generators in the box. The ratio of any
two is a unit bounded at all infinite places, so there are only
finitely many possibilities by lattice discreteness. This estimate
allows repetitions of the same label.

Select one primitive character of each conductor of norm $\le H^B$
with correlation of modulus $>\delta$ against $a$, when one exists.
Each correlation against $b$ then exceeds $\delta^k$ in modulus by
multiplicativity. Take uniform probability on a basis cube of side
$\asymp H^k$ containing the support of $b$. The density of $b$ has
squared norm $\le V_0=L^{O(1)}$ by multiplying $\sum b(v)^2\le\max b$
by the cube cardinality. Two selected characters have inner product
$O(H^{2B-k})$. To see this, translate a cube shortened by the norm
of their least common multiple by representatives of every class
and average. The mean is zero on complete classes and the removed
boundary has relative size $O(H^{2B-k})$. For $J_0$ selected
characters, align the phases and apply Cauchy--Schwarz to obtain
\[
 J_0^2\delta^{2k}\le V_0\big(J_0+O(J_0^2/H)\big).
\]
For $J_0>0$ divide by $J_0$ and bound the error by
$C V_0 J_0/H$. Since $V_0/H=o(\delta^{2k})$, this is at most
$J_0\delta^{2k}/2$ for large $t$. Subtraction gives
$J_0\le 2V_0\delta^{-2k}$, also valid when $J_0=0$. Even after taking the
union over the test rectangles and labels, the selected conductors
have altogether $L^{O(1)}$ prime divisors, since each has
$O_B(\log H)$ of them. At every label remove the elements divisible
by any such prime of norm $>W$. By packing and the atom bound this
costs at most $L^{O(1)}/W$. Every conductor meeting a surviving
element now passes all representative tests. Renormalization changes
each correlation by at most twice the deleted mass. A diagonal choice
in the precision and $B$ as above gives the assertion and preserves
\eqref{eq:count-rect}.
\end{proof}

\subsection{The torus integral and its large values}

Fix $X_U=v$. Independence leaves the free variables with
their original product law. In particular no reciprocal of the
probability of $X_U=v$ will enter any error estimate. For the moment use a product of one test per free label,
each of modulus at most one and Lipschitz constant $\le L^{B_1}$
for a fixed $B_1$. Denote their product in block $i$ by $\psi_i$.
Put
\[
 A_i=a_i\prod_{j\in I_i\cap U}v_j,\qquad R_i=H^{r-s_i}.
\]
The $(A_i)$ are pairwise coprime by the coloring and roughness, and
$|\sigma A_i|\asymp H^{s_i}$ at every place. Write
$e_\alpha(u)=\exp(2\pi\ii\operatorname{Tr}_{E/\R}(\alpha u))$,
$\Lambda$ for the trace dual of $\OF$ and
$\mathbb T=E/\Lambda$ with Haar probability. For the free draws put
\[
 F_i(\alpha)=\mathbb E\left[\psi_i((Y_j)_{j\in I_i\setminus U})
       e_\alpha\left(A_i\prod_{j\in I_i\setminus U}X_j\right)\right].
\]
Orthogonality gives the left-hand count before subtraction as
$Y^d\int_{\mathbb T} F_1F_2F_3\,d\alpha$. The factor $Y^d$
matches the archimedean scale. Each product has $r$ factors at scale
$H$, including the prescribed ones. Thus the argument of the
additive character in each block has scale $Y=H^r$ in $d$ real
coordinates.
Group any $l$ free draws by their product $u$, and denote the grouped
weights including tests by $b_u$. For $R=H^l$ we have
\[
 |u|\ll R,\qquad \sum_u|b_u|\le1,\qquad
 \sum_u|b_u|^2\le\max_u|b_u|\ll L^\Delta R^{-d},
 \qquad |u|=\max_\sigma|u_\sigma|.
\]
The multiplicity argument of Lemma~\ref{lem:count-screen} proves
this bound. We enlarge the fixed exponent $\Delta$ below as needed,
independently of $B_1$ and the frequency cutoffs. Parseval gives
\begin{equation}\label{eq:count-parseval}
 Y^d\int_{\mathbb T}|F_i|^2\ll L^\Delta H^{ds_i}.
\end{equation}

\paragraph{One rational center.}
Write $\epsilon_0=1/10$. Where
$|F_1|\le H^{-(s-s_1+\epsilon_0)d/2}$,
\eqref{eq:count-parseval} and Cauchy--Schwarz bound the scaled
absolute integral by $O(L^\Delta H^{-\epsilon_0d/2})$.
Elsewhere split the first block into lengths
$l=s-s_1+1$ and $p'=r-s-1\ge l$. Write $V=H^l$ and $U_0=H^{p'}$.
In fact this split needs only $2s-s_1+2\le r$. The simpler bound
$2s+2\le r$ makes it available without ordering the blocks.

For any fixed large integer $M_0$, with distance to $\Lambda$ denoted
by $\|\cdot\|_{\mathbb T}$, one has
\begin{equation}\label{eq:count-bilinear}
 |F_1(\alpha)|^2\ll L^\Delta V^{-d}
  \sum_{\substack{w\in\OF\\|w|\ll V}}
        (1+U_0\|A_1\alpha w\|_{\mathbb T})^{-M_0}.
\end{equation}
Indeed write the sum as $\sum_u a_u G(u)$ with
$G(u)=\sum_v b_v e_\alpha(A_1uv)$ on the shorter block.
Cauchy--Schwarz costs $O(L^\Delta U_0^{-d})$. Bound the remaining
sum of $|G(u)|^2$ by the sum of $\mathbb E|G(x+S)|^2$ over a
basis box of side $O_{M_0}(U_0)$, where $S$ is a sum of $M_0$
independent uniform shifts in the integer cube of side
$\lfloor U_0\rfloor$. The box contains every $u-S$ in question.
Expanding the square, each shift gives the geometric sum bound
$O((1+U_0\|A_1\alpha(v-v')\|_{\mathbb T})^{-1})$ by using the
largest dual coordinate. For each $w=v-v'$ the sum of $|b_v b_{v'}|$
is at most $\sum_v|b_v|^2$ by Cauchy--Schwarz. Summing over $x$
costs $O_{M_0}(U_0^d)$, proving \eqref{eq:count-bilinear}.

Take $\epsilon_0 M_0>(r+2)d$. The terms $w=0$ and
$U_0\|A_1\alpha w\|_{\mathbb T}>H^{\epsilon_0}$ together contribute
$O(L^\Delta(V^{-d}+H^{-\epsilon_0 M_0}))$, which is less than half
the squared threshold for large $t$. Indeed dividing by that threshold
gives
\[
 O\left(L^\Delta\left(H^{-(1-\epsilon_0)d}+
 H^{(s-s_1+\epsilon_0)d-\epsilon_0 M_0}\right)\right)=o(1),
\]
since both powers of $H$ are strictly negative. Thus these terms
can be absorbed into half of $|F_1|^2$. Dividing the remaining lower bound by the
maximal summand $O(L^\Delta V^{-d})$ leaves
$\gg L^{-\Delta}H^{(1-\epsilon_0)d}$ distinct $w$. Choose nearest
$\lambda_w\in\Lambda$ to the lifted $A_1\alpha w$. Every determinant
$w'\lambda_w-w\lambda_{w'}$ belongs to $\Lambda$ and has size
$O(VH^{\epsilon_0}/U_0)=O(H^{\epsilon_0})$. Two independent
pairs over $F$ would make the two determinants against them an
injective code for the remaining pairs, with only
$O(H^{2\epsilon_0d})$ possibilities by lattice packing. Indeed, for
two fixed independent pairs $(w_i,\lambda_i)$, $i=1,2$, the map
\[
 (w,\lambda)\longmapsto
 (w_1\lambda-w\lambda_1,\ w_2\lambda-w\lambda_2)
\]
is invertible over $F$. Each output coordinate lies in the fixed
lattice $\Lambda$ in a box of radius $O(H^{\epsilon_0})$. This is too
few since $1-\epsilon_0>2\epsilon_0$. Hence
$\lambda_w/w=A_1\theta$ for a common $\theta\in F$.
Set $\beta=Y(\alpha-\theta)$ in the chosen lift.

For a center $\theta$ write
$\mathfrak q=\{u\in\OF:u\theta\in\Lambda\}$ for its conductor and put
\[
 \mathfrak d_i=\gcd(\mathfrak q,(A_i)),\quad
 D_i=\mathrm N\mathfrak d_i,\quad
 \mathfrak q_i=\mathfrak q/\mathfrak d_i,\quad
 \mathfrak d_0=\mathfrak q/(\mathfrak d_1\mathfrak d_2\mathfrak d_3).
\]
By ideal valuations $\mathfrak q_i$ is the conductor of $A_i\theta$,
and pairwise coprimality makes $\mathfrak d_0$ integral. Define
\[
 \mathcal B(\beta)=\prod_\sigma\max(1,|\beta_\sigma|)^{d_\sigma},
 \qquad X=(\mathrm N\mathfrak q)\mathcal B(\beta),
\]
where $\sigma$ runs over the places and $d_\sigma=1,2$ at real,
complex places respectively. For the remaining $w$ with
$U_0\|A_1\alpha w\|_{\mathbb T}\le 2^j$, $j\ge0$, we have
$w\in\mathfrak q_1$ and
$|w_\sigma|\ll V\min(1,2^j/|\beta_\sigma|)$, with minimum one at zero.
Indeed $A_1\alpha w-\lambda_w=A_1\beta w/Y$ and
$U_0 V=Y/H^{s_1}$. Their number is
\[
 \ll 1+\frac{V^d2^{jd}}{\mathrm N\mathfrak q_1\,\mathcal B(\beta)}.
\]
If differences have absolute norm at least $\delta$, a box of
local radii $b_\sigma$ holds
$O_F(1+\prod b_\sigma^{d_\sigma}/\delta)$ such points by rescaling
each coordinate and packing disjoint balls. Here
$\delta=\mathrm N\mathfrak q_1$. Summing the dyadic bounds against
$O(2^{-jM_0})$ in \eqref{eq:count-bilinear} and absorbing the
$V^{-d}$ error yields
\begin{equation}\label{eq:count-height}
 |F_1|^2\ll L^\Delta D_1/X,\qquad X\le H^{(s+1/5)d}.
\end{equation}
Indeed $\sum_{j\ge0}2^{j(d-M_0)}$ converges. The threshold and
$D_1\ll H^{ds_1}$ give $X\ll L^\Delta H^{(s+1/10)d}$, implying
the second bound for large $t$. A fixed fundamental domain and a
fixed order for resolving ties give measurable choices throughout.

\subsection{Overlap and the contribution of distant frequencies}

Group the chosen representations by the three ideals $\mathfrak d_i$
and a dyadic range $x/2<X\le x$. There are at most $L^\Delta$
groups after increasing $\Delta$, since $(A_1 A_2 A_3)$ has $O(t)$
prime factors with multiplicity, hence at most $2^{O(t)}$ divisors,
and $\log H=10t^3$. On any measurable part $\mathcal A$ of a group
set $Z_*=x/(D_1D_2D_3)$. We claim
\begin{equation}\label{eq:count-local}
 Y^d\int_{\mathcal A}|F_i|^2
   \ll L^\Delta D_i(1+M_i),\qquad
 M_i=\frac{xZ_*}{D_iR_i^d}.
\end{equation}
Using only \eqref{eq:count-parseval} here would leave a loss depending
on the prescription.

Under $y=A_i\alpha$ the image center is $A_i\theta$ and the
displacement is $\gamma/R_i$ with $\gamma=A_i\beta/H^{s_i}$.
Thus $(\mathrm N\mathfrak q_i)\mathcal B(\gamma)\ll x/D_i$.
Fix a lift of $y$ and a dyadic range
$T/2<\mathrm N\mathfrak q_i\le T$. Rounding the quantities
$\max(1,|\gamma_\sigma|)$ up to powers of two places the possible
lifted image centers in $O((1+\log H)^d)$ boxes, each of volume
$\ll x/(D_i T R_i^d)$. Two such conductors are multiples of
$\prod_{j\ne i}\mathfrak d_j$, of norm $G_i=\prod_{j\ne i}D_j$.
Their least common multiple therefore has norm at most $T^2/G_i$.
A nonzero element of $\mathfrak b^{-1}\Lambda$ has absolute norm
$\gg_F1/\mathrm N\mathfrak b$ by containment of its principal fractional
ideal. Apply this to the difference of distinct lifted centers with
$\mathfrak b$ the least common multiple. Packing as above gives
$O(1+xT/(D_i G_iR_i^d))$ centers per box. Summing
over the $O(1+\log H)$ ranges $T\ll x/D_i$ gives at most
\[
 O\left(L^\Delta\left(1+\frac{x^2}{D_i^2G_iR_i^d}\right)\right)
       = O\big(L^\Delta(1+M_i)\big)
\]
possible lifted image centers.

For each such lift there are at most $D_i$ original centers on the
torus. Their differences are killed by $(A_i)$ and by the least common
multiple of the original conductors, hence by $\mathfrak d_i$ since
the gcd ideals are fixed. Indeed the minimum of the exponent of
$(A_i)$ and the maximum of two conductor exponents is the maximum
of the two corresponding minima. The group killed by $\mathfrak d_i$
is $\mathfrak d_i^{-1}\Lambda/\Lambda$, of order $D_i$.
The lifted image center and the lift of $y$ fix the displacement, so
each original center contributes at most one source point. Finally
write $F_i(\alpha)=P_i(A_i\alpha)$ for the free sum with coefficient
one. Multiplication by $A_i$ has covering degree $|\mathrm N_{F/\Q} A_i|$.
If $m_i(y)$ counts its preimages in $\mathcal A$, the scaled integral is
\[
 \frac{Y^d}{|\mathrm N_{F/\Q} A_i|}
       \int_{\mathbb T}m_i(y)|P_i(y)|^2\,dy .
\]
Use the multiplicity bound, Parseval for $P_i$ and
$|\mathrm N_{F/\Q} A_i|R_i^d\asymp Y^d$ to obtain
\eqref{eq:count-local}.

The gain can be seen directly in the product of the three bounds.
The first block contributes $D_1/x$ in the squared estimate.
The two other blocks contribute $D_2$ and $D_3$ before their overlap
errors. Their product leaves $D_1D_2D_3/x=1/Z_*$. This cancellation
allows divisors of the prescribed factors to be large.

Divide the scaled second moments for $i=2,3$ by $D_i$ and a common
factor $L^\Delta$ large enough that the quotients $b_i$ satisfy
$b_i\le\min(1+M_i,H^{ds_i}/D_i)$. Cauchy--Schwarz and
\eqref{eq:count-height} bound the square of the scaled absolute
integral by $O(L^{3\Delta} b_2 b_3/Z_*)$. Now
\[
 b_2b_3\le1+M_3+M_2 b_3,\qquad
 \frac{M_3}{Z_*}=\frac{x}{D_3R_3^d},\qquad
 \frac{M_2 b_3}{Z_*}\le\frac{xH^{ds_3}}{D_2D_3R_2^d}.
\]
The two errors are respectively
$O(H^{(s+s_3+1/5-r)d})$ and $O(H^{(s+s_2+s_3+1/5-r)d})$
by $x\le2H^{(s+1/5)d}$. Both are $O(H^{-9d/5})$ by
$s+s_2+s_3+2\le r$.

Fix a target error $O(L^{-P})$ and choose
$b_*>2P+5\Delta+2$, also requiring $b_*>P+B_1+2$.
Next choose $B_*>b_*$ with $B_*\ge2(P+db_*+2)$.
Outside the ranges
\begin{equation}\label{eq:count-near}
 \mathrm N\mathfrak d_0\le L^{B_*},\qquad
 \|\beta\|_\infty\le L^{b_*}
\end{equation}
we have $Z_*\ge L^{b_*-1}$ for large $t$, because
$Z_*\ge(\mathrm N\mathfrak d_0)\mathcal B(\beta)$.
Here the maximum norm in the second condition uses dual basis
coordinates, equivalent to the embedding norm. Taking square roots
and summing over the groups bounds this part of the scaled integral by
\[
 O\left(L^{(5\Delta-b_*+1)/2}+L^{5\Delta/2}H^{-9d/10}\right).
\]
This is $O(L^{-P})$. The exponent $\Delta$ was fixed using only
the modulus bounds on the product tests.

\subsection{Comparison at the remaining centers}

There are $L^{O(1)}$ possible ideals $\mathfrak q$ in
\eqref{eq:count-near}, by the divisor bound and
$\#\{\mathfrak d:\mathrm N\mathfrak d\le L^{B_*}\}\le
L^{2B_*}\zeta_F(2)$. A single such conductor can have many more
centers than this. We control the sum over those centers before
integrating in $\beta$.

\paragraph{Products of units.}
Fix $\mathfrak q$ and $\beta$ in these ranges and a block $i$.
Put $n=\mathrm N\mathfrak q_i$ and $G=(\OF/\mathfrak q_i)^\times$.
All free elements in this block are units modulo $\mathfrak q_i$
by coloring, roughness and $\mathfrak q_i=\mathfrak d_0
\prod_{j\ne i}\mathfrak d_j$. For $u\in G$ let $m_i^\beta(u)$ be
the expectation of the weight
\[
 \psi_i(z)\,e_\beta\left((A_i/H^{s_i})
                     \prod_{j\in I_i\setminus U} z_j\right)
\]
times the indicator that the unscaled free product has residue $u$,
with $z_j=Y_j$. Write $M_i^\nu(\beta)=\sum_u m_i^\beta(u)$.
The weight has modulus $\le1$ and Lipschitz constant $L^{O(1)}$.
We claim that
\begin{equation}\label{eq:count-mix}
 n\sum_{u\in G}\left|m_i^\beta(u)-M_i^\nu(\beta)/|G|\right|^2
       \quad\text{is negligible}.
\end{equation}

If $|G|=1$, the left side is zero. Assume $|G|>1$.
Every nontrivial multiplicative character of $G$ has negligible
correlation on a single free label cut by any rectangle. To see this, write $\mathfrak f\mid\mathfrak q_i$ for
its least inducing modulus. On the support the character agrees
with its primitive inducing character, since all free draws are units
modulo $\mathfrak q_i$. The extensions by zero may differ elsewhere.
The inducing character is nontrivial and sums to zero over the units
modulo $\mathfrak f$. If its primitive conductor meets a prescribed prime, use
Lemma~\ref{lem:count-screen}, since $n\ll L^{B_*}H^{d(s-s_i)}$.
Otherwise the conductor divides $\mathfrak d_0(abc)$ and has norm
$L^{O(1)}$, so use \eqref{eq:count-rect} and character orthogonality.
Separate one free label from the others. The unweighted product
distribution $c_i$ of the remaining factors satisfies
\[
 \max c_i\ll L^{O(1)}R^{-d}(1+R^d/n)\ll L^{O(1)}/n,\qquad
 R=H^{r-s_i-1}.
\]
Indeed each product has mass $O(L^{O(1)}R^{-d})$, and products
in the same class are separated by at least $n^{1/d}$.
The final estimate uses $r\ge s+1$. The full unweighted product
distribution has the same bound by averaging translates.

Partition the separated label into rectangles of diameter
$O(L^{-A})$. Freeze this variable only in the weight at a representative
of each cell. The resulting vector is $\sum_j a_j*b_j$ on $G$,
where $a_j$ is the restricted first residue law and $|b_j|\le c_i$.
In the norm $\|v\|_n^2=n\sum|v|^2$ the freezing error is
$O(L^{C-A})$ for a fixed $C$. Indeed at each residue the error
is at most the variation times the full unweighted distribution there.
For unnormalized Fourier sums on $G$, Parseval gives
\[
 \|a_j*b_j-\operatorname{mean}(a_j*b_j)\|_n^2
 =\frac{n}{|G|}\sum_{\xi\ne1}|\widehat a_j(\xi)\widehat b_j(\xi)|^2
 \le \max_{\xi\ne1}|\widehat a_j(\xi)|^2\,\|b_j\|_n^2 .
\]
The last norm is $L^{O(1)}$. Choose $A$ first for the desired
precision and use character cancellation at sufficiently high
precision for the $O(L^{Ad})$ cells. Centering is an orthogonal
projection, so it does not increase the freezing error. This proves
\eqref{eq:count-mix}.

\paragraph{Exact additive characters.}
Denote by $\Theta_{\mathfrak f}$ the torus centers of exact conductor
$\mathfrak f$. They correspond to additive characters on
$\OF/\mathfrak f$ trivial on no nonzero ideal. There are
$\phi(\mathfrak f)$ of them by divisor inversion from
$|\mathfrak f^{-1}\Lambda/\Lambda|=\mathrm N\mathfrak f$.
For any such character its average on units is
$\mu_{\rm id}(\mathfrak f)/\phi(\mathfrak f)$, where $\mu_{\rm id}$
is the ideal M\"obius function. Indeed insert the divisor sum
for the unit indicator. The sum of the character on
$\mathfrak b/\mathfrak f$ vanishes for every proper divisor
$\mathfrak b$ of $\mathfrak f$.

Write $f_i^\beta(\lambda)=\sum_u m_i^\beta(u)e_\lambda(u)$ for
$\lambda\in\Theta_{\mathfrak q_i}$. Additive Parseval on the
whole residue ring and \eqref{eq:count-mix} show that the
$\ell^2$ error in replacing this vector by the constant
\[
 M_i^\nu(\beta)\,\mu_{\rm id}(\mathfrak q_i)/\phi(\mathfrak q_i)
\]
is negligible. Each vector has bounded $\ell^2$ norm. If
$\mathfrak q_i$ has a prime of norm $>W$, the squared norm of the
constant is at most $1/(W-1)$, so the whole vector is negligible.
This computation with the ideal M\"obius function suffices here.

\paragraph{No loss from repeated images.}
For $\theta\in\Theta_{\mathfrak q}$ put $\rho_i'(\theta)=A_i\theta$.
Then $F_i(\theta+\beta/Y)=f_i^\beta(\rho_i'(\theta))$. For every
subset $\Theta\subseteq\Theta_{\mathfrak q}$ we have
\begin{equation}\label{eq:count-trilinear}
 \sum_{\theta\in\Theta}\prod_{i=1}^3|u_i(\rho_i'(\theta))|
       \le\prod_{i=1}^3\|u_i\|_{\ell^2(\Theta_{\mathfrak q_i})}.
\end{equation}
In fact on pairs with $\rho_1'(\theta)=\rho_1'(\theta')$ the map
$(\theta,\theta')\mapsto(\rho_2'(\theta),\rho_3'(\theta'))$
is injective. If another pair has the same image, the first
difference is killed by $A_2$ and $A_1A_3$, hence vanishes by
coprimality. The second is then killed by $A_1$ and $A_3$.
To see why this suffices, write $E_y=\{\theta\in\Theta:
\rho'_1(\theta)=y\}$ and put $a_\theta=|u_2(\rho_2'(\theta))|$,
$b_\theta=|u_3(\rho_3'(\theta))|$. If $S$ denotes the left side of
\eqref{eq:count-trilinear}, two applications of Cauchy--Schwarz give
\[
 \begin{aligned}
 S^2&\le \|u_1\|_2^2
         \sum_y\Big(\sum_{\theta\in E_y}a_\theta b_\theta\Big)^2\\
    &\le \|u_1\|_2^2
         \sum_y\Big(\sum_{\theta\in E_y}a_\theta^2\Big)
               \Big(\sum_{\theta'\in E_y}b_{\theta'}^2\Big)
     \le \|u_1\|_2^2\|u_2\|_2^2\|u_3\|_2^2 .
 \end{aligned}
\]
For the last inequality, expand the product of the two inner sums.
By the injection just proved, every pair of arguments of $u_2,u_3$
occurs at most once.

If $\mathfrak q$ contains a prime of norm $>W$, it survives in
at least two reduced conductors. The total absolute contribution
of these centers is negligible by \eqref{eq:count-trilinear},
even after summing the $L^{O(1)}$ conductors and integrating
over a box of volume $O(L^{db_*})$. Indeed the scaled Haar factor
$Y^d$ cancels the displacement dilation, using Lebesgue measure
in the dual basis. Allowing all centers and displacements gives
an upper bound for any selected subset.

\subsection{The main term and arbitrary joint tests}

The remaining conductors satisfy exactly
$\mathrm N(\mathfrak q/\gcd(\mathfrak q,(abc)))\le L^{B_*}$.
Indeed the prescribed elements are rough, so they do not enter the
gcd for these conductors. Conversely the displayed condition gives
norm $O(L^{B_*})<W$, so all prescribed elements are units.
The full displacement boxes are disjoint and agree with the chosen
representations above threshold wherever they meet them.
Indeed distinct lifts of centers of conductors $\mathfrak q,\mathfrak q'$
have differences of absolute norm $\gg 1/(\mathrm N\mathfrak q
\,\mathrm N\mathfrak q')$. Two representations of a common point
would give $Y^d\ll X X'$ by
$|\mathrm N(\beta-\beta')|\le2^d\mathcal B(\beta)\mathcal B(\beta')$.
This is impossible when one height is $L^{O(1)}$ and the other
satisfies \eqref{eq:count-height}. The below-threshold integral
is negligible, so we may restore the full boxes.

Replacing the three vectors by their constants one at a time in
\eqref{eq:count-trilinear} costs negligible error. The expectations
$M_i^\nu$ may also be replaced by $M_i^\mu$ under the free continuous
laws. To see this, partition each label into cubes of mesh $L^{-A}$
and apply \eqref{eq:count-rect} at modulus one. Variation costs
$O(L^{C-A})$ for fixed $C$, and after fixing $A$ there are only
$L^{O(1)}$ cubes. Thus the main term is
\[
 \left(\sum_{\mathfrak q}
     \phi(\mathfrak q)\prod_i
       \frac{\mu_{\rm id}(\mathfrak q/\gcd(\mathfrak q,(a_i)))}
            {\phi(\mathfrak q/\gcd(\mathfrak q,(a_i)))}\right)
       \int_{\|\beta\|_\infty\le L^{b_*}}\prod_i M_i^\mu(\beta)\,d\beta,
\]
initially with the conductor restriction above. At least two
coefficients are units at each prime, so higher prime powers
contribute zero. The first power contributes $1/(Q_{\mathfrak p}-1)$
at primes dividing $(abc)$ and $-1/(Q_{\mathfrak p}-1)^2$ elsewhere.
Indeed $\phi(\mathfrak p)=Q_{\mathfrak p}-1$ and the product has
two or three factors $-1/(Q_{\mathfrak p}-1)$ respectively.
The sum remains absolutely convergent after weighting by
$(\mathrm N\mathfrak q)^{1/2}$, since $\zeta_F(3/2)<\infty$.
Restoring all conductors therefore costs $O(L^{db_*-B_*/2})$ and
gives \eqref{eq:count-series}. Its positivity uses the norm-two
condition.

\paragraph{Inverting the integral.}
In each block fix all free factors except one. Let $D_i'$ denote
the linear action of multiplication by $A_i/H^{s_i}$ times the scaled
free factors just fixed, and let $g_i$ be the remaining density times
the block test with those factors fixed. The matrices, their inverses
and their reciprocal absolute determinants are bounded uniformly
because every support is compact in $E^\times$.
The conditional average is the Fourier transform
$\widehat g_i(-(D_i')^\top\beta)$ with the negative-sign convention.
The density extended by zero is Lipschitz with constant
$O(1+L^{B_1})$, including across the support boundary since the density
itself vanishes there and the test has modulus at most one.
Translating by $\xi/(2|\xi|_2^2)$ reverses the Fourier phase, giving
$|\widehat g_i(\xi)|\ll (1+L^{B_1})/|\xi|_2$ for $|\xi|_2\ge1$
by integrating the first difference over a fixed enlarged compact set.
Plancherel gives a uniform $L^2$ bound independent of $B_1$.
Both bounds pass to averages by Jensen's inequality. Consequently
the frequency tail is $O((1+L^{B_1})L^{-b_*})$ by applying the
pointwise estimate to one block and Cauchy--Schwarz to the other two.

These estimates also justify inversion before averaging the fixed
factors. The convolution density at zero is
\[
 \frac{1}{|\det D_3'|}
 \int_{\R^d\times\R^d}g_1(u)g_2(v)
   g_3\big((D_3')^{-1}(-D_1'u-D_2'v)\big)\,du\,dv .
\]
The sign of $-c$ is already included in $D_3'$.
Averaging gives precisely the solved integral $\mathcal I_{U,v/H}$.
The primal and dual integral bases have covolume one in their
respective coordinates, so no discriminant factor enters here.

\paragraph{Removing the product restriction.}
Both positive functionals in \eqref{eq:count} have uniformly bounded
mass by the constant test and the solved formula. Normalize the
$D=d(3r-s)$ free real coordinates affinely to a subset of $[0,1]^D$.
For a test divided by $L^q$, the scaled sup norm is at most one
and the Lipschitz constant is bounded by a fixed constant. For a
multi-index $k\in\{0,\ldots,n\}^D$ use the product basis
\[
 b_k(z)=\prod_{j=1}^D\binom n{k_j}z_j^{k_j}(1-z_j)^{n-k_j}.
\]
Choose the coefficient to be the normalized test at a nearest
point of the compact scaled support to $k/n$. This point is within
$2|z-k/n|_2$ of $z$. Since
$\sum_k b_k(z)|z-k/n|_2^2=\sum_j z_j(1-z_j)/n\le D/(4n)$,
Cauchy--Schwarz gives uniform error $O(\sqrt{D/n})$. Each
$b_k$ is bounded by one with Lipschitz constant $O_D(n)$ by
$b'_{n,j}=n(b_{n-1,j-1}-b_{n-1,j})$ for the univariate factors,
using zero outside the index range. Take
$n=\lceil L^{2(p+q+2)}\rceil$ and apply the product estimate
with $B_1$ large enough for these derivatives and
$P>p+q+2D(p+q+2)+2$. Summing over the $(n+1)^D$ terms and
restoring $L^q$ gives \eqref{eq:count}, including its stated
constant for large $t$. This proves Proposition~\ref{prop:count-uniform}.

\subsection{Transport of the centered components}

\begin{proof}[Completion of the proof of Theorem~\ref{th:grid}]
Write $\nu_j$ for the finite law on the unscaled support $S_j$ and
$\nu_*=\prod_j\nu_j$. For indices $\alpha=(j,T)$ and $\alpha'=(l,T')$
with $|T|,|T'|\le N$, set $U=T\cup T'$ and define
\[
 K_{\alpha\alpha'}(z_U)=
    \mathfrak S(a,b,c)\, H_{U,jl}(z_U)
   =\mathfrak S(a,b,c)\,\mathcal I_{U,z_U}(\Phi_j\Phi_l).
\]
Thus the positive series multiplies every entry of the continuous
kernel. Let $M_*$ be the number of indices and $B$ a common absolute
bound for these continuous functions. With
$c_*=\mathfrak S(a,b,c)\gamma>0$ choose $\varepsilon>0$ so that
\[
 M_*\big(2\varepsilon+(B+\varepsilon)\varepsilon\big)<c_*.
\]
This choice precedes the finite alphabets.

Partition each $Z_i$ into finitely many small cells of positive
$\mu_i$-mass with null boundaries, so that moving each coordinate
within its cell changes every kernel entry by at most $\varepsilon$.
For instance use a finite fine net of distinct support points and
Euclidean nearest-point cells with ties resolved in order. Each
center has a relative neighborhood in its cell, and the tie sets
lie on hyperplanes. Weak convergence makes all cell masses of
the scaled finite law positive and relatively close to the
continuous masses. For $u/H$ in a cell $C$ put
\[
 \widetilde\nu_i(u)=
    \nu_i(u)\frac{\mu_i(C)}{\nu_i\{v:v/H\in C\}} .
\]
The ratio of the original to the corrected product mass on any
prescribed cylinder is within $\varepsilon$ of one for large $t$,
since only finitely many cell ratios can enter a product. Split
each continuous cell into measurable pieces of the corrected masses
using atomlessness. This gives maps $T_i:Z_i\to S_i$ with image laws
$\widetilde\nu_i$ and $T_i(z_i)/H$ in the cell of $z_i$.

Decompose each $G_j$ into centered components $g_{j,T}$ for the
\emph{corrected} product law $\widetilde\nu$. Explicitly apply
$\prod_{i\in T}(1-E_i)\prod_{i\notin T}E_i$, with $E_i$ averaging
coordinate $i$. Terms of size $>N$ vanish by the definition of
$V_N(S)$. Pullback by the $T_i$ preserves centering in each active
coordinate. The continuous bound \eqref{eq:coercive} therefore
bounds the resulting quadratic form from below by
$c_*\sum_\alpha\|g_\alpha\|_{L^2(\widetilde\nu)}^2$.

To see where uniformity is used, let $\nu_U$ and $\widetilde\nu_U$
be the original and corrected product laws restricted to $U$.
For a pair of indices as above define
\[
 D_{\alpha\alpha'}(v)=Y^d\,
 \mathbb E_{\nu_*}\!\left[{\bf1}_{\mathcal E}
   \Phi_j((Y_i)_i)\Phi_l((Y_i)_i)\mid X_U=v\right].
\]
In the expansion of the finite squared norm, the term for this pair
is exactly
\[
 \sum_v \widetilde\nu_U(v)\,g_{j,T}(v_T)g_{l,T'}(v_{T'})
          \frac{\nu_U(v)}{\widetilde\nu_U(v)}D_{\alpha\alpha'}(v).
\]
Indeed both components are constant after $X_U$ is fixed. The
conditional expectation uses the original law throughout.
In particular, only the smooth product $\Phi_j\Phi_l$ is tested
against the count. The coefficient functions themselves require
no regularity.

We have $|D_{\alpha\alpha'}(v)-K_{\alpha\alpha'}(v/H)|\le\varepsilon$
by \eqref{eq:count} with $p=q=1$ for all sufficiently large $t$,
since $2|U|+2\le4N+2=r$ and these finitely many tests are Lipschitz.
Converting the cylinder mass to the corrected law costs at most
$(B+\varepsilon)\varepsilon$ in the coefficient. Replacing the
sampled kernel by its continuous values on the preimage costs at
most another $\varepsilon$. Summation against $|g_\alpha g_{\alpha'}|$
and Cauchy--Schwarz bound the total error by
\[
 M_*\big(2\varepsilon+(B+\varepsilon)\varepsilon\big)
       \sum_\alpha\|g_\alpha\|_{L^2(\widetilde\nu)}^2 ,
\]
using $(\sum_\alpha|g_\alpha|)^2\le M_*\sum_\alpha|g_\alpha|^2$.
There is no bound on a component's sup norm in this argument.
It follows that
$Y^d\mathbb E_{\nu_*}[{\bf1}_{\mathcal E}
(\sum_j \Phi_j((Y_i)_i)G_j(X))^2]$ is strictly positive unless
all rows vanish. At a solution all scale factors cancel in the
ratio defining $x$. The common cutoff vanishes outside the window,
so \eqref{eq:grid} makes this expectation zero. Every corrected
atom is positive and hence every row vanishes everywhere on $S$.
A common large $t$ works for the finite family. The coprimality
between distinct labels survives every deletion and change of mass.
\end{proof}

\section{From a restriction theorem to the determinant}\label{sec:rank}

Fix $n\ge2$ and $\eta>0$. We first find integral cycles in $X_\eta$
whose weight-$n$ periods span $\R^{\Sigma_n}$. For this part all
the arithmetic information we need is the following condition
in each weight $2\le m<n$.
\begin{equation*}
 \tag{$\mathrm{R}_m$}
 \Pm_m(Z_m)\ \subseteq\ \sum_{i\in\Sigma_m}\Q b_i
 \quad\text{for some real basis }(b_i)_{i\in\Sigma_m}
               \text{ of }\R^{\Sigma_m}.
\end{equation*}
Lemma~\ref{lem:coordinates} supplies this condition from
\textup{(B)} and \textup{(C)}. The basis may depend on $m$.
The rational span on the right need only contain the period
subgroup, whose rank may be smaller than $|\Sigma_m|$.
The weight-$n$ comparison and covolume enter only after we have
found the independent period columns.

The key is to test the integral cycles by a real-linear functional.
If the functional vanishes on all such cycles, its value on a symbol
must factor through the boundary. Expanding that boundary will
express the top period in terms of lower periods with coefficients
depending on few labels, precisely the type of relation excluded by
Theorem~\ref{th:grid}.

\subsection{Factoring additive tests}
We use the following extension property. If $U$ is a subgroup of
an abelian group $V$, every additive map $U\to\R$ extends to $V$.
For completeness, take a maximal extension by ordering partial
extensions by inclusion and taking unions along chains. If $x$ lies
outside its domain $U'$, then
$\{a\in\Z:ax\in U'\}=b\Z$ for $b\ge0$. When $b=0$ we may assign
$x$ any value. Otherwise assign it the value of $bx$ divided by $b$.
Every relation involving $x$ and $U'$ is respected since its
coefficient of $x$ is divisible by $b$ in the latter case. Either
choice extends the map to $U'+\Z x$, contradicting maximality.
Consequently, for homomorphisms $d:V\to W$ and $t:V\to\R$,
\begin{equation}\label{eq:rank-factor}
 t|_{\Ker d}=0\quad\Longrightarrow\quad
 t=L\circ d\quad\text{for some additive }L:W\to\R .
\end{equation}
Indeed $d(v)\mapsto t(v)$ is well defined on $\im d$ and extends.
This argument permits torsion in $W$ and requires no basis of $W$.

\begin{lemma}[Splitting a lower test]\label{lem:split}
Assume $(\mathrm{R}_m)$. For any additive
$\phi:B_m\to\R$ there are an additive $L:W_m\to\R$ and a real-linear
$J:\R^{\Sigma_m}\to\R$ such that
\begin{equation}\label{eq:rank-split}
 \phi(\bar z)=L(d_mz)+J(\Pm_m(z))\qquad(z\in\Ff).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:reg-sequence}, the restriction of $\phi$ to the kernel
of $\partial_m$ gives an additive function
$\Pm_m(z)\mapsto\phi(\bar z)$ on $\Pm_m(Z_m)$. Extend it to an
additive $T:\R^{\Sigma_m}\to\R$ by the preceding property. Every
additive map between rational vector spaces is rational-linear.
Indeed, for $q=a/b$ with $a,b\in\Z$ and $b>0$, one has
$bT(qv)=T(av)=aT(v)$.

Now choose a basis $(b_i)$ as in $(\mathrm{R}_m)$
and define the real-linear functional $J$ by $J(b_i)=T(b_i)$.
The two maps agree on $\sum_i\Q b_i$, and by
$(\mathrm{R}_m)$ this contains $\Pm_m(Z_m)$. Thus
$\phi-J\circ p_m^B$ vanishes on $\Ker\partial_m$. Apply
\eqref{eq:rank-factor} with $d=\partial_m$ to obtain $L$.
\end{proof}

Rationality is used only on the period subgroup of the cycles.
The argument requires no lower bound on its rank.

\subsection{Counting the labels in a boundary}
Use the grid $S$ of Theorem~\ref{th:grid} with $N=n$ and the single
triple $(1,1,2)$. This triple is admissible since every prime of
norm two contains $2$. Write $x(u)=A(u)/(2C(u))$ and let
\[
 \Omega=\{u\in S:A(u)+B(u)=2C(u),\ x(u)\in X_\eta\}.
\]
Write $\ell_{\Z}(a)$ for $a$ viewed in the additive group underlying
$F^\times$, so $\ell_{\Z}(ab)=\ell_{\Z}(a)+\ell_{\Z}(b)$.
For $u\in\Omega$ the product equation gives
\begin{align}
 \ell_{\Z}(x(u))&=-\ell_{\Z}(2)
       +\sum_{i\in I_A}\ell_{\Z}(u_i)-\sum_{i\in I_C}\ell_{\Z}(u_i),
       \nonumber\\
 \ell_{\Z}(1-x(u))&=-\ell_{\Z}(2)
       +\sum_{i\in I_B}\ell_{\Z}(u_i)-\sum_{i\in I_C}\ell_{\Z}(u_i).
       \label{eq:rank-affine}
\end{align}
Each right side is defined on all of $S$. These equalities in an
integral group hold before any real logarithm is taken.

For $0\le h\le n$ let $V_h(S)$ denote the space in
Section~\ref{sec:restriction} with at most $h$ active labels.
If $G\in V_h(S)$ and $h<n$, then
\begin{equation}\label{eq:rank-mask}
 u\longmapsto {\bf 1}_{u_i=a}\,G(u)\quad\text{belongs to }V_{h+1}(S)
 \qquad(a\in S_i).
\end{equation}
Indeed, multiplying a summand depending on $T$ by the indicator
gives a function of $T\cup\{i\}$. This bound counts positions
regardless of coincidences among their values.

\begin{lemma}[A support bound]\label{lem:support}
Assume $(\mathrm{R}_m)$ for $2\le m<n$.
For $2\le t\le n$ and an additive map $L:W_t\to\R$, there are
functions $G_0,G_{m,\sigma}\in V_t(S)$ such that on $\Omega$
\begin{equation}\label{eq:rank-support}
 L(d_t\langle x(u)\rangle)
   =G_0(u)+\sum_{m=2}^{t-1}\ \sum_{\sigma\in\Sigma_m}
       P_m(\sigma x(u))\,G_{m,\sigma}(u).
\end{equation}
\end{lemma}
\begin{proof}
For $t=2$ let $e(v,w)=L(v\wedge w)$. Insert both right sides of
\eqref{eq:rank-affine} into $e$, in the order $1-x,x$. Expanding
by biadditivity gives a constant, single-coordinate terms and
terms of the form $\pm e(\ell_{\Z}(u_i),\ell_{\Z}(u_j))$.
Their sum belongs to $V_2(S)$ and serves as $G_0$.

Let $3\le t\le n$ and suppose \eqref{eq:rank-support} has been proved
at weight $t-1$ for every additive $W_{t-1}\to\R$, with all coefficient
functions belonging to $V_{t-1}(S)$. Take an arbitrary additive
$L:W_t\to\R$. For each fixed $v$ in the additive group of
$F^\times$, define $\phi_v(b)=L(b\tens v)$ on $B_{t-1}$.
Lemma~\ref{lem:split} gives
\[
 \phi_v(\overline{\langle x\rangle}_{t-1})
   = L_v(d_{t-1}\langle x\rangle)
      +\sum_{\sigma\in\Sigma_{t-1}} c_{v,\sigma}P_{t-1}(\sigma x)
\]
for constants $c_{v,\sigma}$ and an additive $L_v$.
The induction hypothesis applied to $L_v$ expresses the first term
using the constant row and weights $2$ through $t-2$. The last
sum introduces weight $t-1$ with constant coefficients. Thus the
entire right side has the form of \eqref{eq:rank-support} with
coefficients in $V_{t-1}(S)$.

To evaluate the test on $d_t\langle x\rangle$, sum these expressions
over the terms of the first line of \eqref{eq:rank-affine}, using
additivity in $v$. The constant term causes no increase of support.
For a variable term $v=v_i(u_i)$ and any one row, choose coefficients
$G^{v_i(a)}$ for the fixed values $a\in S_i$. The required coefficient
is the function on $S$ given by
\[
            \sum_{a\in S_i}{\bf 1}_{u_i=a}\,G^{v_i(a)}(u).
\]
This lies in $V_t(S)$ by \eqref{eq:rank-mask}. In particular the
splittings for different $v$ need no compatibility. Each is
chosen for a fixed value and evaluated on all solutions before
the indicator selects the desired value. This proves the assertion
at weight $t$ and completes the induction.
\end{proof}

In fact the induction gives $G_{m,\sigma}\in V_{t-m}(S)$. For
fixed $v$ the splitting at weight $m+1$ introduces the weight-$m$
row with a constant coefficient. Each of the $t-m$ applications of
\eqref{eq:rank-mask} adds at most one label.

\subsection{Separation on the integral kernel}
\begin{proposition}\label{prop:rank-local}
Under the lower-weight assumptions of Lemma~\ref{lem:support},
there exist $m_n$ elements of $Z_n$ supported in $X_\eta$ whose
period vectors are a real basis of $\R^{\Sigma_n}$.
\end{proposition}
\begin{proof}
Define maps on the free abelian group on the finite set $\Omega$ by
\[
 U:\Z[\Omega]\longrightarrow\Ff,\qquad
 U([u])=\langle x(u)\rangle,\qquad
 D=d_nU,\qquad P=\Pm_n U.
\]
Suppose $\lambda:\R^{\Sigma_n}\to\R$ is real-linear and annihilates
$P(\Ker D)$. By \eqref{eq:rank-factor} there is an additive map
$L:W_n\to\R$ with $\lambda P=LD$. Testing on $[u]$ and applying
Lemma~\ref{lem:support} gives, for every $u\in\Omega$,
\[
 0=\sum_{\sigma\in\Sigma_n}\lambda(e_\sigma)P_n(\sigma x(u))
    -G_0(u)-\sum_{m=2}^{n-1}\ \sum_{\sigma\in\Sigma_m}
          G_{m,\sigma}(u)P_m(\sigma x(u)),
\]
where the $e_\sigma$ are the standard coordinate vectors.
This is \eqref{eq:grid}. The top coefficients are constant functions
on $S$, and all the other coefficients belong to $V_n(S)$.
Theorem~\ref{th:grid} forces every top coefficient to vanish on
$S$. Since the grid is nonempty, $\lambda(e_\sigma)=0$ for all
$\sigma$, and $\lambda=0$.

A proper real subspace of a finite-dimensional real vector space has
a nonzero annihilator. Thus $P(\Ker D)$ spans. Starting from the
empty family, suppose $j<m_n$ elements of $\Ker D$ have been chosen
with independent periods. Their periods span a space of dimension
$j$, so some $z_{j+1}\in\Ker D$ has period outside that space.
Adjoining it gives $j+1$ independent periods. After $m_n$ choices
the resulting period vectors form a basis. Put
$\xi_j=U(z_j)$. Then $d_n\xi_j=0$ in $W_n$ itself. Explicitly,
if $z_j=\sum_u c_{ju}[u]$, the coefficient of $\langle x\rangle$
in $\xi_j$ is $\sum_{u:x(u)=x}c_{ju}\in\Z$. Combining repeated
arguments leaves the period column unchanged and the support inside
$X_\eta$. For $m_n=0$ the chosen family is empty.
\end{proof}

At $n=2$ the lower-weight assumptions are empty. At $n=3$ they
are automatic for a totally real field, since $\Sigma_2$ is empty.
In all weights the integral kernel is taken \emph{before} testing
by real functionals. For example, if $D z$ has order $k>1$, every
real test on the boundary vanishes at $D z$, yet only $kz$ is
guaranteed to be a cycle. The factorization argument starts with
the actual kernel, so every selected vector already has zero
integral boundary.

\paragraph{Rationality on the window suffices.}
For Proposition~\ref{prop:rank-local} one may even restrict
$(\mathrm{R}_m)$ to $Z_m\cap\Z[X_\eta]$ at each lower weight $m$.
Indeed, restrict $\phi$ in Lemma~\ref{lem:split} to the image of
$\Z[X_\eta]$ in $B_m$. The kernel of $\partial_m$ on this subgroup
is exactly the image of $Z_m\cap\Z[X_\eta]$, since $d_m$ still
takes values in the original $W_m$. The rational-coordinate argument
therefore applies to this kernel, and \eqref{eq:rank-factor} still
extends the boundary test to all of $W_m$. This gives
\eqref{eq:rank-split} for $z\in\Z[X_\eta]$, which suffices at every
step of Lemma~\ref{lem:support} since $x(u)\in X_\eta$ on $\Omega$.

\subsection{Change of basis and covolume}
\begin{proof}[Proof of Theorem~\ref{th:Z}]
Fix the comparison map in weight $n$ from \textup{(C)}.
Lemma~\ref{lem:coordinates} makes this choice unique, independently
of $\eta$. Put $m=m_n$, $h=(n-1)!$ and let $R$ be the matrix whose
columns are the lattice basis vectors $b_i$ of that lemma. Let
$Y$ be the matrix with columns $\Pm_n(\xi_j)$ supplied by
Proposition~\ref{prop:rank-local}. Its $(\sigma,j)$ entry is the
additive evaluation of $P_n$ on the embedded cycle $\sigma\xi_j$.
Define a rational matrix $T$ by
\[
  \Psi_n(\bar\xi_j)=\sum_{i=1}^m T_{ij}(1\tens a_i).
\]
Applying the regulator column by column gives
\begin{equation}\label{eq:rank-determinant}
       hY=RT,\qquad h^m\det Y=\det R\,\det T .
\end{equation}
Since $\det Y\ne0$, the matrix $T$ is invertible over $\Q$.
Thus the comparison images of these cycles form a rational basis
of $A_{n,\Q}$. In particular $\im\Psi_n$ has rank $m$. Indeed,
for a subgroup of a rational vector space its rank is the dimension
of its rational span, as one sees by clearing denominators in any
finite relation. The finite generation in \textup{(C)} further
implies that the subgroup generated by these $m$ images has finite
index in $\im\Psi_n$. To see this, express a finite generating set
in the chosen basis. A common positive denominator $b$ puts
$\im\Psi_n$ between the integral span and $1/b$ times that span,
so the index is at most $b^m$. This gives no assertion of index one.

The parallelotope $R[0,1)^m$ has volume $|\det R|$ and is a
fundamental domain for $\Lambda_n$. Write
$\varepsilon=\operatorname{sgn}(\det R)$. Substituting
\eqref{eq:rank-determinant} in \eqref{eq:borel} gives
\[
 \zeta_F(n)=
 \underbrace{\frac{c_n\varepsilon h^m}{\det T}}_{\displaystyle q}
 \frac{\pi^{n(d-m)}}{\sqrt{\abs{\operatorname{disc}F}}}\det Y .
\]
Here $q\in\Q^\times$. Reordering the lattice basis changes the
signs of $\det R$ and $\det T$ together. The case $m=0$ has
$\det R=\det T=\det Y=1$ and $q=c_n$, so the same formula applies.
This proves all assertions for the given radius, which was arbitrary.
\end{proof}

\paragraph{Replacing an arbitrary cycle by a local one.}
Let $M_n(\eta)$ be the image in $M_n$ of the cycles supported in
$X_\eta$. The preceding index calculation has a useful interpretation
directly in the symbol group. For each fixed $\eta>0$ there exists
$b_\eta\in\Z_{>0}$ such that
\[
  b_\eta M_n\subseteq \sum_{j\in\Sigma_n}\Z\bar\xi_j
               \subseteq M_n(\eta)\subseteq M_n .
\]
Indeed one can take the common denominator $b$ found above and
use injectivity of $\Psi_n$. Thus for every $z\in Z_n$ there are
integers $a_j$ with
\[
          b_\eta z-\sum_{j\in\Sigma_n} a_j\xi_j\in H_n .
\]
This is equality of classes in the joint quotient. It gives no
presentation of $H_n$ by functional equations. If one assumes only
the pointwise comparison of Proposition~\ref{prop:denominators},
the same conclusion holds with a denominator depending also on $z$,
by expressing its image in the rational basis and clearing those
finitely many coefficients.

\subsection{A localized lift of the regulator}\label{sec:reglift}

The determinant calculation can be read as a statement about the
regulator itself. Fix $\eta>0$ and let $Z_n(\eta)=Z_n\cap\Z[X_\eta]$.
There is a rational linear map
\[
 s_\eta:A_{n,\Q}\longrightarrow\Q\tens_\Z Z_n(\eta)
 \qquad\text{such that}\qquad
 \Pm_n s_\eta=r_{n,\Q},
\]
where we extend $\Pm_n$ by linearity. Indeed, prescribe the values
\[
 s_\eta\bigl(\Psi_n(\bar\xi_j)\bigr)=(n-1)!\,(1\tens\xi_j).
\]
The inputs form a rational basis, and \eqref{eq:diagram} gives the
claimed identity on that basis. For two choices of basis or radius,
view both targets in $\Q\tens_\Z Z_n$. The difference takes values in
$\Q\tens_\Z H_n$, since after clearing denominators it is a cycle of
period zero. Equivalently the induced map to $\Q\tens_\Z M_n$ is
$(n-1)!$ times the inverse of the rationalized comparison map.

For $A_n=K_{2n-1}(F)$, the Borel regulator in the coordinates of
\cite[(8), Remark~1.8]{Dup} is twice the Beilinson regulator. Thus
$2s_\eta$, followed by inclusion in $\Q[F^\times]$, gives a lift in
diagram~(13) of \cite[Conjecture~1.5]{Dup}. It still gives the diagram
after projection by any rational subspace on which that period
vanishes. This proves the existence assertion for the given field.
The choice of representatives here depends on the basis. It supplies
neither a functorial choice over all fields nor a description of the
space of functional equations.

\subsection{Prescribing valuations of the arguments}\label{sec:finite}

We record a further consequence of the construction in
Section~\ref{sec:count}. It uses the prime divisors of the factors
in the grid, information which is unnecessary for the determinant
calculation itself.

\begin{corollary}[Local conditions at finite places]\label{cor:finite}
Assume the hypotheses of Theorem~\ref{th:Z}. Fix a finite set $S_0$
of finite primes of $F$, with normalized additive valuations
$v_{\mathfrak p}$. At each prime prescribe two integers $(u,v)$
such that the minimum of $u,v,0$ is attained at least twice.
At a prime of norm two exclude the pair $(0,0)$. The cycles of
Theorem~\ref{th:Z} can be chosen so that every argument $x$ satisfies
\[
          (v_{\mathfrak p}(x),v_{\mathfrak p}(1-x))=(u,v)
                      \qquad(\mathfrak p\in S_0)
\]
with the prescribed pair at each prime. The data may be chosen
separately for each column, and the supports of the columns can
be made pairwise disjoint and disjoint from any given finite subset of $F$.
\end{corollary}

\begin{proof}
The minimum condition is necessary since $x+(1-x)=1$. If both terms
are units at a prime of norm two, their residues are both $1$, which
is impossible. We show that these are the only restrictions.

First fix one set of prescriptions and a finite forbidden set.
Add any missing primes of norm two with pair $(-1,-1)$. Add one
more prime, outside this enlarged set and outside the divisors of all
nonzero forbidden elements, with pair $(1,0)$. This last condition
excludes every forbidden argument, since $x=0$ is already excluded.
At each prime of the resulting finite set put
\[
 (\alpha,\beta,\gamma)=(u,v,0)-\min(u,v,0)(1,1,1).
\]
These entries are nonnegative and at most one is positive. Choose
algebraic integers $a,b,c$ with the prescribed valuations
$\alpha,\beta,\gamma$, respectively. For an exact valuation $e$,
fix a residue in $\mathfrak p^e\setminus\mathfrak p^{e+1}$ modulo
$\mathfrak p^{e+1}$. Apply the Chinese remainder theorem successively
to $a,b,c$, requiring each new element to be a unit at the additional
prime divisors of the preceding ones. A large positive rational
integer in the combined modulus can be added at each step to ensure
positivity at every real place and nonvanishing. This produces an
admissible triple.

In the construction of Theorem~\ref{th:grid} take the scale large
enough that all the prescribed primes have norm at most $W$.
Every factor used in $A,B,C$ is a unit at these primes. On the
solutions $aA+bB=cC$ the two arguments $aA/(cC)$ and $bB/(cC)$
therefore have valuations $\alpha-\gamma$ and $\beta-\gamma$.
The only change to \eqref{eq:rank-affine} is that the two constant
terms $-\ell_\Z(2)$ become $\ell_\Z(a/c)$ and $\ell_\Z(b/c)$.
The proof of Lemma~\ref{lem:support} uses only the fact that these
terms are constant. Proposition~\ref{prop:rank-local} now gives
a spanning set of period columns obeying the prescriptions.

Select the columns in turn. At each step add the supports already
used to the forbidden set and apply the preceding argument with the
next column's data. A spanning set contains a vector outside the
proper span of the previously selected vectors. The change of basis
in \eqref{eq:rank-determinant} then applies without alteration.
\end{proof}

\section{Simultaneous generation}\label{sec:sim}

Fix $N\ge2$ and $\eta>0$. Write $T_n=K_n^{\mathrm{tr}}$ and
$P_n^0=P_n^{\mathrm{full}}$. These are rational vector spaces. We
identify $\LL_n$ with $\Lcal_n$ for $n\ge2$. The problem is to
express an arbitrary tuple $(y_2,\ldots,y_N)$, with $y_n\in T_n$, by
\[
               y_n=\sum_{x\in X_\eta}a_x[x]_n
               \qquad(2\le n\le N)
\]
using \emph{one} finitely supported family of rational numbers $a_x$.
Even an argument proving that each projection of the span is
surjective could miss relations between different weights.

We first solve a linear problem that only involves explicit functions
of $x$. We then construct coordinates on the $T_n$ for which the tuple
of symbols gives exactly those functions. The main issue in the second
step is injectivity on the full primitives. We will derive it from an
upper bound on their dimension.

Here is the linear algebra behind the argument. Over $\R$, the
map from the free space on the window factors as
\[
 \R^{(X_\eta)}
 \ \xrightarrow{\ e_x\mapsto(1\tens[x]_n)_n\ }\
 \bigoplus_{n=2}^N(\R\tens_\Q T_n)
 \ \xrightarrow{\ \bigoplus J_n\ }\ \mathcal H_{\le N}.
\]
We first prove that the composite is onto by working entirely in
the target. We then prove that the second arrow is injective.
The first arrow must therefore be onto, and scalar extension detects
this assertion over $\Q$. The order matters. In constructing $J_n$
we must check that every truncated primitive has the required
coordinates, even before we know how to write it as a sum of symbols.

\subsection{The space of logarithms and the period rows}

Put $E=\R\tens_\Q G$ and use the same letter $\ell$ for the map into
$E$. All tensor products of real vector spaces below are algebraic over
$\R$. The two logarithms
\[
                 q_x=\ell(1-x),\qquad p_x=\ell(x)
\]
retain the multiplicative classes in the field, including their finite
valuations. For each embedding $\sigma$ there is a real-linear
functional $L_\sigma$ on $E$ sending $\ell(u)$ to
$\log|\sigma u|$ for $u\ne0$. This follows from multiplicativity of
the absolute value.

Let $S^b E\subset E^{\tens b}$ be the span of $p^{\tens b}$ for
$p\in E$, with $S^0 E=\R$ and $p^{\tens0}=1$. Set
\begin{align*}
 B'_n(E)&=\spn_\R\{(q\wedge p)\tens p^{\tens(n-2)}:q,p\in E\},\\
 \mathcal H_n&= B'_n(E)\ \oplus\
        \bigoplus_{m=2}^n \big(\R^{\Sigma_m}\tens S^{n-m}E\big),
 \qquad \mathcal H_{\le N}=\bigoplus_{n=2}^N \mathcal H_n .
\end{align*}
Here $B'_n(E)$ lies in $\bigwedge^2 E\tens E^{\tens(n-2)}$.
In particular $B'_2(E)=\bigwedge^2 E$. A place of weight $m$
and a tensor of degree $b$ occupy a slot in $\mathcal H_{m+b}$.
Compare Zagier's filtration \cite[\S8, pp.~417--418]{Zag}, which
begins with a quotient of a tensor product and then pairs symmetric
powers with lower Bloch groups. Here
we use the exterior model $B'_n(E)$ and real period coordinates.
We require one family of coefficients on $X_\eta$ across all weights.

Use the following normalized functions on the punctured unit disc,
\begin{equation}\label{eq:corrected}
 U_m(z)=\sum_{\substack{0\le a\le m-2\\a\ {\rm even}}}
 c_{m,a}\,P_{m-a}(z)\log^a|z|,\qquad
 c_{m,a}=\frac{2^a}{(a+1)!}
 \frac{\binom{2m-a-3}{m-1}}{\binom{2m-3}{m-1}} .
\end{equation}
The coefficient $c_{m,0}$ is one. We have $U_2=P_2$ and $U_3=P_3$.
The first change occurs in weight four, where
$c_{4,2}=(4/6)\binom33/\binom53=1/15$. Thus
$U_4(z)=P_4(z)+\frac1{15}P_2(z)\log^2|z|$.

\begin{proposition}[Independent tensor coordinates]\label{prop:tensor}
For $x\in X_\eta$ form a column $M_U(x)\in \mathcal H_{\le N}$ with entries
\begin{align}
 &(q_x\wedge p_x)\tens p_x^{\tens(n-2)}
        &&(2\le n\le N),\label{eq:bottom}\\
 &U_m(\sigma x)\,p_x^{\tens b}
        &&(2\le m\le N,\ \sigma\in\Sigma_m,\ 0\le b\le N-m).
        \label{eq:tail}
\end{align}
These columns span $\mathcal H_{\le N}$ over $\R$.
\end{proposition}

This proposition needs no realization hypothesis. Its proof uses
two separate interpolations. Varying a power separates the degrees
within a row. Varying the prime factors in the coefficients then
allows us to test that degree on all of $E$.

\subsection{Interpolation in the multiplicative classes}

In this argument a polynomial on a possibly infinite-dimensional
space is a finite sum of diagonal evaluations of multilinear forms,
including a constant term. Its restriction to any finite list of
directions is an ordinary polynomial in the scalar parameters.

\begin{lemma}\label{lem:sim-directions}
Let $H(q,p)$ be such a polynomial of degree at most $N$ on $E\times E$,
affine in $q$ for each fixed $p$. If $H$ vanishes at
\[
           \big(\ell(b/c),\ell(a/c)\big)
           \quad\text{for all admissible triples }(a,b,c),
\]
then $H$ vanishes identically. It suffices to use $b=1$.
\end{lemma}

\begin{proof}
Fix any desired $q,p$. We construct a finite list of pairwise coprime
nonzero algebraic integers $y_1,\ldots,y_l$ positive at every real
place, such that their product meets every prime of norm two and
$v_i=\ell(y_i)$ span a subspace containing $q,p$.

Indeed the two vectors are real linear combinations of finitely many
$\ell(z)$ with $z\in F^\times$. Write each $z$ as a quotient of
algebraic integers and add $2$ to the resulting finite list of nonzero
integers. Let $h$ be the ideal class number. For every prime ideal
$\mathfrak p$ occurring in their factorizations choose $t_{\mathfrak p}$
with $(t_{\mathfrak p})=\mathfrak p^h$. For each integer $w$ on the
list there is a unit $u_w$ with
\[
           w^h=u_w\prod_{\mathfrak p}
                    t_{\mathfrak p}^{\operatorname{ord}_{\mathfrak p}(w)}.
\]
Take all $t_{\mathfrak p}^2$ and $u_w^2$ as our $y_i$. Squaring gives
the required signs. Distinct prime ideals give coprime generators,
and units introduce no common divisors. Squaring the formula for
$w^h$, applying $\ell$ and dividing by $2h$ proves the spanning
assertion. Every prime of norm two occurs because it contains $2$.
No independence of the $v_i$ is required.

For exponents $e_i\in\{1,\ldots,N+1\}$ use
$a=\prod_i y_i^{e_i}$ and $b=c=1$. The hypothesis gives
$H(0,\sum_i e_i v_i)=0$. Hold all but the first exponent fixed.
A polynomial of degree at most $N$ with $N+1$ distinct roots vanishes
for all real values of that exponent. Once the first $i$ parameters
are unrestricted, the same root count frees parameter $i+1$ for
every choice of the previous parameters and every grid choice of
the later ones. After $l$ such steps this proves $H(0,p')=0$
on $V=\spn_\R\{v_i\}$.

Now fix $j$ and move the entire factor $y_j^{e_j}$ from $a$ to $c$.
Coprimality and the condition at norm two still hold. Consequently
\[
       H\left(-e_jv_j,\ \sum_{i\ne j}e_i v_i-e_jv_j\right)=0 .
\]
The first variable is linear for second argument in $V$, since its
constant term there is zero. Divide out $-e_j$ and interpolate again,
this time with $-1,\ldots,-(N+1)$ in the $j$th direction. We obtain
$H(v_j,p')=0$ for every $p'\in V$. Linearity now gives $H(q,p)=0$.
\end{proof}

\subsection{From a common grid to independent tensor coordinates}

\begin{proof}[Proof of Proposition~\ref{prop:tensor}]
First use the columns $M_P(x)$ in which $P_m$ replaces $U_m$.
Suppose $\Lambda:\mathcal H_{\le N}\to\R$ is a linear functional annihilating
them. Compose with the inclusions of the individual summands to
obtain functionals $\alpha_n$ on $B'_n(E)$ and $\gamma_{m,\sigma,b}$
on $S^bE$. Put
\begin{align*}
  H_0(q,p)&=\sum_{n=2}^N
       \alpha_n\big((q\wedge p)\tens p^{\tens(n-2)}\big),\\
  H_{m,\sigma}(q,p)&=\sum_{b=0}^{N-m}
       \gamma_{m,\sigma,b}(p^{\tens b}).
\end{align*}
These are polynomials of degree at most $N$, affine in $q$. For
instance a functional on a subspace can be extended to the ambient
tensor product to see multilinearity. With $J$ and $f_j$ as in
Theorem~\ref{th:grid}, our relation reads
\begin{equation}\label{eq:sim-ann}
            \sum_{j\in J} f_j(x)H_j(q_x,p_x)=0
                         \qquad (x\in X_\eta).
\end{equation}

Fix one admissible triple $(a,b,c)$ and take the common grid for
$(a^k,b^k,c^k)$, $1\le k\le N+1$. All these triples are admissible.
For $u\in S$ put
\[
     w(u)=\big(\ell(B(u)/C(u)),\ell(A(u)/C(u))\big),\qquad
     v=\big(\ell(b/c),\ell(a/c)\big).
\]
On the $k$th solution set with $x=a^k A(u)/(c^k C(u))$ we have
$(q_x,p_x)=w(u)+kv$. The latter expression is defined on the whole
grid. Each $H_j(w(u)+kv)$ belongs to $V_N(S)$ as a function of $u$.
Indeed $w$ is a sum of functions of one label, and expanding each
multilinear term uses at most one label for each factor. Applying
Theorem~\ref{th:grid} to \eqref{eq:sim-ann} gives
\[
 H_j(w(u)+kv)=0
 \quad (u\in S,\ j\in J,\ 1\le k\le N+1).
\]
This removes the equation from the allowable choices of $u$. We may
now fix a single $u$ for all $k$, even if no tuple solves two of the
equations at once.

Start with $d=N$. If all terms of degree greater than $d$ in a row
are known to vanish, the last identity makes a polynomial of degree
at most $d$ in $k$ vanish identically. Its coefficient of $k^d$ is
the degree-$d$ homogeneous part evaluated at $v$. The grid may vary
with the triple because this coefficient is independent of $w(u)$.
Lemma~\ref{lem:sim-directions} shows that the homogeneous part vanishes
everywhere. Thus the hypothesis holds for $d-1$, and descending to
$d=0$ removes every term. Each row contains only one summand at each
degree. Thus every $\alpha_n$ and every $\gamma_{m,\sigma,b}$ vanishes
on the generators of its domain, so $\Lambda=0$. The columns span,
since a proper subspace has a nonzero algebraic annihilator even in
infinite dimension.

Finally, for each positive even $a\le m-2$ add to the $(m,\sigma,b)$
slot the contraction of the $(m-a,\sigma,b+a)$ slot by
$c_{m,a}L_\sigma^{\tens a}$ on its first $a$ tensor factors.
Both slots have total weight $m+b$ and the same place is available
since $m-a$ has the parity of $m$. On a pure power the contraction
without the scalar gives
\[
      p^{\tens(b+a)}\longmapsto
           L_\sigma(p)^a\,p^{\tens b}.
\]
The sum $R$ of these off-diagonal maps preserves $\mathcal H_{\le N}$ and
strictly increases the period weight at every step. It vanishes on
the exterior summands. Hence $R^{N-1}=0$ and $1+R$ has inverse
$\sum_{j=0}^{N-2}(-R)^j$. Equation~\eqref{eq:corrected} says exactly
that $M_U(x)=(1+R)M_P(x)$, proving the assertion.
\end{proof}

\subsection{The boundary on truncated primitives}

We next construct maps on all of $T_n$. We will use the following
elementary exactness argument several times. For any linear map $f$
over a field, choose a complement of its kernel and a complement of
its image. Relative to the resulting direct sums, $f$ is zero on
the kernel and an isomorphism from the first complement to its image.
Tensoring with a vector space, or extending the scalar field, preserves
these direct sums and the inverse on the isomorphic summands. Thus the
kernel after tensoring is the tensor product of the original kernel
with the new factor. In particular an injection stays injective,
without any dimension restriction.

We use the exterior convention for \eqref{eq:cut}, with tensor
representative $u\tens v-v\tens u$ for $u\wedge v$. Put
\[
 \partial_2=-\delta|_{T_2}:T_2\longrightarrow\bigwedge^2G.
\]
For $n>2$ the vanishing of the truncated cut means that the full cut
of $y\in T_n$ can be written
$\delta y=\sum_i u_i\wedge v_i$ with $u_i\in\Lcal_{n-1}$ and
$v_i\in G$. Take its component in that order,
$\partial_n y=\sum_i u_i\tens v_i$.

\begin{lemma}\label{lem:sim-cut}
The map $\partial_n$ for $n>2$ has values in $T_{n-1}\tens_\Q G$.
In every weight $n\ge2$ its kernel on $T_n$ is $P_n^0$.
For the symbols one has
\[
    \partial_2[x]_2=\ell(1-x)\wedge\ell(x),\qquad
    \partial_n[x]_n=[x]_{n-1}\tens\ell(x)\quad(n>2).
\]
Two successive steps $\partial_n,\partial_{n-1}$ with $n\ge4$
give symmetric logarithm slots. At $n=3$, wedging all three
logarithm slots of $(\partial_2\tens1)\partial_3$ gives zero.
\end{lemma}

\begin{proof}
Extend $\delta$ to the exterior algebra as a derivation of exterior
degree one. The co-Jacobi identity from Section~\ref{sec:formal}
gives $0=\delta^2y=\sum_i\delta u_i\wedge v_i$, as $\delta$ kills
$G$. The component having exactly one weight-one factor is
$\sum_i\db u_i\tens v_i=0$. By exactness of tensoring over $\Q$,
$\partial_n y$ belongs to $T_{n-1}\tens_\Q G$. We may therefore
choose all $u_i$ in $T_{n-1}$. For $n\ge4$ the part with exactly
two weight-one factors now states that
$(\partial_{n-1}\tens1)\partial_n y$ maps to zero under projection
of its last two slots to $\bigwedge^2G$. This is symmetry in those
slots. If $n=3$ all three factors have weight one, giving the asserted
wedge identity. The kernel claim follows since on $T_n$ these maps
retain every possible component of the full cut.

For $x=0$ the symbol formulas follow from sparsity and $\ell(0)=0$.
Suppose $x\ne0$. For the triangle $\Cor(1,0,x)$ the first two pivots involve the pair
$\{1,0\}$ with logarithm zero. The last pivot gives
$\ell(1-x)\wedge\ell(x)$. The minus sign defining $[x]_2$ cancels
the minus in $\partial_2$. In the tensor implementation the
projection to the exterior square sends $u\tens v-v\tens u$ to
$2u\wedge v$, so the corresponding scalar there is $-1/2$.

For $n>2$ rotate the list to $(x,1,0^{n-1})$. A child of weight
at least two needs at least two nonzero entries to survive. Between
the two children there are at most three such entries, counting the
pivot twice. A surviving cut must therefore have one child of
weight one and share a nonzero pivot. Both marked entries must
remain in the longer child. Thus the short child must join a marked
pivot to its adjacent zero. At the pivot $1$ this gives logarithm
zero, while at $x$ the cut has the longer child first and the pair
$(x,0)$ second. The longer child rotates to $(1,0^{n-2},x)$.
Its sign agrees with that of the original symbol, giving the formula.
In particular all these symbols are killed by the truncated cut.
\end{proof}

\paragraph{Equivalence of the two scalar period conditions.}
The correction in \eqref{eq:corrected} was triangular on the target
of Proposition~\ref{prop:tensor}. There is also a direct comparison
on the source. For $2\le m\le N$, consider the assertion
\[
 \sum_{x\in X_\eta}d_x[x]_m=0
 \quad\Longrightarrow\quad
 \sum_{x\in X_\eta}d_x P_m(\sigma x)=0
 \qquad(\sigma\in\Sigma_m)
\]
for finitely supported rational coefficients. The family of these
assertions through $N$ is equivalent to the same family with $U_m$ in
place of $P_m$. In particular one may use the uncorrected classical
periods in test~\textup{(II)} of Proposition~\ref{prop:tests}.

Indeed, the two versions agree in weights two and three. Suppose
the assertions for $P_r$ hold in all weights $2\le r<m$. For each
positive even $a\le m-2$, applying $a$ successive boundary maps on
the leftmost factor of the given relation yields
\[
 \sum_x d_x [x]_{m-a}\tens\ell(x)^{\tens a}=0
 \quad\text{in }T_{m-a}\tens_\Q G^{\tens a}.
\]
When $m-a=2$, the last map used is $\partial_3:T_3\to T_2\tens_\Q G$.
The weight-two factor is left intact, so the exterior map $\partial_2$
never occurs in this computation.
The lower-weight assertion makes $[x]_{m-a}\mapsto P_{m-a}(\sigma x)$
a rational linear functional on the span of these symbols, since
$\Sigma_{m-a}=\Sigma_m$. Extend it linearly to $T_{m-a}$.
Applying this functional and $a$ copies of $L_\sigma$ to the
respective factors, and multiplying the real values, gives
\[
       \sum_x d_x P_{m-a}(\sigma x)\log^a|\sigma x|=0.
\]
Every correction term therefore vanishes on the relation. The two
weight-$m$ assertions are equivalent under the lower-weight assertions,
which proves the claim by induction. No rank bound is required.
We use $U_m$ below to agree with the realization formula.

\subsection{The exterior condition at the last step}

We record why the symmetries just proved suffice for membership in
the spaces used in Proposition~\ref{prop:tensor}. The point is to
control arbitrary truncated primitives before their generation by
classical symbols is known.

\begin{lemma}\label{lem:sim-koszul}
A tensor in $E^{\tens b}$ belongs to $S^bE$ exactly when it is
invariant under adjacent transpositions. A tensor in
$\bigwedge^2E\tens E^{\tens(n-2)}$ belongs to $B'_n(E)$ exactly
when its last $n-2$ slots are symmetric and, for $n>2$, wedging
its exterior factor with the first of those slots gives zero.
\end{lemma}

\begin{proof}
Adjacent transpositions generate the permutation group, and
averaging over it projects onto its invariants. For $b>0$, the sum
of all permutations of $v_1\tens\cdots\tens v_b$ is
\[
 \sum_{I\subseteq\{1,\ldots,b\}}(-1)^{b-|I|}
                         \left(\sum_{i\in I}v_i\right)^{\tens b}.
\]
Indeed terms omitting an index cancel and every other term uses
each index once. This proves the first claim, with $b=0$ immediate.
It also identifies the ordinary symmetric power with $S^bE$ by
averaging. Write products in this symmetric algebra multiplicatively.

For fixed $n$ consider
$C^j=\bigwedge^j E\tens S^{n-j} E$ for $0\le j\le n$.
Write $\omega=u_1\wedge\cdots\wedge u_j$ and
$f=v_1\cdots v_{n-j}$. Use the maps
\begin{align*}
 D(\omega\tens f)&=\sum_{i=1}^{n-j}
       (v_i\wedge\omega)\tens v_1\cdots\widehat{v_i}\cdots v_{n-j},\\
 H(\omega\tens f)&=\sum_{i=1}^j(-1)^{i-1}
      (u_1\wedge\cdots\wedge\widehat{u_i}\wedge\cdots\wedge u_j)
      \tens u_i f .
\end{align*}
The formulas respect alternation on the left and symmetry on the
right. The first map raises $j$ by one and the second lowers it,
with zero beyond the endpoints. Two successive transfers by $D$
cancel in pairs by alternation. In $DH+HD$, moving two distinct
factors in opposite directions also cancels since insertion at the
front shifts the sign of the omitted exterior factor. Returning
the same factor gives $j$ copies of the identity in $DH$ and
$n-j$ in $HD$. Thus
\[
                   D^2=0,\qquad DH+HD=n\,\mathrm{id}.
\]
In particular $\Ker(D|_{C^2})=D(C^1)$, because a vector $z$ in
this kernel equals $D(Hz/n)$. At $j=2$ and $n>2$, $D$ is $n-2$
times the single wedge test on the averaged tensor. At $n=2$
there is no test. Since $C^1$ is spanned by $q\tens p^{n-1}$ and
\[
             D(q\tens p^{n-1})=(n-1)(p\wedge q)\tens p^{n-2},
\]
its image is exactly $B'_n(E)$. All computations use finite sums,
regardless of the dimension of $E$.
\end{proof}

\subsection{Recovering the periods on full primitives}

We now specify precisely the arithmetic input. The only two facts
needed in each weight $2\le m\le N$ are the bound
\begin{equation}\label{eq:bound}
                    \dim_\Q P_m^0\le m_m
\end{equation}
and the existence of a real-linear map
\begin{equation}\label{eq:sim-u}
 \mathcal U_m:\R\tens_\Q T_m\longrightarrow\R^{\Sigma_m},
 \qquad \mathcal U_m(1\tens[x]_m)
                    =\big(U_m(\sigma x)\big)_{\sigma\in\Sigma_m}
                    \quad(x\in X_\eta).
\end{equation}
Proposition~\ref{prop:tests} and its application to the realization
data give these inputs. More explicitly, \eqref{eq:bound} uses the
\emph{full} kernel and the rank clause of (B). The maps of
\eqref{eq:sim-u} come from Appendix~\ref{app:low} in weights two
and three. In higher weights they can be taken to be the scalar
extensions of
\[
 y\longmapsto
 \left(\gamma_m^{-1}p_m\big(e_\sigma(\rho^{-1}y)\big)\right)_{\sigma\in\Sigma_m},
\]
where $\gamma_m$ is the coefficient computed in
Section~\ref{sec:twotests}. Only the realization over $F$ is inverted.
The argument below works with any maps satisfying \eqref{eq:sim-u}.
It uses neither injectivity of these maps as an assumption nor a
comparison of their values with those of $r_m$ on a basis.

Write $T_{n,\R}=\R\tens_\Q T_n$ and $P^0_{n,\R}=\R\tens_\Q P_n^0$.
We use $\partial_n$ also for its scalar extension, identifying
exterior and tensor powers by their natural base-change maps.
For $y\in T_{n,\R}$ define successively
\begin{align*}
   Y_n&=y,\qquad
   Y_{m-1}=(\partial_m\tens1)Y_m
               &&(n\ge m>2),\\
   Y_1&=(\partial_2\tens1)Y_2 .
\end{align*}
At $m=n$ the tensor $Y_n$ has an empty logarithm tail. If
$Y_m\in T_{m,\R}\tens E^{\tens(n-m)}$ and $m>2$, the next step
replaces its left factor by one in $T_{m-1,\R}\tens E$.
Thus $Y_{m-1}$ has $n-(m-1)$ logarithm slots. At every step the
new logarithm is placed immediately before the old ones. Each pair of
adjacent logarithms is symmetric by Lemma~\ref{lem:sim-cut} applied
to the two steps creating that pair. Later operations leave those
slots unchanged. At $m=2$ the last operation gives an exterior pair
instead of a new logarithm. For $n>2$ the last two operations give
the wedge test on $Y_1$. Lemma~\ref{lem:sim-koszul} therefore gives a
well-defined map
\begin{equation}\label{eq:sim-J}
 J_n:T_{n,\R}\longrightarrow \mathcal H_n,\qquad
 y\longmapsto
 \left(Y_1,\big((\mathcal U_m\tens1)Y_m\big)_{m=2}^n\right).
\end{equation}

On input $1\tens[x]_n$ each step above weight two
decreases the symbol weight by one and prepends $p_x$ to the tail.
After $n-m$ steps we have
$Y_m=(1\tens[x]_m)\tens p_x^{\tens(n-m)}$. The last step gives
\eqref{eq:bottom}. Thus $\bigoplus_{n=2}^N J_n$ sends the scalar
extension of a diagonal symbol to $M_U(x)$.

\begin{lemma}\label{lem:recover}
For every $2\le n\le N$, the restriction of $\mathcal U_n$ to
$P^0_{n,\R}$ is an isomorphism onto $\R^{\Sigma_n}$ and $J_n$ is
injective.
\end{lemma}

\begin{proof}
First, $J_n$ is surjective in every weight. Indeed the image of
$\bigoplus J_n$ contains every $M_U(x)$, so Proposition~\ref{prop:tensor}
makes that image all of $\mathcal H_{\le N}$. Project to any one weight.

We prove the two claims together, in order from $2$ to $N$.
At weight two the map is
$J_2=(\partial_2,\mathcal U_2)$. For any
$v\in\R^{\Sigma_2}$ choose $y$ mapping to $(0,v)$. Its first
component gives $y\in P^0_{2,\R}$ by Lemma~\ref{lem:sim-cut}
and scalar extension. This proves surjectivity of the period on
that subspace. The dimension bound \eqref{eq:bound} makes the
restriction bijective. Any $y$ in $\Ker J_2$ also lies in this
subspace and has period zero, so $y=0$.

Now let $3\le n\le N$ and assume the two claims in weight $n-1$.
For $y\in T_{n,\R}$, separate the final logarithm slot in every
component of $J_n(y)$ except its top period. The resulting tuple is
\[
                  (J_{n-1}\tens1_E)\partial_n y
                         \quad\text{in }\mathcal H_{n-1}\tens E .
\]
Indeed the first extracted logarithm stays at the far right.
For a period in weight $m\le n-1$, separating that slot leaves
$n-1-m$ slots. For the exterior component the remaining tail has
$n-3$ slots. These are exactly the counts for $J_{n-1}$. The
inclusions of the symmetric and exterior subspaces remain injective
on tensoring with $E$, so vanishing can be read in the ambient
tensor powers. Since $J_{n-1}$ is injective, $J_{n-1}\tens1_E$ is
injective by the splitting argument above.

Given $v\in\R^{\Sigma_n}$ choose $y$ mapping to $v$ in the top
period slot and zero elsewhere. The preceding identity forces
$\partial_n y=0$. Thus $y\in P^0_{n,\R}$, which proves
surjectivity of the restricted $\mathcal U_n$. The bound
\eqref{eq:bound} makes it bijective, even when $\Sigma_n$ is empty.
Finally, any $y$ with $J_n(y)=0$ lies in $P^0_{n,\R}$ by the same
argument on the lower components, and its top period is zero. Hence
$y=0$, proving the second claim and completing the step through $N$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sim}]
The combined coordinate map is now an isomorphism, and the images of
the diagonal tuples span by Proposition~\ref{prop:tensor}. Let $W$
be their rational span in $\bigoplus_{n=2}^N T_n$. The quotient
$(\bigoplus T_n)/W$ becomes zero on extension to $\R$. A nonzero
vector in a rational vector space can be extended to a basis, so it
stays nonzero after scalar extension. The quotient must therefore
already be zero over $\Q$. This proves simultaneous generation.
\end{proof}

The proof also shows where the arithmetic bound is used. Given the
symbol values, surjectivity in weight $n$ on full primitives follows
as soon as the lower coordinate maps are injective. The upper bound
in weight $n$ turns that surjectivity into injectivity, allowing the
next step. Neither a covolume nor an integral comparison map enters
this induction.

In particular the inequality in \eqref{eq:bound} is an equality in
each weight under these hypotheses. There is a useful converse to
the argument. Given the values \eqref{eq:sim-u}, one may instead
assume in each weight that $\mathcal U_n$ separates the elements of
$P^0_{n,\R}$. At the induction step the surjectivity just proved gives
an isomorphism on that space, and hence the dimension bound over $\Q$.
The separation here is over $\R$ after scalar extension. Injectivity
on rational vectors alone would not suffice. \paragraph{Removing prescribed arguments.}\label{par:omit}
The span in \eqref{eq:sim} is unchanged if one deletes an arbitrary
finite subset of $X_\eta$, even one containing $1/2$. In fact, fix
any finite-dimensional subspace $D\subset G=\Q\tens_\Z F^\times$.
We can keep only those $x$ for which $\ell(x)$ and $\ell(1-x)$
are linearly independent modulo $D$.

To see this, choose a finite set of primes outside which all
valuations vanish on $D$, using a basis and writing each basis
element as a finite rational combination of multiplicative classes.
For any one triple in the interpolation proof of
Proposition~\ref{prop:tensor}, add the prime divisors of $abc$ to
this set. The same set works for all the powers of the triple.
Choose the common grid at a sufficiently large scale. Its factors
are units at every prime in this set by the roughness condition of
Section~\ref{sec:count}. Each factor has a prime divisor, since
the scaled supports lie in compact subsets of $F_\infty^\times$ and
the absolute field norms grow at least as a positive constant times
$H^d$. Choose one prime dividing a factor in $A$ and another dividing
a factor in $B$. Coprimality across labels implies that on
$(\ell(x),\ell(1-x))$ these two valuations give a diagonal matrix
with positive diagonal. Both valuations annihilate $D$.

Thus every solution used to test \eqref{eq:sim-ann} already has
the desired independence. The interpolation argument gives the
same tensor span on the restricted set. Applying the injectivity
of $\bigoplus J_n$ and descending to $\Q$ proves the assertion.
For a finite exclusion list it suffices to include the multiplicative
classes of its elements in $D$. This refinement uses the construction
of the grid and is separate from the Lean statement of generation.

The valuation prescription in Corollary~\ref{cor:finite} concerns
cycle periods. It cannot be imposed in general on the span in
\eqref{eq:sim}. For example, over $\Q$, imposing
$v_3(x)=v_3(1-x)=0$ makes the $v_2\wedge v_3$ evaluation of
$\delta[x]_2$ vanish on every allowed argument. The same evaluation
on $[3]_2\in K_2^{\mathrm{tr}}$ is nonzero.

\section{From diagonal symbols to depth}\label{sec:depth}

We now take \eqref{eq:sim} as the sole arithmetic input. We will
lift a word of length $j$ in classical symbols by cutting a correlator
with a single string of zeros. The first attempt gives a sum over all
distributions of the total weight among the $j$ positions. The
simultaneous assertion is precisely what allows us to select one
distribution. All the arguments of the correlators will remain in $F$.

Write $L=\LL$, $T_m=K_m^{\mathrm{tr}}$ for $m\ge2$ and
$V=\bigoplus_{m\ge2}T_m\subset L$. Set $d_L:L\to L\tens L$ equal
to the tensor form of $\db$, using
$u\wedge v\mapsto u\tens v-v\tens u$. Thus $\Ker d_L=V$.
Weights are an extra grading on ordinary rational vector spaces.
Interchanging two letters incurs no sign depending on their weights.

For clarity, a cut with $j$ output letters uses $j-1$ cobrackets.
We denote this map by $C_j$. Its domain is all of $L$ and its
letters initially belong to $L$. We first show that $C_j$ kills
$\D_{j-1}L$. We then show that the letters lie in $V$ whenever
$C_{j+1}$ vanishes. Finally we lift every word
on $V$ by a class in $\D_j L$. The last step needs the simultaneous
choice of coefficients in \eqref{eq:sim}. The first two follow from
the cut and the filtration alone.

\subsection{Two descriptions of depth and the classical criterion}

Lemma~\ref{lem:tuples} lets us use either integral depth or
the count of nonzero positions in a correlator. Allowing the endpoint
$a=0$ adds nothing, since the two terms of the integral then agree
by cyclicity. We count positions with multiplicity.

We recall the filtration argument of \cite[Lemma~41]{CMRR}.
For a list $B$, denote its number of nonzero positions by $\nu(B)$.
In a summand of \eqref{eq:cut} the two lists $B',B''$ share only
the position of the pivot $b$. Thus
\begin{equation}\label{eq:depth-count}
 \nu(B')+\nu(B'')=\nu(B)+\mathbf 1_{\{b\ne0\}} .
\end{equation}
After truncation both factors must have weight at least two, and
each must have at least two nonzero positions to survive. The sum
of their depth bounds $\nu(B')-1$ and $\nu(B'')-1$ is at most
$\nu(B)-1$. Therefore
\begin{equation}\label{eq:depth-filter}
 d_L(\D_k L)\ \subset\
 \sum_{\substack{u,v\ge1\\u+v\le k}}\D_u L\tens\D_v L.
\end{equation}
In particular $\D_1 L_m\subset T_m$ for $m\ge2$.
Each $[a]_m$ with $a\in F^\times$ belongs to $\D_1 L_m$.
Projecting \eqref{eq:sim} to weight $m$ gives the reverse
inclusion and, for every $\eta>0$,
\begin{equation}\label{eq:depth-first}
  T_m=\D_1 L_m
     =\spn_\Q\{[a]_m:a\in X_\eta\}
     =\spn_\Q\{[a]_m:a\in F^\times\}.
\end{equation}

This proves the classical criterion on the full component $\Lcal_m$
for $m\ge2$, since projection is an isomorphism in those weights.
In weight one the projection is zero. The full integral gives
$\Li_1^{\Lcal}(a)=-\ell(1-a)$, since $\ell(-1)=0$ over $\Q$ and
$\Cor(0,1)=0$. For $u\in F^\times\setminus\{1\}$ take $a=1-u$ to
obtain $-\ell(u)$, and $\ell(1)=0$. These classes span $\Lcal_1$.
This handles the full domain in \cite[Conjecture~42]{CMRR}.
The rest of the argument concerns the projected space $L$ in
\cite[Conjecture~44]{CMRR}.

\subsection{Words modulo shuffles and their separating tests}

We specify the target of every iterated cut. For $j\ge1$ put
\[
 Q_j(U)= U^{\tens j}\Big/
 \spn_\Q\{u\mathbin{\Sh}v:\ |u|,|v|\ge1,\ |u|+|v|=j\},
\]
where $|u|$ denotes length and $\mathbin{\Sh}$ sums all
order-preserving interleavings. Write
$\langle u_1|\cdots|u_j\rangle$ for the class of a tensor.
Each interleaving counts, including when letters coincide.
In particular $Q_2(U)=\bigwedge^2 U$.

Label the leaves of a planar binary tree $t$ by covectors on $U$.
Its associative expansion $E(t)$ is the covector at a leaf and
$E(s)E(r)-E(r)E(s)$ at a node $[s,r]$, using concatenation.
We pair this expansion against a tensor by contracting in order.
With graded letters we use covectors supported
on individual weights. A test in total weight $n$ can contribute
only when its leaf weights sum to $n$.

\begin{lemma}\label{lem:depth-separation}
The pairings with all length-$j$ bracket trees vanish on shuffles
and separate the classes of $Q_j(U)$. In each weight it suffices
to use homogeneous tests of that weight.
\end{lemma}
\begin{proof}
Every tensor under consideration has its letters in a finite-dimensional
graded subspace. A linear retraction splits the inclusion of this
subspace on word quotients, and each covector there extends to $U$.
We can therefore do the calculation in finite dimension.

On the tensor algebra of the dual let $\Delta_{\!u}$ be multiplicative
with $\Delta_{\!u} f=f\tens 1+1\tens f$. On a word it distributes
its positions between two ordered subwords in all ways. Its transpose
is the shuffle product. A leaf is primitive by definition. If the
two child expansions $P,Q$ are primitive, then
\[
 \Delta_{\!u}(PQ-QP)=(PQ-QP)\tens 1 +1\tens(PQ-QP)
\]
by cancellation of the two mixed terms $P\tens Q$ and $Q\tens P$.
This proves primitivity of every tree expansion by induction on the
number of leaves. Pairing the coproduct with two nonempty words
gives zero, which proves the vanishing on shuffles.

For the converse let $R$ take $f_1\cdots f_j$ to the associative
expansion of $[f_1,[\ldots,[f_{j-1},f_j]\ldots]]$, with $R(f)=f$.
Write $N(w)=|w|w$, $S(w)=(-1)^{|w|}\operatorname{rev}(w)$,
and let $\mu$ concatenate. Then
\[
 R=\mu(N\tens S)\Delta_{\!u}
 \qquad\text{on nonempty words}.
\]
Indeed $A=\mu(\mathrm{id}\tens S)\Delta_{\!u}$ satisfies
$A(1)=1$ and $A(fw)=fA(w)-A(w)f$. Thus $A(f)=0$, and if $A$
vanishes on words of length $j\ge1$, the recurrence gives zero on
every word of length $j+1$. For $B=\mu(N\tens S)\Delta_{\!u}$ the
same distribution of the first letter gives
\[
  B(fw)=fB(w)-B(w)f+fA(w).
\]
The extra term comes from $N(fu)=fN(u)+fu$ when $f$ enters the
first factor. In the second factor $S(fv)=-S(v)f$. Now $B(f)=f$.
If $B(w)=R(w)$ for all words of length $j\ge1$, the recurrence
gives $B(fw)=fR(w)-R(w)f=R(fw)$. This proves the identity.
Transposing concatenation splits a tensor word into a prefix and
a suffix. Transposing $N$ multiplies by the prefix length and
transposing $S$ reverses the suffix with its sign. Hence
\begin{equation}\label{eq:depth-transpose}
 R^\vee(w)=\sum_{w=uv}|u|(-1)^{|v|}
                  u\mathbin{\Sh}\operatorname{rev}(v).
\end{equation}
Here the splits are consecutive and include both empty end pieces.
Modulo shuffles just the term $v=1$ (the empty word) survives,
with value $j w$. If $z$ is killed by every tree then
$R^\vee z=0$, since products of covectors separate tensors.
Consequently $j[z]=0$ and $[z]=0$ over $\Q$. All the operations
preserve the sum of the weights.
\end{proof}

In the notation of \cite[\S4.3]{CMRR}, $Q_j(U)$ realizes $\coL_j(U)$.
To make this identification, use the presentation of the dual Lie
representation in \cite[\S3.2.2]{KRS1}, following Whitehouse
\cite[Theorem~2.6]{Whi}. The sign twist in the passage to the
dual Lie representation converts the signed shuffles there into
ordinary shuffles. Its generators are orders of
$j$ distinct labels, and its relations are the shuffle sums on two
nonempty ordered groups of those labels. Tensoring over
$\Q[\mathfrak S_j]$ with $U^{\tens j}$ sends an order to its
reordered tensor. Before imposing the relations this is the usual
identification of the regular representation tensored over the group
algebra with $U^{\tens j}$. The images of the relations are exactly
the shuffles above, by multilinearity, including for repeated letters.
Right exactness gives the asserted quotient.

In this model the cobracket is deconcatenation
\begin{equation}\label{eq:depth-deconcatenation}
 d_{\rm dec}\langle u_1|\cdots|u_j\rangle
 =\sum_{h=1}^{j-1}
 \langle u_1|\cdots|u_h\rangle\wedge
 \langle u_{h+1}|\cdots|u_j\rangle .
\end{equation}
We use the convention of \cite[Definition~5.7]{KRS1}, interpreting
a wedge by its antisymmetric tensor. Pairing against two trees
$s,r$ gives precisely the test $E([s,r])$ on the original word.
In fact the positive term concatenates their expansions in order
and the negative term in the opposite order. This also proves
well-definedness, since pairs of separating tests separate tensors
by restriction to the finite spans of their factors. The same
argument with three trees gives co-Jacobi from Jacobi of the
commutator. This comparison with the abstract cooperad is an
argument in the paper. Lean uses the concrete shuffle quotient.

For $U=L$ or $V$ and total weight $n\ge2$, the index set used in
\code{Shuffle.model} has the $n-1$ weights $2,\ldots,n$. Choosing
a basis in each weight identifies the weight-$n$ part of $U^{\tens j}$
with the free space on length-$j$ words of that weight in the disjoint
union of these bases. Expanding the inputs of each shuffle in the
bases shows that the relations among these words are exactly the
span of the basis-word shuffles. The quotient is therefore $Q_j(U)_n$.
This finite range of weights puts no bound on the number of letters
in a basis. Moreover every covector on a weight space extends to the
ambient space, so restricting ambient covectors gives every leaf
test used in Lemma~\ref{lem:depth-separation}.

\subsection{Constructing the iterated cut and detecting its letters}

On $L^\vee$ use the bracket $[f,g](y)=(f\tens g)d_Ly$.
For a tree $t$ on these covectors let $t_L$ denote its evaluation
by this bracket. We claim there is a unique map
$C_j:L\to Q_j(L)$ with
\begin{equation}\label{eq:depth-test}
 \langle E(t),C_j(y)\rangle=t_L(y)
 \quad\text{for all trees with $j$ leaves}.
\end{equation}
This is the length-$j$ component $\db^{[j-1]}$. For example
$C_1=\mathrm{id}$ and $C_2=\db$ in the exterior square convention.

For existence form the tensors
$H_1(y)=y$ and $H_{j+1}(y)=(\mathrm{id}\tens H_j)d_Ly$.
The desired class is $C_j(y)=j^{-1}[H_j(y)]$. To check this, first
observe that a tensor product of $j$ covectors on $H_j(y)$ reads
their right-nested bracket on $y$. For $j=1$ it reads the covector
itself. If the assertion holds for $j$ and the last $j$ covectors
give the right-nested bracket $g$, adjoining $f$ in front gives
$(f\tens g)d_Ly=[f,g](y)$. This proves the assertion for $j+1$.

Let $P$ send a nonempty word of covectors to its right-nested
bracket in $L^\vee$. Let $J$ send $f_1\cdots f_p$ to the operator
$\operatorname{ad}_{f_1}\cdots\operatorname{ad}_{f_p}$ on $L^\vee$.
Extend both linearly. We prove together that
\[
 J(E(t))=\operatorname{ad}_{t_L},
 \qquad P(E(t))=j\,t_L
\]
for trees with $j$ leaves. The second identity is the
Dynkin--Specht--Wever lemma, the unit-weight case of
\cite[Theorem~1.1]{Lak}. A single leaf $f$ gives
$\operatorname{ad}_f$ and $f$. For $t=[s,r]$ with branch lengths
$p,q$, assume both identities on each branch. Multiplicativity of
$J$ and Jacobi give
$J(E(t))=[\operatorname{ad}_{s_L},\operatorname{ad}_{r_L}]
=\operatorname{ad}_{[s_L,r_L]}$.
For any nonempty words $u,v$, right-nesting $uv$ gives $J(u)P(v)$.
Thus
\begin{align*}
 P(E(t))&=J(E(s))P(E(r))-J(E(r))P(E(s))\\
        &=[s_L,q r_L]-[r_L,p s_L]=(p+q)[s_L,r_L].
\end{align*}
This proves both identities at the node. Pairing $H_j(y)$ with
$E(t)$ therefore gives $j\,t_L(y)$, proving \eqref{eq:depth-test}
after division by $j$. In particular for $j=2$,
$[u\tens v-v\tens u]=2\langle u|v\rangle$, in agreement with the
exterior square convention. Uniqueness follows
from Lemma~\ref{lem:depth-separation}. This construction explains
the factor $1/j$ in a right-nested tensor representative. No such
factor is inserted into the individual bracket tests.

The normalization can also be checked by cutting a word into two
specified lengths. If $p,q\ge1$ and $\operatorname{pr}_{p,q}$ selects
the length-$(p,q)$ component of the tensor cobracket, then
\[
  \operatorname{pr}_{p,q}\,d_{\rm dec} C_{p+q}
      =(C_p\tens C_q)d_L .
\]
Indeed, a pair of trees $s,r$ of lengths $p,q$ evaluates the left
side by the test $E([s,r])$ and the right side by $[s_L,r_L]$.
They agree by \eqref{eq:depth-test}, and the pairs of tests separate
tensors. This also covers $p=q$, when the two orders come from the
same split. Thus the components are compatible with the cobracket
before passing to any depth quotient.

Set $B_j=\Ker C_{j+1}$ for $j\ge0$. Then $B_0=0$ and
$B_{j-1}\subset B_j$ for $j\ge1$, since any tree with $j+1$
leaves has two sibling leaves whose bracket can be read as a
single covector. Also $\D_j L\subset B_j$. To prove this, we show
by induction on tree size that a tree with $h$ leaves kills every
$\D_j L$ with $j<h$. For $h=1$ this is $\D_0L=0$. If its branches
have sizes $p,q$ and the assertion holds for both branches, consider
a term of \eqref{eq:depth-filter} with $u+v\le j<p+q$. Either
$u<p$ or $v<q$, so one of the branch evaluations vanishes by the
inductive hypothesis. This proves the assertion at the node.
Take $h=j+1$ and use separation.

\begin{lemma}\label{lem:depth-letters}
For every $j\ge1$, $C_j(B_j)\subset Q_j(V)\subset Q_j(L)$.
In particular $C_j$ induces an injection
$B_j/B_{j-1}\hookrightarrow Q_j(V)$.
\end{lemma}
\begin{proof}
Choose a graded linear retraction $\pi:L\to V$ with inclusion
$\iota:V\hookrightarrow L$. Functoriality gives
$Q_j(\pi)Q_j(\iota)=\mathrm{id}$, justifying the second inclusion.
Fix $y\in B_j$ and a tree with $j$ leaves. Hold all its labels
except one fixed. The value on $y$ as a function of the remaining
covector $\lambda$ is $\lambda(z)$ for some $z\in L$. Indeed,
contract all other slots in the finitely many terms given by
\eqref{eq:depth-test} and a tensor representative of $C_j(y)$.

Replacing this leaf by $[f,g]$ gives a tree with $j+1$ leaves.
Its value is zero, hence $(f\tens g)d_Lz=0$ for all $f,g$.
Consequently $z\in V$. Replacing $\lambda$ by $\lambda\iota\pi$
preserves the value. Repeat at every leaf, each time holding the
new labels in the other positions fixed. Separation gives
$C_j(y)=Q_j(\iota\pi)C_j(y)$. The kernel on $B_j$ is $B_{j-1}$
by definition and nesting.
\end{proof}

\subsection{The signed lift with a single string of zeros}

The sum over ordered weight decompositions in
\eqref{eq:depth-word} occurs in the proof of \cite[Theorem~5]{CGRR}.
We verify it here for our signed correlator and cut conventions,
working throughout over the number field $F$.

For $1\le j\le n$, $n\ge2$, take $a_1,\ldots,a_j\in X_\eta$,
put $b_0=1$ and $b_h=b_{h-1}/a_h$, and define
\begin{equation}\label{eq:depth-block}
 W_{n,j}(a_1,\ldots,a_j)
 =-\Cor(b_0,b_1,\ldots,b_j,0^{n-j})\in\D_j L_n .
\end{equation}
Here and below we take the projected correlator. Only the $a_h$
are required to lie in $X_\eta$. Partial products and their
inverses need not belong to the window.

There is an exact relation with the multiple polylogarithms of
\cite[(23), (26)]{CMRR}. Put $W_{n,0}=-\Cor(1,0^n)=0$. With
$j$ trailing indices equal to one, we have
\begin{align*}
 &W_{n,j}(a_1,\ldots,a_j)-W_{n,j-1}(a_1,\ldots,a_{j-1})\\
 &\qquad=(-1)^{j+1}
   \Li^{\Lcal}_{n-j;1,\ldots,1}(a_1^{-1},\ldots,a_j^{-1}).
\end{align*}
Indeed, the definition of the polylogarithm gives
\[
 \Li^{\Lcal}_{n-j;1,\ldots,1}(a_1^{-1},\ldots,a_j^{-1})
 =(-1)^j I^{\Lcal}(0;0^{n-j},b_0,\ldots,b_{j-1};b_j).
\]
The first correlator of the integral rotates to $-W_{n,j}$.
The second has one extra initial zero and omits $b_j$, so it
rotates to $-W_{n,j-1}$. This proves the identity and gives the
usual congruence modulo $\D_{j-1}$ by dropping the shorter block.

\begin{proposition}\label{prop:depth-block}
The iterated cut of \eqref{eq:depth-block} is
\begin{equation}\label{eq:depth-word}
 C_j W_{n,j}(a_1,\ldots,a_j)
 =\sum_{\substack{m_1+\cdots+m_j=n\\m_h\ge2}}
   \langle [a_1]_{m_1}|\cdots|[a_j]_{m_j}\rangle .
\end{equation}
Each ordered weight pattern occurs once before passing to the quotient.
\end{proposition}
\begin{proof}
We induct on $j$ simultaneously for all $n\ge\max(2,j)$ and
all allowed choices of the arguments.
For one letter, scaling $(1,1/a_1,0^{n-1})$ by $a_1$ and rotating
gives $(1,0^{n-1},a_1)$. The initial minus sign therefore gives
$[a_1]_n$. If $n<2j$, there are no homogeneous tests of length
$j$ and weight $n$ because $L$ starts in weight two. Both sides
vanish.

Suppose $j>1$ and $n\ge2j$, and assume \eqref{eq:depth-word} for
every shorter positive length in every allowed weight.
Test by a homogeneous tree $[s,r]$ with branch
lengths $p,q$ and weights $A,B$ respectively. Thus $p+q=j$,
$A+B=n$, $A\ge2p$ and $B\ge2q$. Consider the positive orientation
of a summand of the cut of the \emph{unsigned} correlator. Its first
list must have weight $A$ and at least $p+1$ nonzero positions,
since a smaller count is killed by the $p$-leaf test. The second
must have weight $B$ and at least $q+1$ such positions. By
\eqref{eq:depth-count} both counts are exact and the pivot is
nonzero. The lists have $A-p\ge1$ and $B-q\ge1$ zeros respectively.
Consequently the gap separating the two parts lies strictly inside
the string of zeros. The first list must run from the pivot through
$b_j$ and include exactly $p+1$ nonzero positions. Its pivot is
therefore $b_q$. There is exactly one such cut, with lists, up to
cyclic rotation,
\[
  (b_q,\ldots,b_j,0^{A-p}),\qquad
  (b_0,\ldots,b_q,0^{B-q}).
\]
Scaling the first by $1/b_q$ starts the suffix at $1$. No
distinctness of the field values at marked positions was used.

For clarity write $s(U)$ for $s_L(U)$ and
$W_{A,p}(i)$ for the block with arguments
$a_{i+1},\ldots,a_{i+p}$. The positive orientation just computed
gives $s(W_{A,p}(q))r(W_{B,q}(0))$ before applying the outer
minus sign, since the signs of the two inner blocks cancel.
Exchanging the branches computes the negative orientation. Thus
the value on the signed block is
\begin{equation}\label{eq:depth-orientation}
 s(W_{A,p}(0))\,r(W_{B,q}(p))
 -
 r(W_{B,q}(0))\,s(W_{A,p}(q)).
\end{equation}
When both orientations use the same cut, the two evaluations still
enter with opposite signs.

Since $p,q<j$ and $A\ge2p$, $B\ge2q$, the inductive hypothesis
applies to all four blocks in \eqref{eq:depth-orientation}.
The first product combines a pattern of $p$ weights summing to $A$
and a pattern of $q$ weights summing to $B$. Concatenation is a
bijection from these pairs to the patterns with prefix of length
$p$ and weight $A$ in \eqref{eq:depth-word}. The second product
uses a prefix of length $q$ and weight $B$ instead. These are precisely
the evaluations
of $E(s)E(r)$ and $E(r)E(s)$ on this sum, since each test
is homogeneous. Their difference gives the test $E([s,r])$.
Lemma~\ref{lem:depth-separation} completes the induction.
\end{proof}

\subsection{Isolating weights and descending in depth}
Fix $n\ge2$ and $\eta>0$. Let $m_1+\cdots+m_j=n$ with $m_h\ge2$,
and prescribe $v_h\in T_{m_h}$. Every part in any such composition
is at most $M=n-2(j-1)$, since the other $j-1$ parts use weight
at least $2(j-1)$. By \eqref{eq:sim} with $N=M$, for each $h$
we can choose finitely supported
$c_h:X_\eta\to\Q$ such that
\[
 \sum_{a\in X_\eta} c_h(a)[a]_r =
 \begin{cases}
   v_h & r=m_h,\\
   0 & 2\le r\le M,\ r\ne m_h.
 \end{cases}
\]
Use the finite linear combination
\[
 Y=\sum_{a_1,\ldots,a_j\in X_\eta}
       \Big(\prod_{h=1}^j c_h(a_h)\Big)
       W_{n,j}(a_1,\ldots,a_j)\ \in\D_jL_n .
\]
Applying \eqref{eq:depth-word} and taking the sums inside the
individual slots, any other weight pattern has at least one zero
slot. Hence $C_j(Y)=\langle v_1|\cdots|v_j\rangle$.
The coefficients can be chosen independently even if two prescribed
weights agree. Such words span $Q_j(V)_n$, so together with
Lemma~\ref{lem:depth-letters} we have
\begin{equation}\label{eq:depth-sandwich}
 Q_j(V)_n\ \subset\ C_j(\D_j L_n)\
 \subset\ C_j(B_j\cap L_n)\ \subset\ Q_j(V)_n .
\end{equation}
For $n<2j$ this follows directly from vanishing of the word space.
In the limiting case $n=2j$ all letters have weight two, so only
generation in weight two enters this surjectivity calculation.
Injectivity on the graded quotient still requires the descent below,
which uses shorter lengths and hence other weights.

\begin{proof}[Completion of the proof of Theorem~\ref{th:G}]
The classical assertion was proved in \eqref{eq:depth-first} and
the paragraph following it. We prove $\D_j L_n=B_j\cap L_n$ by
induction on $j$. For $j=0$ both spaces are zero. Assume the
identity at level $j-1$ for some $j\ge1$. For $y\in B_j\cap L_n$,
\eqref{eq:depth-sandwich} gives $Y\in\D_j L_n$ with $C_j(Y)=C_j(y)$.
Thus $y-Y\in B_{j-1}\cap L_n=\D_{j-1}L_n$ by the inductive hypothesis.
Since the depth spaces are increasing, $y=(y-Y)+Y\in\D_j L_n$.
The opposite inclusion follows from the tree bound above.
This proves \eqref{eq:depth}. It also identifies
the kernel of $C_j$ on $\D_jL_n$ with $\D_{j-1}L_n$.
By \eqref{eq:depth-sandwich} the induced map is an isomorphism
\[
 \D_j L_n/\D_{j-1}L_n \ \xrightarrow{\ \sim\ }\ Q_j(V)_n .
\]
The map is uniquely specified by \eqref{eq:depth-test} after
inclusion in $Q_j(L)$. Weight one has zero source and target.
Taking the algebraic direct sum over weights and putting $j=k+1$
gives \eqref{eq:graded}.
\end{proof}

More precisely, start with $y_k\in\D_k L_n$. For $j=k,k-1,\ldots,1$
choose a linear combination $Y_j$ of length-$j$ blocks with
$C_j(Y_j)=C_j(y_j)$, using $Y_j=0$ for $2j>n$. Then
$y_{j-1}=y_j-Y_j\in\D_{j-1}L_n$ by the kernel equality. Since
$y_0=0$, telescoping gives $y_k=\sum_{j=1}^k Y_j$. This proves
spanning by \eqref{eq:depth-block} for
$1\le j\le\min(k,\lfloor n/2\rfloor)$. Also
$\D_{\lfloor n/2\rfloor}L_n=L_n$, since the next length already
has zero weight-$n$ component.

\paragraph{A spanning family of multiple polylogarithms.}
The exact difference formula following \eqref{eq:depth-block} now gives,
for every $\eta>0$ and $n\ge2$,
\[
 \D_k L_n =
 \spn_\Q\left\{
 \Li^{\Lcal}_{n-j;1,\ldots,1}(a_1^{-1},\ldots,a_j^{-1})
 \ \middle|\
 \begin{array}{l}
   1\le j\le\min(k,\lfloor n/2\rfloor),\\
   a_1,\ldots,a_j\in X_\eta
 \end{array}\right\}.
\]
Indeed, for any fixed list $(a_1,\ldots,a_j)$ the differences of
successive blocks on its prefixes telescope to $W_{n,j}$. Conversely
each difference belongs to the span of the blocks of lengths at
most $j$. This passage from blocks to polylogarithms is a deduction
in the paper. The window controls the reciprocals of the displayed
arguments, and the assertion is in the formal quotient.

One can also require that the $2j$ multiplicative classes of
$a_h$ and $1-a_h$ in any single block be independent modulo any
fixed finite-dimensional $D\subset G$. Choose the coefficients for
the first position using the refinement on page~\pageref{par:omit}.
Before choosing the next position, enlarge $D$ by both classes for
every argument in the preceding supports. Each enlargement is
finite dimensional, so the prescription remains possible. In each
term of the multilinear expansion, any relation can now be tested
at its last nonzero position modulo the earlier classes, giving a
contradiction. Prefixes retain the same independence. The argument
therefore applies also to the displayed family of polylogarithms.

\subsection{A consequence for the projected Lie coalgebra}

For the freeness question of \cite[Remark~43]{CMRR}, choose a
graded retraction $\pi:L\to V$ under the hypotheses of
Theorem~\ref{th:G}. The map
\[
 \Phi_\pi:L\longrightarrow\bigoplus_{j\ge1}Q_j(V),\qquad
 y\longmapsto\sum_{j\ge1}Q_j(\pi) C_j(y)
\]
is a filtered isomorphism onto the cofree conilpotent Lie coalgebra
on $V$. The splitting depends on $\pi$.

Indeed only $j\le\lfloor n/2\rfloor$ can occur in weight $n$.
Test the cobracket of $\Phi_\pi(y)$ against trees $s,r$ on $V$.
By \eqref{eq:depth-deconcatenation} its value is that of the
single tree $[s,r]$ on $\Phi_\pi(y)$. By \eqref{eq:depth-test}
this equals the bracket evaluation on $y$ with all leaf labels
pulled back by $\pi$. Applying \eqref{eq:depth-test} to the two
branches separately gives the value of the same pair of tests
on $(\Phi_\pi\tens\Phi_\pi)d_L y$. Separation proves compatibility
with the cobracket.

For any conilpotent Lie coalgebra $M$ and linear map $g:M\to V$,
the same construction with the iterated cuts of $M$ gives a coalgebra
map with length-one component $g$. Conilpotence makes the sum
finite on each input. Conversely, pairing any such map with a
bracket tree gives the bracket evaluation on $M$ with each covector
pulled back by $g$, by induction on the tree. Separation gives
uniqueness and hence the cofree property.

On $\D_jL_n$ the components of $\Phi_\pi$ of length greater than
$j$ vanish. Its length-$j$ component on the associated graded is
the isomorphism of Theorem~\ref{th:G}, since $\pi$ fixes $V$.
Both filtrations are finite and exhaustive in each weight, so
$\Phi_\pi$ is an isomorphism.

\clearpage
\section{External results and formal verification}\label{sec:checks}
The \repository{} records the precise statements and their dependencies.
The separate determinant theorem, \code{BBDR.Published.source_zagier},
takes the first two premises of Table~\ref{tab:inputs}.
The joint theorem takes all eleven, in addition to the objects and
their algebraic structures. Section~\ref{sec:instantiate} explains how
we interpret these premises over one number field.

\begin{table}[htbp]
\centering\small
\makeatletter
\long\def\@makecaption#1#2{\vskip\abovecaptionskip
  \noindent\textbf{#1.}\enspace#2\par\vskip\belowcaptionskip}
\makeatother
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.103\linewidth}p{.401\linewidth}p{.45\linewidth}@{}}
\toprule
\textbf{Input} & \textbf{Content in Lean} & \textbf{Source or convention}\\
\midrule
\code{hb} & Rank, lattice and zeta formula &
 \cite[Theorem~2.2]{BBDR}, in the coordinates of \cite[(7)--(8)]{Dup}\\
\code{hc} & Finite generation and the factorial diagram &
 \cite[Theorem~4.7]{BBDR} with diagram 4.5(2)\\
\midrule
\code{hg} & Generation by nonconstant lists &
 \cite[Theorem~C.a]{KRS1}\\
\code{hd} & Support of decomposition &
 \cite[Theorem~C.a(4), Proposition~2.26]{KRS1}\\
\code{hs} & Nonzero tensor normalization & Choose $s=1$\\
\code{hcut} & Full cyclic cut on distinct lists &
 \cite[Theorem~C.b]{KRS1}\\
\code{hword} & Realization on every word &
 \cite[Theorem~7.28]{KRS1} and \cite[\S2]{CMRR}\\
\code{hinj} & Injectivity of that realization &
 \cite[Corollary~7.13]{KRS2}\\
\addlinespace[3pt]
\code{hk} & Homogeneous full kernel &
 \cite[Theorem~5.12 and p.~62]{KRS2}\\
$\mathrm{h}\sigma$ & Embeddings act on entries &
 \cite[\S4.4.1]{KRS2}\\
\code{hp} & Real period on the punctured disc &
 \cite[\S7.1 and Lemma~7.4]{KRS2}\\
\bottomrule
\end{tabular}
\caption{The eleven premises of \code{NumberFieldAudit.full_results}.
The rank in \code{hb} is the ambient rank. The rank of the cycle image
is a conclusion of Theorem~\ref{th:Z}.}
\label{tab:inputs}
\end{table}

\subsection{The arithmetic and Hodge comparisons}\label{sec:instantiate}

Only the first two rows of Table~\ref{tab:inputs} enter the
determinant argument. We treat them first, including the normalization of
the covolume. For depth we then compare the formal coalgebra with
the realizations of \cite{KRS1,KRS2}. We use those preprints in the
stated ranges of their theorems.

\begin{proposition}[Interpretation of the eleven premises]\label{prop:instantiate}
For a number field $F$, the conclusions of the results in
Table~\ref{tab:inputs}, with the coordinate conventions of
Section~\ref{sec:reg}, supply Hypotheses~\ref{hyp:reg}
and~\ref{hyp:cor} for one choice of data. In particular the two tests
of Proposition~\ref{prop:tests} follow from these sources.
\end{proposition}

\begin{proof}
\emph{The integral group and the rational group.}
In the formal statement the index $j$ corresponds to $n=j+2$.
Set $A_n=K_{2n-1}(F)$ for $n\ge2$ and use zero groups in the two
unused indices. Take
\[
 \widetilde r_n(u)=(\operatorname{reg}_{\infty}(\sigma_*u))_{\sigma:F\hookrightarrow\C},
 \qquad r_n=\operatorname{pr}_{\Sigma_n}\circ\widetilde r_n
\]
with Beilinson's regulator as in \cite[(2.1)--(2.4)]{BBDR}.
Here $\operatorname{pr}_{\Sigma_n}$ reads ordinary real or imaginary
components as in Section~\ref{sec:reg}. The argument named \code{r}
in \code{full_results} is $\widetilde r_n$, with all embeddings present.
The image of $r_n$ is the lattice in \code{hb}. The target of the
cycle comparison in \code{hc} is $\Q\tens_\Z A_n$, with regulator
$\widetilde r_{n,\Q}$ obtained by rational extension. Selection
commutes with this extension, since both maps agree on $1\tens A_n$.

Theorem~2.2 of \cite{BBDR} gives the rank, discreteness, real
span and volume formula in \code{hb}. One can check the measure independently
using \cite[(8), Theorem~1.4 and Remark~1.8]{Dup}. In those coordinates
Borel's regulator is twice the Beilinson regulator
\cite[Theorem~10.9]{BG}, so its lattice has covolume
$2^{m_n}\vol(\Lambda_n)$. This changes the rational factor by $2^{m_n}$.
There is no additional power of $\pi$. Taking the ambient Euclidean
measure on \emph{both} entries of each conjugate pair would introduce
a factor $2^{r_2/2}$ and would not justify the stated rational factor.
The coordinates in Section~\ref{sec:reg} avoid this ambiguity.

For \code{hc}, equation (4.2) of \cite{BBDR} reads
$\epsilon_n P_n$ in our notation. The recursion on p.~399 uses the
same free abelian group and the same two boundary formulas. The
comparison of joint kernels in Section~\ref{sec:reg} therefore gives
the source $M_n$, including the lower-weight quotients. Theorem~4.7
there supplies the homomorphism and finite generation. Its explicit
reference to diagram 4.5(2) gives
\[
 (\widetilde r_{n,\Q}\Psi_n(\bar z))_\sigma
       =(j+1)!\,\epsilon_n P_n(\sigma z).
\]
Here $P_n(\sigma z)$ means evaluation extended additively to the
cycle. This is \code{Diagram}. Applying $\operatorname{pr}_{\Sigma_n}$
gives exactly \eqref{eq:diagram}, since $j+1=n-1$.
Nothing in this use of Theorem~4.7 asserts that the image has
rank $m_n$. In particular, the full-rank clause of Conjecture~4.5(1)
has not been used.

\emph{Which period is evaluated on a cycle?}
The preceding invocation of \cite[Theorem~4.7]{BBDR} uses the
modified period in its diagram. One must take care if deriving the
same formula from the unmodified complex of \cite{deJeu}.
The unmodified weight-two differential uses a tensor, whereas the
modified one uses an exterior product. The distinction can be seen
at the midpoint on page~\pageref{ex:half}. In the unmodified
series $P_n^\flat$ the coefficients $\beta_a$ of \eqref{eq:period}
are replaced by $(-1)^a/a!$. In particular
\[
 P_3^\flat(1/2)-P_3(1/2)
    =\bigl(\tfrac12-\tfrac13\bigr)\log^2(1/2)\Li_1(1/2)
    =\tfrac16\log^3 2 .
\]
Thus a symbol which is a cycle in our recursion cannot simply be
evaluated term by term using the other series.

For the rational comparison over a number field one first lifts the
modified cohomology class to an unmodified cycle. Here we use the
number-field comparison in \cite[Proposition~5.1 and Remark~5.2]{deJeu}
together with \cite[Remark~3.19 and (3.20)]{BdJ}. The relevant coefficient identity
is $2t/(\ee^{2t}-1)=\ee^{-t}t/\sinh t$. Writing
$t/\sinh t=\sum_{j\ge0}a_{2j}t^{2j}$ gives in the disc
\[
 P_n(z)=P_n^\flat(z)+
   \sum_{1\le 2j<n}a_{2j}\log^{2j}|z|\,P_{n-2j}^\flat(z),
 \qquad P_1^\flat(z)=-\log|1-z|.
\]
On the lifted cycle each extra term factors through the first
differential, iterated on the left factor and evaluated by the
lower flat period and $2j$ logarithms. When the lower weight is one,
the last step needs the tensor differential. This explains the
role of the lift in the comparison of periods. The global comparison
and the integral finite generation used here are those of the
cited theorems.

\emph{The arithmetic words and their full cut.}
Take $C=\GG(F)$ and $D=\GG(\C)$. Use their correlators on nonconstant
lists and zero on constant or shorter lists where no generator is
specified. Theorem~C.a of \cite{KRS1} gives \code{hg}. For \code{hd}
take its decomposition with the first list distinct. A term with
zero denominator is omitted. The support description following (15)
and Proposition~2.26 there show that each remaining term uses the
$n$ edges of a spanning tree. These give pairwise different unordered
edges. Every signed term lies in the indicated span, which proves
the required membership regardless of its sign.

Take $s=1$ for \code{hs} and compose the exterior cobracket
with $u\wedge v\mapsto u\tens v-v\tens u$. Half the exterior
projection is a left inverse over $\Q$, so this preserves the kernel. For \code{hcut}, on a
distinct list of length $n+1$, Theorem~C.b of \cite{KRS1} runs over
the $n+1$ pivots and $1\le h\le n-1$. These are exactly the two
index sets in \code{SourceCut.normalized}. For $n=1$ the inner sum
is empty. Repeated lists are not required in this premise.

\emph{The target of the comparison.}
Use the graded map $r^{\mathrm f}$ of \cite[Theorem~7.28]{KRS1}.
To check \code{hword} one must identify the target with
\code{SourceAffine.Native}. In degree one, Lemma~1 of \cite{CMRR}
and Lemma~7.8 of \cite{KRS1} identify a pair with $\ell(x_1-x_0)$.
Changing the order in this difference contributes $\ell(-1)=0$.
In degrees $n\ge2$ the affine generators impose precisely
(A1), (A2), (A4), (A5), (A6) of \cite{CMRR}.
The logarithm multiplication relation (A3) belongs to degree one.

For the induction on weight, work simultaneously over the fields
in the recursion, including their rational function extensions.
The lower-weight word identifications carry one full cut to the
other term by term. The preceding left inverse shows that their
zero-cut subspaces agree. In particular the logarithm factors
must still be present at this step.

For $a=0,1$ let $v_a$ be the valuation at $t-a$. On a nonconstant
list put $e=\min_{i,j}v_a(x_i-x_j)$. This is the largest integer
for which all differences lie in $(t-a)^e\mathcal O_{v_a}$.
Reducing $(t-a)^{-e}(x_i-x_0)$ gives exactly the specialization
in \cite[\S2.3, (9)]{CMRR}. Constant lists give zero on both sides.
Thus the difference of the two specialization maps has the same
image on the common zero-cut subspace. This proves equality of
the relation spaces in weight $n$, completing the induction.
Projection to each weight recovers the homogeneous part of the
cumulative quotient. The resulting identification preserves every
word, including repeated entries. See \code{weightEquiv_cor} in
\file{SourceAffineQuotient} and \code{toFull_word} in \file{SourceAssembly}.

Corollary~7.13 of \cite{KRS2} asserts that this very formal map is
an isomorphism for a number field. It supplies \code{hinj}.
Projecting the span of the homogeneous generators onto degree $n$
identifies the span of the length-$(n+1)$ words with $\GG_n(F)$. The cogenerator assertion of
\cite[Theorem~5.12 and p.~62]{KRS2} identifies its full kernel with
$K_{2n-1}(F)_\Q=\Q\tens_\Z A_n$, as required by \code{hk}.
Only existence of a linear isomorphism occurs here. The statement
does not require the comparison $\Psi_n$ to equal an edge map.

\emph{The complex evaluation.}
For \code{h}$\sigma$ take the entrywise map of
\cite[\S4.4.1]{KRS2}. An embedding preserves exactly the equalities
between entries. For \code{hp} project $D$ to degree $n$ and apply
the real period of \cite[\S7.1]{KRS2}, using its nonzero constant
$\lambda_n$ at that weight. Lemma~7.4 there evaluates precisely
$-\Cor^{\GG}(1,0^{n-1},z)$, with its minus sign and repeated zeros.
In the required punctured disc, the series for the polylogarithms
in that formula agree termwise with \eqref{eq:period}.
The even logarithmic powers, the factor $4^{1-n}$ and the projection
onto $\ii\R$ in even weight give \eqref{eq:periodK}. The identity
\code{literal_eq} of \file{GoncharovHodgeFormula} verifies this
change of notation. The conversion to $U_n$ in
Section~\ref{sec:twotests} proves the second test, and the kernel
comparison there proves the first.
\end{proof}

\begin{corollary}[Zagier's conjecture, determinant form]\label{cor:zagier}
Let $F$ be a number field, $n\ge2$ an integer and $\eta>0$.
The determinant formula of \cite[Conjecture~1.1]{Dup} holds with
$m_n$ integral cycles supported in $X_\eta$. They are allowable
symbols in the sense of \cite[\S2, (5)--(6)]{ZG}.
\end{corollary}
\begin{proof}
Take $A_j=K_{2j-1}(F)$ with the regulator of
Proposition~\ref{prop:instantiate}. The first part of its proof
identifies \textup{(B)} with Borel's theorem in the form of
\cite[Theorem~2.2]{BBDR} and supplies \textup{(C)} from
\cite[Theorem~4.7]{BBDR}. Theorem~\ref{th:Z} now gives
\eqref{eq:det}. For $\xi_j=\sum_x a_{jx}\langle x\rangle$ the entry
in row $\sigma$ and column $j$ is
\[
       P_n(\sigma\xi_j)=\sum_x a_{jx} P_n(\sigma x).
\]
This is the entry in \cite[Conjecture~1.1]{Dup} after the natural
inclusion into $\Q[F^\times]$. The comparison on page~\pageref{par:allow}
gives $\xi_j\in\mathcal A^{\mathrm{ZG}}_n(F)$. To write the determinant with the
discriminant factor of \cite[(7)]{ZG}, set $D_F=\operatorname{disc}F$
and use $q/\sqrt{|D_F|}=(q/|D_F|)\sqrt{|D_F|}$.
When $m_n=0$, \eqref{eq:borel} gives the assertion with empty
determinant.
\end{proof}

\subsection{An alternative proof of injectivity by induction}\label{sec:weaker}

We return to the depth assertion of Theorem~\ref{th:G}.
For the injectivity used in Proposition~\ref{prop:instantiate} we
invoked \cite[Corollary~7.13]{KRS2}. We now give an alternative
argument by induction on weight. We construct the periods before
deducing injectivity, so the construction must avoid using the
inverse comparison in the current weight.

\begin{proposition}\label{prop:lower}
Let $T_n=K_n^{\mathrm{tr}}$ and let $d_n^{\mathrm f}$ denote the
\emph{full} cut restricted to $T_n$. Suppose in each weight $n\ge2$
there are rational vector spaces $X'_n,W'_n$ and linear maps
\[
 R_n':X'_n\longrightarrow T_n,\qquad b_n:X'_n\longrightarrow W'_n .
\]
Assume the following four conditions.
\begin{enumerate}
\item For $n\ge4$ there is a rational linear map
$p'_n:X'_n\to\R^{\Sigma_n}$ with
$\Ker R'_n\subseteq\Ker p'_n$. For every $x\in X_1$ there is a lift
$u_x$ of $[x]_n$ with
\[
 p'_n(u_x)_\sigma=\lambda_n(2\pi\ii)^{n-1}L_n^\#(\sigma x)
\]
for one nonzero real $\lambda_n$ in that weight.
\item Every element of $\Ker d_n^{\mathrm f}$ has a lift to $X'_n$.
\item If $R'_m$ is injective for $2\le m<n$, then for every $u\in X'_n$,
\[
 b_n(u)=0\quad\Longleftrightarrow\quad d_n^{\mathrm f}(R'_n u)=0 .
\]
\item $\Ker b_n$ is finite dimensional of dimension at most $m_n$.
\end{enumerate}
Then both tests of Proposition~\ref{prop:tests} hold. All $R'_n$
are injective and the conclusions of Theorem~\ref{th:G} follow.
\end{proposition}

\begin{proof}
For a relation $\sum_x a_x[x]_n=0$ with $n\ge4$,
$\sum_xa_xu_x$ lies in $\Ker R'_n$. Apply $p'_n$ and divide by the
nonzero $\gamma_n$ of Section~\ref{sec:twotests} to get
$\sum_x a_x U_n(\sigma x)=0$ for every $\sigma$. This proves (II).
Equivalently, $p'_n$ factors through $\im R'_n$ and one extends
the resulting linear map by zero on a complement. This is the
construction used in Lean. Appendix~\ref{app:low} gives the two
remaining weights independently.

We prove (I) and injectivity together. In weight two the antecedent
in condition 3 is empty, so the equivalence of the two vanishing
conditions is available. For any $y\in\Ker d_2^{\mathrm f}$ choose
a lift $u$ by condition 2. Condition 3 yields $b_2(u)=0$. The
opposite direction in condition 3 shows that the restriction
\[
 f_2:\Ker b_2\longrightarrow\Ker d_2^{\mathrm f}
\]
is well defined. It is onto by the lift just constructed. The target
therefore has dimension at most $m_2$. Apply Lemma~\ref{lem:recover}
with $N=2$, using the period map of Appendix~\ref{app:low}, to obtain
equality. By condition 4 the surjection $f_2$ is between spaces of
equal finite dimension. It is injective. If $R'_2u=0$ then
$b_2(u)=0$ by condition 3, and $f_2(u)=0$ forces $u=0$.

Fix $n>2$ and assume that the bound and injectivity hold for every
weight from two through $n-1$. By condition 3 the restriction
$f_n:\Ker b_n\to\Ker d_n^{\mathrm f}$ is well defined. For each
$y$ in the target, condition 2 gives a lift and condition 3 puts
that lift in the source. Consequently
\[
 \dim\Ker d_n^{\mathrm f}\le\dim\Ker b_n\le m_n .
\]
We now have all bounds through $n$, including the one just proved.
Take $N=n$ and $\eta=1$ in Lemma~\ref{lem:recover}. Its period inputs
were supplied before starting the induction. It gives
$\dim\Ker d_n^{\mathrm f}=m_n$ by scalar extension. Thus $f_n$ is
injective. Any $u$ with $R'_nu=0$ has $b_n(u)=0$ by condition 3 and
then $f_n(u)=0$, proving $u=0$. This closes the induction, including
the case $m_n=0$. Proposition~\ref{prop:tests} now applies.
\end{proof}

\paragraph{Checking the four conditions from the literature.}
Write $r_n^{\mathrm f}:\GG_n(F)\to\Lcal_n(F)$ for the map of
\cite[Theorem~7.28]{KRS1}. In degree $n\ge2$ identify
$\Lcal_n(F)$ with $\LL_n(F)$ as vector spaces. Choose
\[
 X'_n=(r_n^{\mathrm f})^{-1}(T_n),\qquad
 R'_n=r_n^{\mathrm f}|_{X'_n},\qquad
 b_n=\delta_{\GG}|_{X'_n},\qquad W'_n=\bigwedge^2\GG(F).
\]
The inverse image here is a subspace and requires no inverse map.

\emph{Period descent.}
For $\sigma:F\hookrightarrow\C$, entrywise application of $\sigma$
induces a map $\sigma^{\mathrm f}:\Lcal_n(F)\to\Lcal_n(\C)$.
To see this, work by induction over all coefficient fields and
their rational function extensions. Logarithms are functorial.
The affine relations are preserved by applying a field embedding.
The lower-weight maps send a family with zero full cut to another
such family. At each of zero and one an injective coefficient map
preserves the order of every nonzero difference and takes its leading
coefficient to the new leading coefficient. It therefore commutes
with both normalized specializations. This proves that the relation
space maps into the corresponding relation space, closing the induction.

By \cite[Proposition~48 and Remark~49]{CMRR}, Hodge realization
followed by the real period gives a rational linear functional on
$\Lcal_n(\C)$. Denote it by $H_n^{\mathrm{per}}$, choosing the
weightwise scale of \cite[\S7.1]{KRS2}. The proof of
\cite[Theorem~7.29(2)]{KRS1} factors Hodge realization through
the formal map of Theorem~7.28. More explicitly, on each arithmetic
word the two composites
\[
 p_n e_\sigma
   \quad\text{and}\quad
 H_n^{\mathrm{per}}\,\sigma^{\mathrm f} r_n^{\mathrm f}
\]
give the real period of the Hodge correlator on the embedded entries.
Equality on generators proves equality everywhere. A change of Hodge
period convention multiplies one side by a common nonzero scalar
per weight, which can be included in $\lambda_n$.
The indices in \cite[(38)]{CMRR} may repeat even though the set
of distinct labels forms a configuration. For the classical word
we use the labels $1,0,\sigma x$, repeating zero as required.

Take $p'_n$ to be the tuple of these composites restricted to $X'_n$.
The factorization gives $\Ker R'_n\subseteq\Ker p'_n$ immediately.
The arithmetic lift $-\Cor^{\GG}(1,0^{n-1},x)$ maps to $[x]_n$,
so lies in $X'_n$. Its evaluation is
\cite[Lemma~7.4]{KRS2}, giving condition 1. This step uses no
injectivity over either $F$ or $\C$.

\emph{Lifts, lower factors and rank.}
Every formal class is a finite combination of words. Lift it using
the same combination of arithmetic words, omitting constant lists
which vanish. This proves condition 2. For condition 3 first note
$\Ker r_m^{\mathrm f}\subseteq X'_m$, since zero belongs to $T_m$.
Hence injectivity on $X'_m$ gives injectivity in the entire degree
$m$. In degree one $r_1^{\mathrm f}$ is an isomorphism by
\cite[Lemma~7.8]{KRS1} and \cite[Lemma~1]{CMRR}. All factors of a
weight-$n$ cut have weights strictly between zero and $n$. The direct
sum of the lower maps is therefore injective under the induction
hypothesis. Over $\Q$ its exterior square is injective, as one sees
by applying the exterior square to a linear left inverse. Since
$r^{\mathrm f}$ is a Lie coalgebra map,
\[
 d_n^{\mathrm f}R'_nu=(\textstyle\bigwedge^2 r^{\mathrm f})b_nu .
\]
This proves condition 3, including weight two where both factors
have weight one. Finally $\Ker b_n$ is a subspace of the arithmetic
full kernel. Its dimension is bounded by $m_n$ by
\cite[Theorem~5.12]{KRS2} and Borel's rank formula. This proves
condition 4. Only the primitive dimension calculation is needed
here. The special-value part of \cite[Corollary~C]{KRS2} plays no role.

The induction dispenses with \cite[Corollary~7.13]{KRS2}.
It still uses the arithmetic primitive bound and the Hodge
evaluation. In particular this argument does not recover the
arithmetic comparison from the depth criterion alone.

\subsection{Scope of the formalization}\label{sec:record}

The formal proofs are implications. Lean verifies the deductions
from the premises of Table~\ref{tab:inputs}. The identification of
those premises with results about Quillen $K$-theory, arithmetic
correlators and Hodge realizations in Section~\ref{sec:instantiate}
is a mathematical argument outside Lean. The two preprints
\cite{KRS1,KRS2} enter only in the depth argument.

\paragraph{Main statements.}
The \repository{} fixes the \sourcefile{Lean/lean-toolchain}{Lean~4.24.0 toolchain}
\cite{MU} and the \sourcefile{Lean/lake-manifest.json}{Mathlib revision}
\cite{Mathlib}. Its index $i$ denotes weight $i+2$ in the arithmetic
hypotheses. The determinant statement is \code{source_zagier} in
\file{SourceZagier}. It takes only \code{hb} and \code{hc}. The
comparison map is unique before the radius is chosen.
For depth, \code{NumberFieldAudit.goncharov} in \file{SourceTargets}
uses the rank and realization data. Applying \code{full_classical}
and \code{assemble_graded} restores the unprojected domain in weight
one and assembles the homogeneous isomorphisms by direct sum.
The joint statement is \code{full_results} in \file{SourceFullResults}.

\paragraph{Verification.}
A build with cached dependencies and a kernel replay against
imported Mathlib checked 14,015 distinct safe declarations in 948
project modules. The replay excludes 30 unsafe or partial entries
and checks that the safe declarations do not depend on them.
The only transitive axioms found were \code{propext},
\code{Classical.choice} and \code{Quot.sound}. These counts refer
to the pinned project.

The file \suppfile{CycleComparison} proves Proposition~\ref{prop:denominators}. The reductions in Propositions~\ref{prop:tests} and~\ref{prop:lower} are formalized in
\suppfile{DepthFromTwoTests}. A conditional scalar descent argument
appears in \suppfile{HodgeDescent}. The two
additional files \code{LocalReplacement.lean} and
\code{RegulatorLift.lean} prove the uniform replacement and rational
lift of Section~\ref{sec:rank} under the same two hypotheses as
\code{source_zagier}.

The comparison with \cite{ZG}, the finite-place refinement in
Corollary~\ref{cor:finite}, the further restrictions on supports
on page~\pageref{par:omit}, the passage from the shuffle quotient
to the abstract cooperad, the filtered splitting and
Appendix~\ref{app:levin} are arguments in the text.

\paragraph{Reproduction.}
In the \code{localized-polylogarithms} directory of revision
\href{\project/tree/\revision}{\texttt{c6eee040c55b}}, run
\code{bash verify.sh --full}. This builds the project,
compares the \sourcefile{Lean/statements.txt}{signatures} and
dependency traces, replays the declarations and checks the three
original supplements. The option \code{--records} checks the saved
records alone. See the \sourcefile{LEAN.md}{build instructions}
and \sourcefile{REVIEW.md}{review guide}. The two additional files lie
outside the pinned revision and were checked separately with Lean~4.24.0.

\clearpage
\appendix
\section{Periods in weights two and three}\label{app:low}

Fix an embedding $\sigma:F\hookrightarrow\C$. Write $D=P_2$ and
$T=P_3$ in the normalization of \eqref{eq:period}. Thus $D$ is the
Bloch--Wigner dilogarithm and $T$ is the real single-valued
trilogarithm. We give the low-weight period construction used in the
main argument. The presence of an embedding already implies that $F$
is infinite and of characteristic zero.

\begin{proposition}\label{prop:low-periods}
There are $\Q$-linear maps
\[
 d_\sigma:\Lcal_2(F)\longrightarrow\R,\qquad
 t_\sigma:\Lcal_3(F)\longrightarrow\R
\]
such that for all $x\in F$,
\[
 d_\sigma([x]_2)=D(\sigma x),\qquad
 t_\sigma([x]_3)=T(\sigma x).
\]
They are obtained by evaluation on arbitrary triples and quadruples
and respect all the specialization relations of Section~\ref{sec:formal}.
\end{proposition}

The proof below uses the full cut twice. In weight two the cut
controls the entire differential. In weight three one term of the
differential requires cutting the weight-two factor a second time.
Since the truncated cut vanishes in both weights, discarding
weight one at the outset would lose this information.

In both weights we start with a scalar on affine words. To descend
it through $R_n(F)$, take a finite sum of words over $F(t)$ with
zero full cut in the lower quotients. Our task is to construct a
continuous function of a real parameter with the specializations
of that sum as its two endpoint values. Its derivative must vanish
away from a finite set. The difficulty in weight three is that the
cut need only vanish modulo the weight-two relations. We therefore
need an evaluation of the weight-two factor that already respects
those relations at every parameter.

\subsection{The two real differentials}

Put $L(z)=\log|z|$ for $z\ne0$. For $0<|z|\le1$ and $z\ne1$, the
formulas on the closed disc are
\begin{align}
 D(z)&=\Im\Li_2(z)+L(z)\Im\log(1-z),\label{eq:low-D}\\
 T(z)&=\Re\Li_3(z)-L(z)\Re\Li_2(z)
              -\tfrac13 L(z)^2 L(1-z).\label{eq:low-T}
\end{align}
Here $\log(1-z)$ uses the principal branch. Use $D(0)=T(0)=D(1)=0$
and $T(1)=\zeta(3)$. Extend to the exterior by
\begin{equation}\label{eq:low-inv}
 D(z^{-1})=-D(z),\qquad T(z^{-1})=T(z).
\end{equation}
These prescriptions agree on the circle, where inversion is
conjugation and the terms containing $L(z)$ vanish. The series for
$\Li_2$ and $\Li_3$ converge uniformly on the closed disc by comparison
with $\sum_{j\ge1}j^{-2}$. At zero,
$\Li_j(z)$ and $\log(1-z)$ are $O(|z|)$, which absorbs either
power of $L(z)$. At one, $L(z)=O(|1-z|)$ and the argument of $1-z$
is bounded. In particular $L(z)^2L(1-z)$ tends to zero. Both
functions are continuous and tend to zero at infinity by inversion.

For $z\notin\{0,1\}$ and a tangent vector $h\in\C$ put
\[
 A=L(z),\qquad B=L(1-z),\qquad u=h/z,\qquad v=-h/(1-z).
\]
Their real differentials are
\begin{align}
 dD_z(h)&=A\Im v-B\Im u,\label{eq:low-dD}\\
 dT_z(h)&=-D(z)\Im u+\tfrac13 A(B\Re u-A\Re v).
 \label{eq:low-dT}
\end{align}
Indeed, in the open disc termwise differentiation gives
$d\Li_2=-\log(1-z)u$ and $d\Li_3=\Li_2(z)u$, while
$dA=\Re u$ and $dB=\Re v$. The latter formulas follow by using a
local logarithm of $w/z$ near $w=z$ and similarly at $1-z$.
In \eqref{eq:low-D} the two terms involving
$\Im\log(1-z)\Re u$ cancel. In \eqref{eq:low-T} the first two
terms contribute
\[
 -\Im\Li_2(z)\Im u+A\bigl(B\Re u-\Im\log(1-z)\Im u\bigr).
\]
The derivative of the final term contributes
$-(2AB\Re u+A^2\Re v)/3$, giving \eqref{eq:low-dT}.

At a boundary point other than one, each holomorphic derivative
above has a continuous limit from the interior. Integrating along
a chord from that point to another point of the closed disc gives
the same first-order expansion relative to the closed disc. Indeed
the open chord lies in the interior, and continuity gives the values
at both ends. The remainder divided by the chord length is bounded by
the supremum of the variation of the derivative from its limiting
value along the chord, which tends to zero as the endpoints coalesce.
Under inversion the four quantities $(A,B,u,v)$ become
$(-A,B-A,-u,v-u)$ since $1-z^{-1}=-(1-z)/z$.
Substitution transforms the right sides of
\eqref{eq:low-dD} and \eqref{eq:low-dT} by the respective signs in
\eqref{eq:low-inv}. Thus the exterior expansions agree with the
interior ones, giving the real derivatives on the circle as well.

\begin{lemma}\label{lem:low-three}
With a fraction of zero denominator assigned the value zero,
\[
 D(1-z)=-D(z),\qquad
 T(z)+T(1-z)+T\bigl(-z/(1-z)\bigr)=T(1)
 \quad(z\in\C).
\]
\end{lemma}
\begin{proof}
Reflection interchanges $A,B$ and $u,v$. Thus $D(z)+D(1-z)$
has zero derivative off $\{0,1\}$ and vanishes at $1/2$ since
$\Li_2(1/2)$ and $\log(1/2)$ are real.
For $w=-z/(1-z)$ we have $1-w=(1-z)^{-1}$, hence $D(w)=-D(z)$.
The data for $w$ are $(A-B,-B,u-v,-v)$. In the three derivatives
of $T$ the terms involving $D$ sum to
\[
 D(z)\bigl(-\Im u+\Im v+\Im(u-v)\bigr)=0 .
\]
Writing $J=B\Re u-A\Re v$, the other three terms sum to
$(AJ-BJ-(A-B)J)/3=0$. Both identities follow by connectedness
of $\C\setminus\{0,1\}$ and continuity. For the second identity the
constant is found at zero. At one use $T(w)=T(1/w)$ with $1/w$
tending to zero.
\end{proof}

\subsection{Specialization and the weight-two map}

For $K=F(t)$, write $\rho_s x$ for the residue at $s\in F$ if $x$
is regular there and for zero at a pole. We keep the convention
$1/0=0$ in algebraic expressions with a zero denominator.
On the affine presentation write $[x]_n^{\rm aff}$ for
$-\Cor(1,0^{n-1},x)$. For $n\ge2$ one has
\begin{equation}\label{eq:low-sp}
 \operatorname{Sp}_s[x]_n^{\rm aff}=[\rho_s x]_n^{\rm aff}.
\end{equation}
If $x$ is regular, the entries zero and one already have distinct
residues. If $x$ has a pole, scale the whole list by $1/x$. Its
reduction then has just one nonzero entry and vanishes by sparsity.
This also explains why assigning zero at a pole is appropriate for
a classical symbol. We verify below that this specialization
descends to the weight-two quotient.

Define a functional on triangles by
\begin{equation}\label{eq:low-triangle}
 d_\sigma^{\rm aff}\Cor(a,b,c)=-D(\sigma u_{abc}),
 \qquad u_{abc}=\frac{c-b}{a-b}.
\end{equation}
For distinct entries this is the Bloch--Wigner evaluation of the
map $M_2$ in \cite[proof of Proposition~45]{CMRR}, since
$1-u_{abc}=(c-a)/(b-a)$ and $D(1-u)=-D(u)$.
Translation and common nonzero scaling preserve the ratio.
For distinct entries a cyclic rotation sends $u$ to $1-1/u$,
which preserves $D$ by inversion and reflection. For a repeated
entry every cyclic ratio is zero or one and the value vanishes.
This proves the affine relations. Also, a triangle with $a\ne b$
can be translated and scaled to $(1,0,u_{abc})$, and for $a=b$
it vanishes by translation and sparsity. Thus the affine symbols
$[x]_2^{\rm aff}$ already span weight two.

For $x\in K$ let $X$ be its complex rational function obtained by
applying $\sigma$ to the coefficients. Use a reduced fraction and
set $X(z)=0$ at a pole. For $s\in F$ we then have
$X(\sigma s)=\sigma(\rho_s x)$. Although $X$ may be discontinuous
at a pole, both $D(X(z))$ and $T(X(z))$ are continuous everywhere
by the limits at infinity. At each $z\in\C$ choose rational linear
forms on $G_K=\Q\tens_{\Z} K^\times$ with
\begin{equation}\label{eq:low-logs}
 L_z(\ell(x))=\log|X(z)|,\qquad M_z(\ell(x))=X'(z)/X(z)
\end{equation}
whenever $X$ is regular and nonzero at $z$. Such $x$ form a
multiplicative subgroup and both expressions are additive on it,
the second by the product rule. Tensoring the inclusion with $\Q$
preserves injectivity. Hence the forms extend from the rationalized
subgroup by linear algebra. We impose no regularity on the choices
as $z$ varies.

Represent $a\wedge b$ as $a\tens b-b\tens a$. In the full cut of
$\Cor(1,0,x)$, the first two pivots contain the zero logarithm
class of $-1$ or $1$. The last pivot gives
$\ell(1-x)\wedge\ell(-x)$, and $\ell(-x)=\ell(x)$ since $-1$ is
torsion. Negating gives
\[
 \delta[x]_2^{\rm aff}=\ell(x)\wedge\ell(1-x).
\]
For $h\in\C$ define a functional on this cut space by
\[
 A_{z,h}(a\wedge b)
     =L_z(a)\Im(hM_z(b))-L_z(b)\Im(hM_z(a)).
\]
For $x\ne0,1$, outside the zeros and poles of $X$ and $1-X$,
\eqref{eq:low-dD} gives
\[
 d(D\circ X)_z(h)=A_{z,h}(\delta[x]_2^{\rm aff}).
\]
For $x=0,1$ the two sides vanish identically. If an affine family
$y=\sum_i c_i[x_i]_2^{\rm aff}$ is admissible for specialization,
its full cut is zero since $R_1=0$. The sum $\sum_i c_iD(X_i(z))$
therefore has zero derivative off one finite set. Its complement
in $\C$ is connected, so continuity makes the sum constant everywhere.
At $z=0,1$, formula \eqref{eq:low-sp} identifies its two values with
$d_\sigma^{\rm aff}(\operatorname{Sp}_s y)$ for $s=0,1$ respectively.
This proves descent and the assertion about $d_\sigma$ in
Proposition~\ref{prop:low-periods}.

\subsection{The four-point expression and its degenerations}

Let $P(x)=T(\sigma x)$. For $a,b,c,d\in F$ define
\[
 \chi=\chi(a,b,c,d)=\frac{(d-a)(c-b)}{(b-a)(c-d)}.
\]
For any scalar function $P$ with $P(0)=0$ and $P(x^{-1})=P(x)$ put
\begin{equation}\label{eq:low-H}
 H_P(a,b,c,d)=\sum_{\rm cyc}P(u_{abc})-P(\chi)-P(1)
\end{equation}
on tuples whose entries are not all equal. Put $H_P(a,a,a,a)=0$.
For pairwise distinct entries the expression is the scalar form of
the map $M$ in \cite[p.~84, before Theorem~7.26]{KRS1}, using
$P(x^{-1})=P(x)$. We check the degenerations explicitly.
The sum has four terms, one per cyclic rotation. A rotation
inverts $\chi$, also with our convention for division by zero.
The ratios are unchanged by a common affine transformation of
nonzero slope. On $(0,0,0,d)$ with $d\ne0$ the only nonzero ratio
in the sum is one and $\chi=0$. This forces the subtraction of
$P(1)$ and verifies sparsity. Consequently
$\Cor(a,b,c,d)\mapsto H_P(a,b,c,d)$ defines an affine functional,
denoted by $t_\sigma^{\rm aff}$ for $P=T\circ\sigma$.
On $(1,0,0,x)$ the first two triple ratios and $\chi$ are zero.
The other two are the reciprocals of $-x/(1-x)$ and $1-x$,
respectively. Inversion and Lemma~\ref{lem:low-three} give
\[
 H_P(1,0,0,x)
 =P\bigl(-x/(1-x)\bigr)+P(1-x)-P(1)=-P(x).
\]
In particular the desired classical value holds even at $x=1$.

\begin{lemma}\label{lem:low-res}
For $a,b,c,d\in K$ and $s\in F$ one has
\[
 t_\sigma^{\rm aff}\bigl(\operatorname{Sp}_s\Cor(a,b,c,d)\bigr)
       =H_{P\circ\rho_s}(a,b,c,d),\qquad P=T\circ\sigma .
\]
\end{lemma}
\begin{proof}
For a constant tuple both sides vanish. Otherwise translate one
entry to zero and divide the entries by a nonzero difference of
minimal valuation at $s$. They are now regular and have at least
two distinct residues. The right side is unchanged by this
normalization. Indeed $\rho_s(x^{-1})=(\rho_s x)^{-1}$, including
when $x$ has a zero or a pole. Thus the right side also permits
cyclic rotations. Write a bar for reduction of a regular element.

If $p,q$ are regular with at least one nonzero residue, then
\[
 P(\rho_s(p/q))=P(\bar p/\bar q).
\]
For $\bar q\ne0$ this is the ordinary quotient rule, and otherwise
it follows by inversion. If $\bar a\ne\bar b$ and $\bar c\ne\bar d$,
this rule handles all four triple ratios and $\chi$. It also applies
after a rotation if $\bar b\ne\bar c$ and $\bar d\ne\bar a$.
This includes the case of two distinct pairs of equal residues.

In the remaining case, each pair of opposite edges has an edge
whose ends agree after reduction. The two chosen edges are
adjacent. Rotate so that $\bar a=\bar b=\bar c\ne\bar d$.
The ratios $u_{bcd},u_{cda},u_{dab}$ reduce by the preceding
rule. For the other two terms use
\[
 \chi=u_{abc}\frac{d-a}{d-c}.
\]
The last factor is a unit of residue one. Multiplication by it
preserves $\rho_s$ for regular elements and for poles. The equality
also holds when $a=b$ identically, with both sides zero.
Consequently $P(\rho_s u_{abc})-P(\rho_s\chi)=0$ even if neither
fraction admits termwise reduction. On the reduced tuple both
fractions have value zero, giving the same cancellation.
\end{proof}

\subsection{Computing the cut of a quadruple}

Our aim is to express the cut of an arbitrary quadruple as a
combination of cuts of classical symbols. Equality of the cuts
suffices for the differential calculation. The constant term
$-P(1)$ in \eqref{eq:low-H} is fixed by sparsity and disappears
on differentiation. We first work in the weight-two quotient over
$K$ and write $f(x)=[x]_2$.
For distinct $x,y$ outside $\{0,1\}$ set
$r=y/x$ and $s=(1-x)/(1-y)$. Then
\begin{equation}\label{eq:low-five}
 f(x)-f(y)+f(r)-f(rs)+f(s)=0.
\end{equation}
To derive the identity, take the same combination of affine symbols
and write $a,b,c,d,e$ for the logarithm classes of
$x,y,1-x,1-y,x-y$. Since $\ell(-1)=0$, the cut is
\begin{align*}
 &a\wedge c-b\wedge d+(b-a)\wedge(e-a)\\
 &\qquad -(b-a+c-d)\wedge(e-a-d)+(c-d)\wedge(e-d).
\end{align*}
In fact $1-r=(x-y)/x$, $1-s=(x-y)/(1-y)$ and
$1-rs=(x-y)/(x(1-y))$. The terms containing $e$ cancel. The
remaining sum is
$a\wedge c-b\wedge d+(b-a)\wedge d+(c-d)\wedge a=0$.
Make this calculation over $K(v)$ with $y$ replaced by
$x+v(y-x)$. At $v=0$ the first two terms cancel and the other
arguments are one. The triangle defining $[1]_2^{\rm aff}$ vanishes
by translation and sparsity. At $v=1$ we obtain the five terms in
\eqref{eq:low-five} by \eqref{eq:low-sp}. Thus their sum is zero in
the quotient.

To see the signs of the symmetries, put $g(x)=f(x)+f(1/x)$ on
$K^\times$. Adding \eqref{eq:low-five} for $(x,y)$ and
$(1/x,1/y)$ gives $g(x)-g(y)+g(y/x)=0$, since the latter pair
interchanges $s$ and $rs$. Interchanging $x,y$ and adding gives
$2g(y/x)=0$. Every $z\ne0,1$ occurs as $y/x$ by taking $x$ outside
$\{0,1,1/z\}$ and $y=xz$. Hence $f(1/z)=-f(z)$.
Subtracting the equation for $(1-y,1-x)$ from the original one
shows that $f(x)+f(1-x)$ is constant on $K\setminus\{0,1\}$.
At $-1$ this constant is $f(2)$ since $f(-1)=0$, and at $1/2$
it is $2f(1/2)=-2f(2)$. It is therefore zero. Both symmetries
extend to $0,1$ by sparsity and our convention for division.

For a quadruple $(a,b,c,d)$ write its four faces in the order
\[
 Y_0=\Cor(b,c,d),\quad Y_1=\Cor(a,c,d),\quad
 Y_2=\Cor(a,b,d),\quad Y_3=\Cor(a,b,c).
\]
We claim that
\begin{equation}\label{eq:low-faces}
                   Y_0-Y_1+Y_2-Y_3=[\chi]_2 .
\end{equation}
Indeed $\Cor(a,b,c)=-f(u_{abc})$ and for $a\ne b$ reflection
rewrites this as $f((c-a)/(b-a))$. For distinct entries put
$p=(c-a)/(b-a)$, $q=(d-a)/(b-a)$ and
$w=(q/p)(1-p)/(1-q)$. The left side is
\[
 f\bigl((1-q)/(1-p)\bigr)-f(q/p)+f(q)-f(p)=-f(w)
\]
by inversion and \eqref{eq:low-five}. The equality
$\chi=q(p-1)/(p-q)=(1-w^{-1})^{-1}$ and the two symmetries give
$f(\chi)=-f(w)$. If two adjacent entries agree, rotate them into
the first two positions. The alternating sum changes sign under
rotation by cyclicity of triangles and $f(\chi)$ changes sign by
inversion. In those positions $Y_0=Y_1$, $Y_2=Y_3=0$ and $\chi=0$.
If only opposite vertices coincide, rotate to $a=c$. Then
$\chi=1$, $Y_1=Y_3=0$ and $Y_0=-Y_2$ by the triangle formulas.
This also covers $a=c$ and $b=d$ together.

\begin{lemma}\label{lem:low-flat}
In the full cut target over $K$, for arbitrary $a,b,c,d$,
\begin{equation}\label{eq:low-flat}
 \delta\Cor(a,b,c,d)
       =\sum_{\rm cyc}\delta[u_{abc}]_3-\delta[\chi]_3 .
\end{equation}
\end{lemma}
\begin{proof}
Let $e_0,e_1,e_2,e_3$ be the logarithm classes of $b-a,c-b,d-c,a-d$,
respectively, and put $E=e_3+e_1-e_0-e_2$. Recall $\ell(0)=0$.
The two cuts at the first vertex in \eqref{eq:cut} give
$e_0\wedge Y_1-e_3\wedge Y_3$. At the next three vertices they give
$e_1\wedge Y_2-e_0\wedge Y_0$,
$e_2\wedge Y_3-e_1\wedge Y_1$ and
$e_3\wedge Y_0-e_2\wedge Y_2$. Thus the left side is
\begin{align*}
 &(e_3-e_0)\wedge Y_0+(e_0-e_1)\wedge Y_1\\
 &\qquad +(e_1-e_2)\wedge Y_2+(e_2-e_3)\wedge Y_3 .
\end{align*}
Substituting $(1,0,0,x)$ gives $Y_0=Y_3=0$,
$Y_1=Y_2=-[x]_2$, $e_0=e_1=0$, $e_2=\ell(x)$.
The minus sign of the classical symbol thus gives
$\delta[x]_3=-\ell(x)\wedge[x]_2$.
For the successive triple ratios this yields
\begin{align*}
 \sum_{\rm cyc}\delta[u_{abc}]_3
 &= (e_1-e_0)\wedge Y_3+(e_2-e_1)\wedge Y_0\\
 &\quad +(e_3-e_2)\wedge Y_1+(e_0-e_3)\wedge Y_2 .
\end{align*}
For instance the first term uses $[u_{abc}]_2=-Y_3$. If $a=b$
or $b=c$, both $[u_{abc}]_3$ and $Y_3$ vanish, so no logarithm
of a quotient involving zero is expanded. Similarly
$-\delta[\chi]_3=E\wedge(Y_0-Y_1+Y_2-Y_3)$ by
\eqref{eq:low-faces}. When $\chi=0$ both sides of this last
identity vanish. Adding the expressions, the coefficient of $Y_0$
is $e_2-e_1+E=e_3-e_0$, that of $Y_1$ is
$e_3-e_2-E=e_0-e_1$, that of $Y_2$ is $e_0-e_3+E=e_1-e_2$,
and that of $Y_3$ is $e_1-e_0-E=e_2-e_3$, as required.
\end{proof}

\subsection{Continuous evaluation of the weight-two factor}

We explain why every real parameter $s$ gives a linear functional
$D_s$ on $\Lcal_2(K)$ with $D_s([x]_2)=D(X(s))$. Direct evaluation
of field elements at $s$ may have poles, and $s$ need not belong
to the embedded ground field.

First, specialization does descend in weight two over any infinite
field of characteristic zero. Here are details of the case needed
for this construction. For the valuation at $t=b\in F$, sending
a nonzero rational function to its leading coefficient in powers
of $t-b$ is multiplicative. On logarithms write this linear map as
$\lambda_b$. Applying $\bigwedge^2\lambda_b$ to
$\ell(x)\wedge\ell(1-x)$ gives the cut of
$[\rho_b x]_2^{\rm aff}$. For a unit with residue different from
one this is reduction of both entries. At a zero of $x$ or $1-x$
the other entry has leading coefficient one. At a pole the two
leading coefficients are negatives of each other and have equal
logarithm classes. The constant cases $0,1$ have zero cut.
By spanning, specialization therefore preserves the zero-cut
condition on every affine weight-two family.

Consider now a generator of $R_2(F(t))$ given by the difference at
$v=0,1$ of a zero-cut family $y$ over $F(t,v)$. Put
$y_j=\operatorname{Sp}_{v=j}y$ for $j=0,1$. Both $y_j$ have zero
cut by the preceding calculation. Choose $a\in F$ so that evaluation
at $t=a$ commutes with the two marked specializations on $y$.
For existence, write $y$ as a finite sum of affine symbols and each
argument as a coprime polynomial fraction in $F[t,v]$. For each
$j=0,1$ the numerator and denominator cannot both vanish identically
at $v=j$, since otherwise they share $v-j$. For each fraction and
each $j$ exclude the finitely many zeros in $t$ of the nonzero
restrictions. At any remaining $a$, each pair has a nonzero entry
at $(a,j)$. Reduction in either order gives the same finite value
or the same pole, covered by \eqref{eq:low-sp}. Thus
$\operatorname{Sp}_{t=a}(y_0-y_1)$ is in $R_2(F)$, by first
specializing $y$ at $t=a$ and then taking its endpoint difference.
For each $j$, the difference
$\operatorname{Sp}_{t=b}y_j-\operatorname{Sp}_{t=a}y_j$
also lies in $R_2(F)$. If $b=a$ this is zero. Otherwise use
$t=b+(a-b)v$, an invertible change of parameter preserving the
zero cut and giving the specified endpoints. Taking the difference
of these two relations and adding the one at $a$ proves the assertion
at any $b$.

If $\sum_i c_i[x_i]_2=0$ over $K$, specialize at each rational
$b$, regarded as an element of $F$, and apply $d_\sigma$.
Since $\sigma b=b$, we obtain $\sum_i c_iD(X_i(b))=0$.
The sum is continuous on the entire real line and $\Q$ is dense,
so it vanishes everywhere. This proves that the assignment
$[x]_2\mapsto(s\mapsto D(X(s)))$ is well defined on the span of
these symbols, which is all of $\Lcal_2(K)$. Evaluate it at $s$
to obtain $D_s$. In particular the choice works simultaneously
for all the weight-two relations in the next calculation.

\subsection{Integrating the full cut}

For $s\in\R$ restrict the choices in \eqref{eq:low-logs} to $z=s$.
Write $R_s=\Re M_s$ and $I_s=\Im M_s$. Define
\[
 J_s(Y)=(L_s\tens R_s)(\delta Y),\qquad Y\in\Lcal_2(K),
\]
where the scalar factors are multiplied after evaluation. This
descends since the defining relations of weight two have zero cut,
as shown by the leading-coefficient calculation above. Define
$B_s$ on the mixed part of the full cut by
\begin{equation}\label{eq:low-action}
 B_s(g\wedge Y)=I_s(g)D_s(Y)+\tfrac13 L_s(g)J_s(Y)
 \qquad(g\in G_K,\ Y\in\Lcal_2(K)).
\end{equation}
Projection to $G_K\tens\Lcal_2(K)$ sends $g\wedge Y$ to $g\tens Y$,
so this bilinear rule defines a linear functional with no factor of
two. For $x\in K$, abbreviate $\ell(x)$ by $p$ and $\ell(1-x)$ by $q$.
Then $J_s([x]_2)=L_s(p)R_s(q)-L_s(q)R_s(p)$. Hence
\begin{align*}
 B_s(\delta[x]_3)
  &=-I_s(p)D(X(s))\\
  &\quad+\tfrac13 L_s(p)\bigl(L_s(q)R_s(p)-L_s(p)R_s(q)\bigr).
\end{align*}
At a regular parameter with $X(s)\ne0,1$, the two logarithmic
derivatives are $X'(s)/X(s)$ and $-X'(s)/(1-X(s))$. Equation
\eqref{eq:low-dT} identifies the displayed expression with
$\frac{d}{ds}T(X(s))$. If $x=0$ or $1$ identically, both sides
vanish as well.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:low-periods}]
For a quadruple $Q=(a,b,c,d)$ over $K$ whose entries are not all
equal, form the continuous real function
\[
 f_Q(s)=\sum_{\rm cyc}T(U_{abc}(s))-T(\Xi(s))-T(1),
\]
where $U_{abc}$ and $\Xi$ are the complex rational functions of the
ratios $u_{abc}$ and $\chi$, respectively. For a constant tuple
set $f_Q=0$. The ratios are formed in $K$ before evaluation.
Lemma~\ref{lem:low-res} identifies $f_Q(0)$ and $f_Q(1)$ with the
affine period of the two specializations, including at a collision.
By the derivative just proved and \eqref{eq:low-flat},
\[
                       f'_Q(s)=B_s(\delta\Cor(Q))
\]
outside a finite set. For a constant tuple this follows directly
from sparsity. For any other tuple, discard the finite union of
exceptional sets for the five rational arguments, treating constant
zero and one separately as above.

Choose an affine representative $y=\sum_i c_i\Cor(Q_i)$ of a
family admissible in weight three and put $f=\sum_i c_i f_{Q_i}$.
Admissibility means its cut vanishes modulo the weight-two relations.
Projecting each cut factor to the formal quotient therefore gives
$\sum_i c_i\delta\Cor(Q_i)=0$. It follows that $f'(s)=0$ away from
a finite set. List the exceptional points of $(0,1)$ in increasing
order and adjoin $0$ and $1$. On each closed interval between
successive points, $f$ is continuous and has derivative zero in
the interior. The mean value theorem equates its two endpoint values.
Chaining the equalities gives $f(0)=f(1)$, hence
\[
 t_\sigma^{\rm aff}(\operatorname{Sp}_0 y)
      =t_\sigma^{\rm aff}(\operatorname{Sp}_1 y).
\]
Only the endpoint difference is needed, so no choice of a curve
independent of the representative has been assumed. This proves
descent to $\Lcal_3(F)$, with classical value already computed in
\eqref{eq:low-H} and its specialization to $(1,0,0,x)$.
\end{proof}

The value at $1$ gives a useful check. Whereas $[1]_2=0$ by
sparsity, the class $[1]_3$ has zero full cut and
$t_\sigma([1]_3)=\zeta(3)\ne0$. This is why the constant in the
four-point expression cannot be recovered by differentiating.

Taking these maps at the embeddings in $\Sigma_2$ and $\Sigma_3$
gives the two period rows on the formal quotient. Indeed
$U_2=P_2$ and $U_3=P_3$ because the only even exponent in
\eqref{eq:corrected} is zero in these weights. This argument uses
no bound on the dimensions of the full primitive spaces. Such a bound
is a separate input when one seeks injectivity on full primitives.

\section{The real period of a classical word}\label{app:levin}

We evaluate Levin's path integral \cite{Lev} by Fourier expansion.
Goncharov records the integral in \cite[proof of Lemma~11.2, (253)]{GonH}.
We use the phase and orientation of \cite[\S7.1.2]{KRS2}. This gives a direct check
of the sign, the even logarithmic powers and their coefficients on the
disc used in \eqref{eq:periodK}. The evaluation below is an ordinary
analytic argument. The external input is the identification of the
real period of a Hodge correlator with the oriented tree formula
\cite[(24) and Remark~7.1]{KRS2}, including its validity on words with repeated labels
off the total diagonal. For continuity at such configurations see
\cite[Theorem~11]{Mal} and \cite[Proposition~7.3]{KRS2}.
To apply the calculation to the formal
quotient we also use the Hodge realization and period descent of
\cite[Proposition~48 and Remark~49]{CMRR}, with the compatibility
in \cite[Theorem~7.29(2)]{KRS1}.

\begin{proposition}\label{prop:levin-path}
For $n\ge2$ and $0<|z|<1$, put $x_n=z$ and orient each copy of
$\C$ by its complex orientation. Then
\begin{equation}\label{eq:levin-path}
 I_n(z)=\int_{\C^{n-1}}\log|1-x_1|
   \bigwedge_{j=1}^{n-1}
    \bigl(d\log|x_j|\wedge d\log|x_j-x_{j+1}|\bigr)
   =-(2\pi\ii)^{n-1} L_n^\#(z).
\end{equation}
The integral is absolutely convergent.
\end{proposition}

The proof separates the geometric identification from the analytic
evaluation. First the plane tree determines the sign and the order of
the differentials. Then angular integration separates the Fourier
modes, and radial integration gives a convolution on the real line.
The last step converts the resulting polynomial in $\log|z|$ to the
single-valued periods in \eqref{eq:period}.

To see which tree contributes, start the clockwise edge ordering
at the leaf labelled $1$ in the word $(1,0^{n-1},z)$. Follow the
path from $1$ to $z$. Each internal vertex on it carries one side
branch. A branch with two or more leaves contains a vertex adjacent
to two zero leaves, as one sees by choosing an internal vertex
farthest from the path. The two identical differentials at this
vertex wedge to zero. Thus each branch must be a single zero leaf.
The clockwise order puts all these leaves on the same side of the
path and determines a unique plane tree. Ordering its internal
vertices $x_1,\ldots,x_{n-1}$ from $1$ to $z$, the first edge gives
$\log|1-x_1|$. At each vertex the traversal next meets the edge to
zero and then the forward edge. This gives the order in
\eqref{eq:levin-path}. Consequently the period of the correlator
is $\lambda_n I_n(z)$. The classical symbol is the \emph{negative}
of this correlator, giving the positive sign in \eqref{eq:periodK}.

\begin{proof}
Set $I_1(x)=\log|1-x|$ and write $x=\ee^{u+\ii\phi}$,
$y=\ee^{v+\ii\theta}$. The measure $du\,d\phi$ is positively
oriented. In the wedge product the first pair of differentials
must supply both coordinates of $x_1$, since no later factor
contains it. Once this pair is fixed, the same reasoning forces both
coordinates of $x_2$ from the second pair, and so on. Therefore
each step integrates against the scalar kernel
\[
 K_w(\phi-\theta)=\partial_\phi\log|x-y|
   =\sum_{m\ge1}\ee^{-mw}\sin(m(\phi-\theta)),\qquad w=|u-v|>0 .
\]
Indeed, factor out the larger radius and expand the logarithm of
the remaining factor. The set $u=v$ has measure zero.

\paragraph{Absolute convergence.}
For almost every $u$ the same logarithm expansion gives
\[
 I_1(\ee^{u+\ii\phi})=\max(u,0)
       -\sum_{m\ge1}\ee^{-m|u|}\cos(m\phi)/m .
\]
Its angular $L^2(0,2\pi)$ norm is at most $C(1+|u|)$ by orthogonality.
Also
\[
 \|K_w\|_2=\sqrt{\pi}\,\ee^{-w}(1-\ee^{-2w})^{-1/2}=:k(w).
\]
This is $O(w^{-1/2})$ near zero and decays exponentially at infinity.
For a function $f$ with angular norm at most $C(1+|u|)$, integrating
$|f|\,|K_{|u-v|}|$ first in $\phi$ and then in $u$ gives a bound
\[
 C\int_\R (1+|u|) k(|u-v|)\,du
 \ \le\ C(1+|v|)\int_\R(1+|s|)k(|s|)\,ds.
\]
It is independent of $\theta$, so its angular norm at $v$ has the
same growth. Starting at $|I_1|$ and applying this bound once for
each edge pair proves absolute convergence by Tonelli. Fubini
therefore gives the recursion
\[
 I_{j+1}(\ee^{v+\ii\theta})=
 \int_\R\int_0^{2\pi} I_j(\ee^{u+\ii\phi})
                 K_{|u-v|}(\phi-\theta)\,d\phi\,du.
\]
For fixed $u,v$ with $u\ne v$, the inner integral is the sum of the
products of matching Fourier coefficients. The sum of the absolute
values of these products, in an orthonormal basis, is at most
$\|I_j(\ee^{u+\ii\,\cdot})\|_2 k(|u-v|)$ by Cauchy--Schwarz. The
preceding estimate permits integration of this sum in $u$.

\paragraph{The Fourier modes.}
Let $g(r)=\ee^{-|r|}$ and write $g^{*j}$ for its $j$-fold convolution
on $\R$. Set $b_j(\alpha)=\cos\alpha$ for odd $j$ and
$b_j(\alpha)=\sin\alpha$ for even $j$. We claim that for $j\ge2$
\begin{equation}\label{eq:levin-modes}
 I_j(\ee^{v+\ii\theta})=(-1)^{\lfloor j/2\rfloor+1}\pi^{j-1}
 \sum_{m\ge1}m^{-j} g^{*j}(mv)b_j(m\theta).
\end{equation}
The constant angular term of $I_1$ integrates to zero. Its other
terms have the displayed form for $j=1$. In the angular integral,
pairing with $\sin(m(\phi-\theta))$ sends $\cos(m\phi)$ to
$-\pi\sin(m\theta)$ and $\sin(m\phi)$ to $\pi\cos(m\theta)$.
This changes the sign precisely at odd $j$. The radial integral is
\[
 \int_\R g^{*j}(mu)\,g(m(v-u))\,du=m^{-1}g^{*(j+1)}(mv).
\]
These two operations give the formula first for $j=2$ and then at
each successive step.

For example, the radial integral in the first step gives
$g^{*2}(r)=(1+|r|)\ee^{-|r|}$. For $v<0$ the expression in
\eqref{eq:levin-modes} then reads
\[
 I_2(\ee^{v+\ii\theta})=
 \pi\sum_{m\ge1}\frac{\ee^{mv}}{m^2}(1-mv)\sin(m\theta)
 =\pi D(\ee^{v+\ii\theta}).
\]
This checks the angular orientation against \eqref{eq:low-D} before
we pass to higher weights.

To compute the general convolution, put $h_+(r)=\ee^{-r}\mathbf1_{r\ge0}$
and $h_-(r)=h_+(-r)$. Direct integration gives $g=2h_+*h_-$.
On the positive half-line $h_+^{*n}(r)=\ee^{-r}r^{n-1}/(n-1)!$,
since one more convolution integrates $s^{n-1}/(n-1)!$ from zero
to $r$ after removing $\ee^{-r}$. The negative half-line formula
is its reflection for $h_-$. For $r\ge0$ this yields
\begin{align*}
 g^{*n}(r)
   &=\frac{2^n\ee^{-r}}{((n-1)!)^2}
      \int_0^\infty (r+s)^{n-1}s^{n-1}\ee^{-2s}\,ds
     =2^{1-n}\ee^{-r} W_n(r),\\
 W_n(X)&=\sum_{j=0}^{n-1}\binom{2n-2-j}{n-1}\frac{(2X)^j}{j!}.
\end{align*}
Here the coefficient of $r^j$ uses
$\int_0^\infty s^{2n-2-j}\ee^{-2s}\,ds=(2n-2-j)!/2^{2n-1-j}$.
Evenness gives the value at negative $r$.

\paragraph{Bernoulli coefficients.}
Let $B(X)=\sum_{j\ge0}\beta_j(-X)^j=2X/(1-\ee^{-2X})$.
For $0\le a<n$,
\begin{align*}
 [X^a]\frac{W_n(X)}{B(X)}
 &=\frac{2^a}{(a+1)!}\sum_{j=0}^a(-1)^{a-j}
    \binom{a+1}{j}\binom{2n-2-j}{n-1}\\
 &=\frac{2^a(1+(-1)^a)}{(a+1)!}\binom{2n-3-a}{n-1}.
\end{align*}
Indeed include $j=a+1$ in the sum. The enlarged sum is the
coefficient of $t^{n-1}$ in
\[
 (-1)^a(1+t)^{2n-2}\bigl(1-(1+t)^{-1}\bigr)^{a+1}
   =(-1)^a t^{a+1}(1+t)^{2n-3-a}.
\]
Removing the extra negative term gives the stated coefficient.
It vanishes for $a=n-1$ as well as for odd $a$.

Put $v=\log|z|<0$. To apply the coefficient identity we work
in $\Q[[X]]/(X^n)$, where $B(X)$ is a unit. Multiplying back by
$B(X)$ and keeping degrees below $n$ gives a polynomial identity,
since $\deg W_n=n-1$. At $X=-mv$ it reads
\[
 W_n(-mv)=
 \sum_{\substack{0\le a\le n-2\\a\ {\rm even}}}
 \binom{2n-3-a}{n-1}\frac{2^{a+1}}{(a+1)!}
 m^av^a \sum_{j=0}^{n-a-1}\beta_j(mv)^j .
\]
Thus no convergence of the Bernoulli series at the unbounded
arguments $-mv$ is required. In \eqref{eq:levin-modes} replace
$g^{*n}(mv)$ by $2^{1-n}|z|^m W_n(-mv)$.
Consequently the sum over $m$, including $m^{-n}|z|^m b_n(m\theta)$,
gives $v^aP_{n-a}(z)$ by \eqref{eq:period} and $b_n=b_{n-a}$.
All series here converge absolutely since $|z|<1$. Thus
\[
 I_n(z)=(-1)^{\lfloor n/2\rfloor+1}(\pi/2)^{n-1}
 \sum_{\substack{0\le a\le n-2\\ a\ {\rm even}}}
 \binom{2n-3-a}{n-1}\frac{2^{a+1}}{(a+1)!}\,v^aP_{n-a}(z).
\]
Since $\ii^{n-1}\epsilon_{n-a}=(-1)^{\lfloor n/2\rfloor}$, this
is \eqref{eq:levin-path}. In particular $I_2=\pi D$, in agreement
with \cite[(25)]{KRS2}.
\end{proof}

\bigskip
\section*{Author contributions and use of AI}\label{sec:ai}
\addcontentsline{toc}{section}{Author contributions and use of AI}
\markright{Author contributions and use of AI}
\noindent\textbf{Author contributions.}\enspace George Huo conceived the project and developed the proofs of both main theorems. The two authors worked jointly on the Lean~4
formalization, with Yusuf Sheikh playing a central role in verification.
Both authors reviewed and approved the final manuscript.

\smallskip
\noindent\textbf{Use of AI.}\enspace George Huo used Anthropic's Claude (Opus~5.5 and Fable~5.2)
during the initial development of the proof. Most of the AI assistance
came from OpenAI's ChatGPT and Codex, including GPT-6.3 Astra. Under George Huo's direction, these tools generated substantial
portions of the mathematical arguments, the Lean code and the text.
They also helped check citations, debug the code and review drafts.

\smallskip
\noindent Lean's kernel checked the \sourcefile{Lean/SourceZagier.lean}{formal proof}
of Theorem~\ref{th:Z} under the regulator and cycle comparison hypotheses.
The arguments relating these hypotheses to the cited results lie outside
the formalization (Section~\ref{sec:record}).
The authors take full responsibility for the contents of this paper.

\bigskip
\phantomsection\addcontentsline{toc}{section}{References}
\markright{References}

\end{document}